\pdfoutput=1
\documentclass[12pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[margin=0.82in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{bm}
\usepackage{graphicx}
\usepackage{booktabs,tabularx}
\usepackage{algorithm,algpseudocode}
\usepackage{tikz,quantikz}
\usepackage{cite}
\usepackage{aliascnt}
\usepackage{hyperref}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}

\newaliascnt{assumption}{theorem}

\aliascntresetthe{assumption}

\newaliascnt{criterion}{theorem}

\aliascntresetthe{criterion}

\theoremstyle{remark}

\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\begin{document}

\title{ \fontsize{15pt}{18pt}\selectfont \bf Hybrid Quantum Algorithms for Summary Statistics 
\\[0.2cm] 
of Nonlinear PDEs with Random Initial Data~\thanks{DOI 10.5281/zenodo.23736209}
}
\author{\sc Soo-Jong Rey\\[0.2cm]
{\fontsize{12pt}{18pt} \sl Kwangwoon University, Seoul 01897 Korea}\\[0.2cm]
{\fontsize{12pt}{18pt} \sl Fields Institute for Research in Mathematical Sciences, Toronto ON M5T3J1 Canada}}
\date{}

\maketitle

\begin{abstract}
I develop a hybrid classical--quantum algorithm for summary statistics of nonlinear PDEs with Gaussian random initial data. Perturbative expansion and Wick's theorem reduce ensemble averages to deterministic momentum and time integrals. Classical interpolation and quantum amplitude estimation then evaluate these integrals with improved accuracy dependence for sufficiently smooth integrands, without quantum random-access memory. I apply the method to the Einstein--de Sitter Euler--Poisson perturbation theory developed by Goroff, Grinstein, Rey, and Wise. For the one-loop matter power spectrum, I establish the integrand regularity required by the algorithm under specified assumptions on the initial spectrum. Cubic nonlinear Schr\"odinger evolution provides a comparison involving resonances and diagram cancellations. I account separately for preprocessing and circuit costs.
\end{abstract}
\tableofcontents

\section{Introduction}
\label{sec:mainintro}

Galaxies form clusters, walls, and filaments separated by large voids. 
The cosmic web grew from small primordial density
perturbations originating in quantum fluctuations
of the early universe~~\cite{MukhanovChibisov1981,
GuthPi1982,Hawking1982,Starobinsky1982,Starobinsky1986,Rey1986}.
Their statistics are nearly Gaussian, with a
nearly scale-invariant primordial power spectrum.
Gravitational instability amplified these
perturbations as the Universe evolved.
Matter flowed toward over-dense regions and away from under-dense regions, forming the large-scale structures of the Universe.  
The ensuing nonlinear evolution coupled Fourier modes and generated correlations among them.

With Goroff, Grinstein, and Wise, I studied nonlinear density correlations in an Einstein--de Sitter (EdS) universe  (GGRW)~\cite{GGRW}~\footnote{Related perturbative results for cosmological correlation functions were obtained by Fry~\cite{Fry1984}. A broader review is given by Bernardeau et al.~\cite{Bernardeau2002}.}.
The model treated matter as a pressureless Newtonian fluid (dust), governed by the Euler-Poisson equation. 
I specified Gaussian initial density fluctuations
with a Harrison--Zel'dovich primordial power
spectrum modified by a cold-dark-matter
transfer function. 
Perturbation theory determined the nonlinear density kernels order by order.
Gaussian contraction then reduced the resulting
density correlations and smoothed-density
moments to momentum integrals.

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{random_initial_pde_summary_statistics.png}
\caption{\sl Schematic illustration of the evolution
from primordial density fluctuations to
statistical observables. A random initial field evolves under the deterministic Euler--Poisson equations. 
An ensemble of evolved fields defines the power spectrum, bispectrum, smoothed density moments, and connected correlations. 
I develop a quantum algorithm to evaluate their fixed-order perturbative contributions after Gaussian averaging reduces them to momentum integrals.}
\end{figure}

The GGRW Euler--Poisson system is an example of deterministic nonlinear evolution with random initial conditions. 
More generally, I consider nonlinear partial differential equations (PDEs) of the form ~\cite{CourantHilbert1963, Evans2010}
\begin{equation}
 \partial_t u(\mathbf x, t)=\mathcal L [u(\mathbf x, t)],
 \qquad u(\mathbf x, 0)=\xi(\mathbf x),\qquad \xi\sim\mu_0.
 \label{eq:mainPDE}
\end{equation}
Here $\mu_0$ is the probability distribution of the initial field $\xi(\mathbf x)$. For a prescribed observable $\mathcal O$ at time $T>0$, I seek its ensemble
expectation
\begin{equation}
 Q(T)=\mathbb E_{\mu_0}
 \left[\mathcal O(u(T))\right].
 \label{eq:mainQ}
\end{equation}
A direct Monte Carlo calculation estimates $Q(T)$ by solving the nonlinear PDE Eq.~\eqref{eq:mainPDE} for independently sampled initial fields $\xi$ and then averaging $\mathcal O(u(T;\xi))$ over $\mu_0$.

The computational demands of fully nonlinear
cosmological evolution are illustrated by
large-scale $N$-body simulations. 
Quijote performed $44{,}100$ simulations spanning
more than $7{,}000$ cosmological models,
requiring over $35$ million core hours
\cite{Quijote2020}. 
AbacusSummit evolved
nearly $60$ trillion particles across
$97$ cosmological models
\cite{AbacusSummit2021}. 
These computational
costs concern nonlinear simulations, not the
evaluation of fixed-order perturbative
coefficients. 
Quantum algorithms have also
addressed linearized Vlasov--Poisson plasma
dynamics and gravitationally driven neutrino
Vlasov evolution, while recent studies have
investigated nonlinear electrostatic
Vlasov--Poisson evolution
\cite{Toyoizumi2024,Miyamoto2024,Vaszary2026,Christensen2026}.

More broadly, quantum algorithms for differential
equations have been developed using linear evolution
methods~\cite{BerryChilds2017,BerryCosta2024,SimonBerrySomma2026},
Carleman and related nonlinear embeddings
\cite{Liu2021,Engel2021,Krovi2023,
CostaSchleich2025},
and Liouville, Koopman, and level-set formulations
\cite{JinLiuYu2023,JinLiu2024}.
Other approaches address nonlinear unitary dynamics
\cite{BrustleWiebe2025}, uncertainty quantification
for PDEs~\cite{GolseJinLiu2025}, and stochastic
nonlinear evolution
\cite{Bravyi2025,Wiebe2026,Bravyi2026}.
These methods provide alternative representations
of differential evolution or its statistical
observables, with different requirements for
state preparation, stability, and measurement.

In this work, I develop a hybrid classical--quantum
algorithm for evaluating fixed-order perturbative
contributions to cosmological summary statistics,
including the matter power spectrum, bispectrum,
higher connected density correlation functions,
and moments and cumulants of the smoothed density
contrast. 
I examine the one-loop power spectrum
as the first explicit GGRW application, deriving
its momentum regularity and quantum integration
bound. 
Higher-order applications require
corresponding bounds for simultaneous soft
and hard loop momenta.

For the EdS growing solution, the $n$th-order density perturbation is proportional to $a^n(t)$, where $a(t)$ is the cosmological scale factor.
Its momentum dependence is determined by the GGRW kernel $F_n^{(s)}$ convolved with $n$ initial density amplitudes.
I apply Wick's theorem to their Gaussian ensemble averaging. 
Each contraction contributes the linear matter power spectrum $P_0(\mathbf k)$, while momentum conservation eliminates dependent integration variables. 
The resulting statistical correlations are momentum integrals with explicit powers of the scale factor $a$.

The convergence and differentiability of these
integrals depend on the initial power spectrum
and the momentum structure of the gravitational
kernels. 
In particular, the leading contributions
of large nearly opposite momenta cancel within
the symmetrized kernels, suppressing their coupling
to long-wavelength density perturbations.
I retain these cancellations in the complete
kernels and transform the momentum integrals
to establish bounded derivatives.

I integrate each transformed function by separating
a classically calculated coarse approximation from
its remaining error. 
For an integrand $f$ on
$[0,1]^D$, the derivative analysis supplies
the following bound for an integer $r\ge2$.
\begin{equation}
 \|f\|_{W_\infty^r}\le M.
 \label{eq:mainSobolev}
\end{equation}
On a mesh of spacing $h$, a local interpolating polynomial of degree $(r-1)$ obeys
\begin{equation}
 \|f-\Pi_hf\|_\infty\le c_{D,r}Mh^r.
 \label{eq:mainInterp}
\end{equation}
I integrate $\Pi_hf$ classically using $O(h^{-D})$ function values. 
A reversible circuit evaluates the residual $f-\Pi_hf$ at requested points. 
Quantum amplitude estimation integrates that residual to absolute error $\epsilon$ with $O(Mh^r/\epsilon)$ further evaluations. 
Balancing the two costs gives the asymptotics
\begin{equation}
 h\asymp \left({\epsilon \over M} \right)^{1/(D+r)},\qquad
 N_Q=O_{D,r}\!\left[\left(\frac{M}{\epsilon}\right)^{D/(D+r)}\right].
 \label{eq:mainrate}
\end{equation}
Here $N_Q$ counts both the classical function
evaluations used to construct the interpolation
and the coherent evaluations used to estimate
its residual, with $D$ and $r$ fixed.
The interpolation-and-residual construction
and its quantum integration exponent follow
from Novak and Heinrich
\cite{Bakhvalov1959,Novak2001,Heinrich2003}.
For the same bounded-derivative input class,
the optimal randomized classical integration
rate is
\begin{equation}
 N_{\mathrm{C,rand}}
 =
 O_{D,r}\left[
 \left(\frac{M}{\epsilon}\right)^{2D/(D+2r)}
 \right].
\end{equation}
These rates provide the worst-case function-query
comparison between randomized classical and
quantum integration.

The circuit evaluates $f$ and its local
interpolating polynomial reversibly for each
midpoint label in a coherent superposition.
It recomputes the $r^D$ interpolation-node
values rather than retrieving a precomputed
table from quantum memory.
Section~\ref{sec:mainquantum} derives the
estimator, while Appendix~\ref{app:circuit}
establishes its gate count, numerical
precision requirements, and quadrature error.

The quantum bound derived above requires momentum
integrands with controlled derivatives. 
I first examine their construction in two simpler fluid equations.
For viscous Burgers evolution, I derive the time-integrated
quadratic kernel, remove its apparent singularity, and
verify the Gaussian contractions. 
In incompressible Navier--Stokes evolution, the same perturbative calculation introduces transverse momentum projectors and tensor
covariances whose singular momentum limits require
separate treatment. 
I give both calculations in Appendix~\ref{app:calibration} before applying the method to the GGRW hierarchy.

I use the one-loop GGRW power spectrum to establish
an explicit application of the quantum integration
algorithm.
The one-loop correction is $P_{22}(k)+P_{13}(k)$.
I analyze the soft and hard momentum limits of $P_{22}$ and the complete rational and logarithmic kernel of $P_{13}$. 
For a linear matter spectrum satisfying the regularity conditions of
Appendix~\ref{app:ggrw}, the transformed integrands have two bounded derivatives and at most three momentum coordinates. 
The corresponding combined function-evaluation bound is
\begin{equation}
 N_Q^{\rm 1loop}
 =O\!\left[\left(\frac{M_{\rm 1loop}}{\epsilon}\right)^{3/5}\right].
 \label{eq:introGGRWrate}
\end{equation}
The bound concerns the fixed one-loop coefficient
and includes the classical interpolation stage.
It uses the unreduced three-dimensional loop
momentum. 
For isotropic spectra, rotational
symmetry reduces $P_{22}$ to two momentum
coordinates and $P_{13}$ to one.
Specialized classical algorithms such as
FAST-PT and FFTLog also exploit the convolution
structure of these integrals
\cite{FASTPT,FFTLogLoops}.
Appendix~\ref{app:ggrw} gives the kernel
expressions, momentum integrations, and
derivative estimates.

I also examine cubic nonlinear Schr\"odinger
evolution with Gaussian random initial Fourier
amplitudes. Its finite-time resonance factors
are regular, while the kinetic-limit analysis
requires cancellations among families of paired
diagrams~\cite{DengHaniMemoir}. 
Gravitational
perturbation theory likewise involves cancellations
both within symmetrized kernels and between
different diagrams, although their momentum
and time structures differ. 
The random-wave
calculation illustrates the corresponding
finite-order Gaussian contractions and
conservation identities without establishing
a separate quantum integration complexity
bound. 
Appendix~\ref{app:wavekinetic}
develops this calculation~\footnote{I apologize
to cosmological readers for the cosmic emphasis on
quantum-computing methods and terminology.
This emphasis is deliberate and central
to the results of this paper.}.

The resulting quantum complexity estimates apply to fixed-order integrals with established derivative bounds. 
Determining an end-to-end advantage for the corresponding physical observables requires comparison with classical algorithms using the same spectra, interaction kernels, and accuracy requirements, including preprocessing and integrand-evaluation costs.

\section{From nonlinear evolution to integrals}
\label{sec:maingraph}

Consider $m$ field components $u_a(\mathbf{x},t)$ in $d$
spatial dimensions. 
I use the Fourier convention
\begin{align}
 \widehat u_a(\mathbf{k},t)
 &=\int_{\mathbb R^d}
 e^{-\mathrm{i}\mathbf{k}\cdot\mathbf{x}}
 u_a(\mathbf{x},t)\,\mathrm{d}^dx,
 \nonumber\\
 u_a(\mathbf{x},t)
 &=\int_{\mathbb R^d}\frac{\mathrm{d}^dk}{(2\pi)^d}
 e^{\mathrm{i}\mathbf{k}\cdot\mathbf{x}}
 \widehat u_a(\mathbf{k},t).
\end{align}
On a periodic domain, the momentum integrals become
Fourier sums. 
For translation-invariant polynomial evolution,
Eq.~\eqref{eq:mainPDE} takes the form
\begin{align}
 \partial_t\widehat u_a(\mathbf{k},t)
 &=\sum_{b=1}^{m}L_{ab}(\mathbf{k},t)
 \widehat u_b(\mathbf{k},t)
 \nonumber\\
 &\quad+\sum_{q=2}^{p}g_q
 \sum_{b_1,\ldots,b_q=1}^{m}
 \int\left[
 \prod_{j=1}^{q-1}\frac{\mathrm{d}^dk_j}{(2\pi)^d}
 \right]
 \nonumber\\
 &\qquad\times
 V^{(q)}_{a;b_1\cdots b_q}
 (\mathbf{k}_1,\ldots,\mathbf{k}_q;t)
 \prod_{j=1}^{q}\widehat u_{b_j}(\mathbf{k}_j,t),
 \label{eq:mainGeneralPDE}
\end{align}
where momentum conservation fixes
\begin{equation}
 \mathbf{k}_q=\mathbf{k}-\sum_{j=1}^{q-1}\mathbf{k}_j.
\end{equation}
The matrix $L_{ab}$ governs linear evolution and component
mixing. 
The $q$-field interaction has coupling $g_q$
and momentum kernel $V^{(q)}$, and $p$ is the highest
polynomial degree. 
Spatial derivatives and constraints enter through these kernels.

The propagator $S_{ab}(t,s;\mathbf{k})$ defined by the linear part of Eq.\eqref{eq:mainGeneralPDE} satisfies
\begin{equation}
 \partial_tS_{ab}(t,s;\mathbf{k})
 =\sum_{c=1}^{m}L_{ac}(\mathbf{k},t)
 S_{cb}(t,s;\mathbf{k}),\qquad
 S_{ab}(s,s;\mathbf{k})=\delta_{ab}.
\end{equation}
For the initial field $u_a(\mathbf{x},0)=\xi_a(\mathbf{x})$ given in  Eq.\eqref{eq:mainPDE}, the linear solution is
\begin{equation}
 \widehat u_a^{[0]}(\mathbf{k},t)
 =\sum_{b=1}^{m}S_{ab}(t,0;\mathbf{k})
 \widehat\xi_b(\mathbf{k}).
\end{equation}
I take the initial fields to be centered, jointly Gaussian,
and statistically homogeneous. 
Their Fourier covariance is
\begin{equation}
 \mathbb E_{\mu_0}\left[
 \widehat\xi_a(\mathbf{k})\widehat\xi_b(\mathbf{k}')
 \right]
 =(2\pi)^d\delta^{(d)}(\mathbf{k}+\mathbf{k}')
 C_{ab}(\mathbf{k}).
 \label{eq:mainCov}
\end{equation}
Here $\mu_0$ is the probability distribution of the initial field. 
For a real scalar field, $C$ is its power spectrum. 
For several components, $C_{ab}$ also gives their cross correlations. 
The delta function expresses statistical translation invariance. 
For complex fields, I include the field and its conjugate among the jointly Gaussian components.

The observable $\mathcal O[u(\cdot)]$ is a product of $n$ prescribed linear measurements of the evolved fields. 
With momentum weights $w_{j,a}(\mathbf{k})$ (furnished by window function and bias), define
\begin{equation}
 X_j(T)=\sum_{a=1}^{m}\int_{\mathbb R^d}
 \frac{\mathrm{d}^dk}{(2\pi)^d}
 w_{j,a}(\mathbf{k})\widehat u_a(\mathbf{k},T),
\end{equation}
so that
\begin{equation}
 \mathcal O[u(T)]
 =\prod_{j=1}^{n}X_j(T)
 =\prod_{j=1}^{n}\left[
 \sum_{a=1}^{m}\int_{\mathbb R^d}
 \frac{\mathrm{d}^dk}{(2\pi)^d}
 w_{j,a}(\mathbf{k})\widehat u_a(\mathbf{k},T)
 \right].
 \label{eq:mainObservable}
\end{equation}
The ensemble averages of these products give smoothed
moments and Fourier correlation functions. 
Connected correlations are obtained by subtracting disconnected
products, with perturbative orders distributed among
their factors as required by the moment--cumulant formula.

I multiply the nonlinear part of Eq.~\eqref{eq:mainGeneralPDE} by a formal parameter $z$, leaving the couplings $g_q$ unchanged, and expand
\begin{equation}
 \widehat u_a(\mathbf{k},t;z)
 =\sum_{\ell=0}^{\infty}z^\ell
 \widehat u_a^{[\ell]}(\mathbf{k},t).
\end{equation}
The coefficient of $z^\ell$ contains $\ell$ nonlinear interaction vertices.  The physical evolution corresponds to $z=1$. 
Dyson's recursion formula (Duhamel's formula) determines these coefficients recursively. 
For a quadratic interaction,
\begin{align}
 \widehat u_a^{[\ell]}(\mathbf{k},t)
 &=g_2\int_0^t\mathrm{d}s
 \sum_{a'=1}^{m}S_{aa'}(t,s;\mathbf{k})
 \sum_{\substack{\ell_1,\ell_2\ge0\\
 \ell_1+\ell_2=\ell-1}}
 \sum_{b,c=1}^{m}
 \nonumber\\
 &\quad\times\int_{\mathbb R^d}
 \frac{\mathrm{d}^dq}{(2\pi)^d}
 V^{(2)}_{a';bc}
 (\mathbf{q},\mathbf{k}-\mathbf{q};s)
 \nonumber\\
 &\quad\times
 \widehat u_b^{[\ell_1]}(\mathbf{q},s)
 \widehat u_c^{[\ell_2]}(\mathbf{k}-\mathbf{q},s),
 \qquad \ell\ge1.
 \label{eq:mainDuhamel}
\end{align}
The interaction at time $s$ joins two fields of
orders $\ell_1$ and $\ell_2$, with
$\ell_1+\ell_2=\ell-1$, since the interaction
itself contributes one vertex. 
Repeated
substitution generates rooted interaction trees.
Each vertex contributes an interaction kernel
and a time integral, each internal line contributes
a linear propagator, and each leaf contributes
a factor of $\widehat\xi$. 
Since the zeroth-order
solution is linear in $\widehat\xi$, a tree with
$\ell$ quadratic vertices has $\ell+1$ leaves,
as follows recursively from
$(\ell_1+1)+(\ell_2+1)=\ell+1$.

To extract the contribution of total interaction order
$K$ to the statistical observable, write
\begin{equation}
 X_j(T;z)=\sum_{\ell\ge0}z^\ell X_j^{[\ell]}(T),
\end{equation}
where $X_j^{[\ell]}$ is the same linear measurement
applied to $\widehat u^{[\ell]}$. 
Then
\begin{align}
 Q_K(T)
 &=[z^K]\,\mathbb E_{\mu_0}
 \left[\mathcal O[u(T;z)]\right]
 \nonumber\\
 &=\sum_{\substack{\ell_1,\ldots,\ell_n\ge0\\
 \ell_1+\cdots+\ell_n=K}}
 \mathbb E_{\mu_0}\left[
 \prod_{j=1}^{n}X_j^{[\ell_j]}(T)
 \right].
\end{align}
For quadratic evolution, every term on the second line
contains $\sum_j(\ell_j+1)=n+K$ initial amplitudes.
For example, the order-$K=2$ two-point function receives
contributions with $(\ell_1,\ell_2)=(0,2),(1,1),(2,0)$.
Each contains four initial amplitudes, irrespective of
how the two interaction vertices are distributed. 
In the GGRW power spectrum, these distributions produce the
$13$ and $22$ contributions.

Wick's theorem performs the Gaussian average. 
For the quadratic case with $n+K=2s$, it states
\begin{align}
 &\mathbb E_{\mu_0}\left[
 \prod_{i=1}^{2s}
 \widehat\xi_{a_i}(\mathbf{k}_i)
 \right]
 \nonumber\\
 &\quad=\sum_{\mathcal P\in\mathfrak P_{2s}}
 \prod_{(i,j)\in\mathcal P}
 \left[
 (2\pi)^d\delta^{(d)}(\mathbf{k}_i+\mathbf{k}_j)
 C_{a_i a_j}(\mathbf{k}_i)
 \right],
\end{align}
where $\mathfrak P_{2s}$ denotes all pairings of the
$2s$ indices. 
Each pairing contributes $s$ covariance factors and their momentum delta functions. 
For odd $n+K$, the centered Gaussian expectation vanishes.
The delta functions fix opposite momenta within each
pair. 
Momentum conservation at the interaction vertices
imposes further relations, so the dependent momenta
can be integrated out. 
The remaining coefficient has the deterministic form
\begin{equation}
 Q_K(T)
 =\sum_B\int_{\mathcal D_B}
 A_B(\mathbf{q},\mathbf{t})\,
 \mathrm{d}\mathbf{q}\,\mathrm{d}\mathbf{t}.
 \label{eq:mainGraphSum}
\end{equation}
Here $\mathbf{q}$ collects the independent momentum
variables and $\mathbf{t}$ the ordered interaction
times. 
Each $A_B$ contains the resulting covariance
spectra, interaction kernels, linear propagators,
observable weights, and combinatorial coefficients.
The index $B$ groups contributions that have been
expressed in the same integration variables, including
the Jacobians of any changes of variables needed to
combine them. 
Fourier correlations at fixed external
momenta carry an overall conservation delta function,
which is factored out in their reduced definition.

\begin{proposition}[Reduction to integrals at fixed order]
\label{prop:mainGraphCompression}
Fix the spatial dimension $d$, the number of field
components $m$, maximal nonlinear degree $p$,
observable degree $n$, perturbative order $K$, and
final time $T$. 
For the regularized evolution Eq.\eqref{eq:mainGeneralPDE} with Gaussian initial data Eq.\eqref{eq:mainCov}, the coefficient $Q_K(T)$ is a
finite sum of deterministic momentum and time integrals.
On a periodic domain with a Fourier cutoff, the momentum
integrals are finite sums. 
The number of independent momentum and time coordinates is bounded in terms of $d,p,n,K$, independently of the number of Fourier modes.
\end{proposition}

\begin{proof}
Each interaction vertex of degree $q_v$ replaces one field by $q_v$ fields. 
Thus a term with $K$ vertices in an observable of degree $n$ contains
\begin{equation}
 N_{\xi}=n+\sum_{v=1}^{K}(q_v-1)
 \le n+K(p-1)
\end{equation}
initial amplitudes. 
At fixed $K$ there are finitely many interaction trees and Gaussian pairings. 
Before momentum conservation is imposed, there are at most
$dN_{\xi}$ momentum coordinates and $K$ interaction
times. 
Therefore a bound on the total number of integration coordinates is
\begin{equation}
 D_G\le d[n+K(p-1)]+K.
 \label{eq:dimension-bound}
\end{equation}
Covariance pairings and vertex delta functions reduce this number. 
Increasing a Fourier cutoff changes the integration ranges or the number of terms in each sum, but not the number of independent momentum coordinates.
\end{proof}

The dimension bound in Eq.~\eqref{eq:dimension-bound} fixes the number of integration variables but does not control
the derivatives of the integrands. 
The polynomial approximation used in Section~\ref{sec:mainquantum}
requires such control. 
I therefore examine the momentum dependence of each $A_B$ before
estimating its derivatives.

Cancellations can improve the behavior of the
integrands in singular momentum limits.
In GGRW, symmetrized gravitational kernels suppress
the coupling of two large nearly opposite momenta
to a fixed external momentum. 
In incompressible fluid evolution, transverse projectors remove
longitudinal contributions. 
Time integrations can also produce apparent singularities that
disappear in the full expression. 
For example,
\begin{equation}
 \Phi_T(\Omega)
 =\int_0^T e^{\mathrm{i}\Omega s}\,\mathrm{d}s
 =\frac{e^{\mathrm{i}\Omega T}-1}{\mathrm{i}\Omega},
 \qquad \Phi_T(0)=T.
\end{equation}
The apparent pole at $\Omega=0$ is removable.
I evaluate the complete kernels and time integrals
before estimating their derivatives. 
When cancellations
between different diagrams are required for convergence,
bounded derivatives, or stable numerical evaluation,
I combine their contributions in common integration
variables. 
Separately controlled integrals may remain
separate when this preserves lower-dimensional
representations.

I divide each integration domain into finitely
many regions adapted to soft momenta, large
momenta, vanishing partial momentum sums,
and other singular configurations. 
Let $\chi_\sigma$ be smooth partition weights
satisfying $\sum_\sigma\chi_\sigma=1$.
On each region, a coordinate transformation
$\Phi_\sigma$ maps the unit cube
$(0,1)^{D_\sigma}$ onto the corresponding
integration domain $\mathcal D_{B,\sigma}$.
The transformed integrand is
\begin{equation}
 f_\sigma^{(0)}(x)
 =\chi_\sigma(\Phi_\sigma(x))
 A_B(\Phi_\sigma(x))
 \left|\det D\Phi_\sigma(x)\right|.
\end{equation}
The partition weights and Jacobians preserve
the original integral. 
The coordinate maps
place the relevant singular limits at the
boundaries of the unit cube.

I next examine the behavior of the completed
integrands at these boundaries. 
After reflecting
coordinates when necessary, I place each
singular endpoint at $x_j=0$. 
The derivative
analysis applies when the transformed integrand
admits a finite endpoint representation of the form
\begin{align}
 f_\sigma^{(0)}(x)
 &=\sum_{\nu=1}^{J_\sigma}
 \left[
 \prod_{j=1}^{D_\sigma}
 x_j^{a_{\sigma\nu j}}
 (\log x_j)^{m_{\sigma\nu j}}
 \right]
 g_{\sigma\nu}(x),
 \label{eq:mainPolyhom}
\end{align}
where
\begin{equation}
 a_{\sigma\nu j}>-1,\qquad
 m_{\sigma\nu j}\in\mathbb N_0,\qquad
 g_{\sigma\nu}\in
 C^r([0,1]^{D_\sigma}).
\end{equation}
The endpoint powers ensure integrability,
but derivatives may still diverge.
The exponents and the regularity of
$g_{\sigma\nu}$ must be determined from the
interaction kernels and initial covariance.
The fixed-order perturbative expansion alone
does not establish this representation.

I remove the endpoint loss of differentiability
by choosing positive integers $\rho_j$ and
substituting
\begin{equation}
 x_j=y_j^{\rho_j}.
 \label{eq:mainPowerMap}
\end{equation}
Including the Jacobian changes each endpoint
power to
\begin{equation}
 b_{\sigma\nu j}
 =\rho_j(a_{\sigma\nu j}+1)-1.
 \label{eq:mainExponent}
\end{equation}
Since $a_{\sigma\nu j}>-1$, I can choose
$\rho_j$ so that $b_{\sigma\nu j}>r$
for every term $\nu$.

The effect is explicit in one dimension.
For
\begin{equation}
 h(x)=x^a(\log x)^m g(x),
 \qquad a>-1,\quad g\in C^r([0,1]),
\end{equation}
the substitution $x=y^\rho$ gives
\begin{equation}
 \widetilde h(y)
 =\rho^{m+1}
 y^{\rho(a+1)-1}
 (\log y)^m g(y^\rho).
 \label{eq:mainSmoothMap}
\end{equation}
Writing $b=\rho(a+1)-1$ and
$\eta=b-r>0$, derivatives of the endpoint
factor through order $r$ contain powers
$y^{b-j}(\log y)^{m'}$ with $j\le r$.
These terms remain bounded and extend
continuously to $y=0$ because $b-j>0$.
The product and chain rules give
\begin{align}
 \|\widetilde h\|_{C^r([0,1])}
 &\le
 C_{r,m}\rho^{m+r+1}(1+b)^r
 \nonumber\\
 &\quad\times
 (1+\eta^{-m})
 \|g\|_{C^r([0,1])}.
 \label{eq:mainSmoothNorm}
\end{align}
The constant $C_{r,m}$ depends only
on $r$ and $m$.

Applying the substitutions to every coordinate,
the final transformed integrand becomes
\begin{equation}
 f_\sigma(y)
 =f_\sigma^{(0)}
 (y_1^{\rho_1},\ldots,
  y_{D_\sigma}^{\rho_{D_\sigma}})
 \prod_{j=1}^{D_\sigma}
 \rho_j y_j^{\rho_j-1}.
\end{equation}
The preceding argument bounds its mixed
derivatives through total order $r$. I write
\begin{equation}
 \|f_\sigma\|_{
 W_\infty^r([0,1]^{D_\sigma})}
 \le M_\sigma.
\end{equation}
The constant $M_\sigma$ depends on the
physical kernels, initial covariance,
coordinate transformations, endpoint
exponents, and momentum regulators.
It must be established for each physical
application and need not remain uniform
as a regulator is removed. 
This bound
controls the interpolation accuracy in
Section~\ref{sec:mainquantum}, while the
cost of evaluating the integrand reversibly
enters the computational complexity separately.
Appendix~\ref{app:graphdetails}
provides the detailed endpoint estimates,
while Appendix~\ref{app:ggrw} examines
the gravitational one-loop integrals.

\section{Quantum integration of the remaining error}
\label{sec:mainquantum}

Section~\ref{sec:maingraph} reduces each fixed-order statistical coefficient to a finite sum of integrals.
The interaction kernels and Gaussian covariance determine their integrands.
When the required cancellations and coordinate transformations yield bounded derivatives, I apply the quantum integration method of Novak and Heinrich~\cite{Novak2001,Heinrich2003}.
A classically integrated polynomial approximates each integrand with an error bounded by $O(Mh^r)$.
Quantum amplitude estimation then calculates the integral of this smaller residual rather than estimating the full integrand directly.

Consider one real integrand
\begin{equation}
 f:[0,1]^D\longrightarrow\mathbb R,
 \qquad
 I(f)=\int_{[0,1]^D}f(x)\,\mathrm d^D x.
\end{equation}
Here $D$ is the number of independent momentum and time variables after the reductions of Section~\ref{sec:maingraph}.
I take $D$ and the integer $r\ge2$ to be fixed,
as required for the continuous local interpolation
used below. The derivative analysis supplies
\begin{equation}
 \|f\|_{W_\infty^r([0,1]^D)}\le M.
\end{equation}
Thus $M$ bounds the function and its derivatives through order $r$. 
I first treat a real integrand. 
I integrate the real and imaginary parts separately for complex coefficients.

Divide the unit cube into cells of side length $h=2^{-m}$, where $m$ is a nonnegative integer. 
On this mesh I construct a continuous tensor-product interpolating polynomial $\Pi_hf$ of degree $(r-1)$ in each coordinate. 
Its coefficients are determined by the values of $f$ at the interpolation nodes. 
Standard interpolation estimates give
\begin{equation}
 \|f-\Pi_hf\|_\infty
 \le c_{D,r}Mh^r.
\end{equation}
The constant $c_{D,r}$ depends on the dimension, interpolation degree, and choice of nodes.

Define the residual by
\begin{equation}
 R_h(x)=f(x)-\Pi_hf(x),
 \qquad
 B_h=2c_{D,r}Mh^r.
 \label{eq:mainResidual}
\end{equation}
The interpolation bound gives $|R_h(x)|\le B_h/2$ throughout the cube.
The factor of two keeps the subsequent controlled rotation away from probabilities zero and one. 
The integral separates exactly:
\begin{equation}
 I(f)=I_h+\int_{[0,1]^D}R_h(x)\,\mathrm d^D x,
 \qquad
 I_h=\int_{[0,1]^D}\Pi_hf(x)\,\mathrm d^D x.
 \label{eq:mainCoarse}
\end{equation}
I evaluate $I_h$ classically. Integration of each interpolation polynomial is elementary. 
Constructing the interpolant requires $O_{D,r}(h^{-D})$ evaluations of $f$. 
The remaining integral has an integrand bounded in absolute value by $B_h$, which decreases as $h^r$.

I estimate this remaining integral on a fine grid using a quantum circuit. Let $q$ denote the number of binary digits used for each integration coordinate. 
The midpoint grid contains
\begin{equation}
 N=2^{qD}
\end{equation}
points, with coordinates
\begin{equation}
 x_j=\frac{k_j+1/2}{2^q},
 \qquad k_j=0,\ldots,2^q-1,
 \qquad j=1,\ldots,D.
\end{equation}
The circuit uses $qD$ qubits to represent the grid indices. 
Hadamard gates prepare their uniform superposition. 
Reversible arithmetic converts each index into its corresponding midpoint coordinate.

The circuit evaluates $f(x)$ and its local polynomial interpolation $\Pi_hf(x)$ coherently over the superposition of midpoint labels.
It does not enumerate the $2^{qD}$ grid points individually.
For each label, the interpolating polynomial of degree $r-1$ in every coordinate uses
\begin{equation}
 \nu_{D,r}=r^D
\end{equation}
local nodes. The circuit evaluates $f$ reversibly at these nodes and combines their values with the interpolation weights.
It therefore reconstructs the polynomial without retrieving precomputed values from quantum random-access memory.

I normalize the residual as
\begin{equation}
 z_h(x)=\frac{R_h(x)}{B_h},
 \qquad -1/2 \le z_h(x)\le 1/2.
\end{equation}
The normalized value is stored in a binary register. 
A controlled rotation of an auxiliary qubit implements
\begin{equation}
 |z\rangle|0\rangle_a
 \longmapsto
 |z\rangle
 \left[
 \sqrt{\frac{1-z}{2}}|0\rangle_a
 +\sqrt{\frac{1+z}{2}}|1\rangle_a
 \right].
 \label{eq:mainRotation}
\end{equation}
The probability of measuring the auxiliary qubit in state $|1\rangle_a$ is $(1+z)/2$. 
I then reverse the arithmetic operations and return the temporary registers to zero.

Averaging over the uniform superposition gives the probability
\begin{equation}
 a_h=\frac12+\frac{1}{2N}
 \sum_{x\in\mathcal X_q}\frac{R_h(x)}{B_h},
 \label{eq:mainGoodProb}
\end{equation}
where $\mathcal X_q$ denotes the midpoint grid. 
As the result,
\begin{equation}
 B_h(2a_h-1)
 =\frac1N\sum_{x\in\mathcal X_q}R_h(x).
\end{equation}
The right-hand side is the midpoint approximation to the residual integral. 
Quantum amplitude estimation determines $a_h$ from repeated coherent applications of the circuit and its inverse.

\begin{figure}[htbp]
\centering
\begin{quantikz}[row sep=0.30cm,column sep=0.28cm]
\lstick{$|0\rangle_J^{\otimes qD}$}
& \gate{H^{\otimes qD}}
& \gate[wires=2]{U_x}
& \qw
& \qw
& \qw
& \gate[wires=2]{U_x^\dagger}
& \qw \\
\lstick{$|0\rangle_X$}
& \qw
&
& \gate[wires=2]{U_{R_h}}
& \qw
& \gate[wires=2]{U_{R_h}^\dagger}
&
& \qw \\
\lstick{$|0\rangle_Z$}
& \qw
& \qw
&
& \ctrl{1}
&
& \qw
& \qw \\
\lstick{$|0\rangle_a$}
& \qw
& \qw
& \qw
& \gate{R_y(2\theta(Z))}
& \qw
& \qw
& \qw
\end{quantikz}
\caption{
Quantum circuit for evaluating the residual integral. 
The index register $J$ specifies a midpoint of the fine grid. 
The circuit $U_x$ computes its coordinates. 
The circuit $U_{R_h}$ evaluates $f$, reconstructs the local interpolation, and calculates $z_h=R_h/B_h$. 
The controlled rotation satisfies $\sin^2\theta(z)=(1+z)/2$. 
The subsequent inverse operations return the arithmetic registers to zero. 
Quantum amplitude estimation uses this circuit and its inverse to determine the probability $a_h$.}
\label{fig:mainResidualCircuit}
\end{figure}

The quantum calculation has two principal integration errors.
One comes from replacing the residual integral by its midpoint sum, and the other from estimating the probability $a_h$.
Within each interpolation cell, the residual satisfies
\begin{equation}
 \|\nabla R_h\|_\infty
 \le c'_{D,r}Mh^{r-1}.
\end{equation}
Since $R_h$ is continuous across cell boundaries, this estimate also provides a global Lipschitz bound.
The midpoint discretization error is therefore bounded by
\begin{equation}
 \left|
 \int_{[0,1]^D}R_h(x)\,\mathrm d^D x
 -\frac1N\sum_{x\in\mathcal X_q}R_h(x)
 \right|
 \le c_Dc'_{D,r}Mh^{r-1}2^{-q}.
\end{equation}
I choose the coordinate precision so that this error is at most a fixed fraction of the target accuracy $\epsilon$. 
It is sufficient to take
\begin{equation}
 2^{-q}
 \le
 \frac{\epsilon}
 {8c_Dc'_{D,r}Mh^{r-1}}.
\end{equation}
Thus the grid resolution grows algebraically with inverse accuracy, while the required number of coordinate qubits grows logarithmically.

Now let $\widetilde a_h$ be the quantum estimate of $a_h$. 
Its contribution to the integration error is
\begin{equation}
 \left|
 B_h(2\widetilde a_h-1)
 -B_h(2a_h-1)
 \right|
 =2B_h|\widetilde a_h-a_h|.
\end{equation}
To make this error $O(\epsilon)$, I require
\begin{equation}
 |\widetilde a_h-a_h|
 =O\left(\frac{\epsilon}{B_h}\right).
\end{equation}
Quantum amplitude estimation achieves an additive probability error $\delta_a$ with $O(\delta_a^{-1})$ applications of the state-preparation circuit and its inverse, at fixed success probability. 
The residual therefore requires
\begin{equation}
 N_{\mathrm{res}}
 =O\left(
 \max\left\{1,\frac{B_h}{\epsilon}\right\}
 \right)
\end{equation}
coherent circuit evaluations.

For $M/\epsilon\gg1$, substituting $B_h=2c_{D,r}Mh^r$ gives
\begin{equation}
 N_{\mathrm{res}}
 =O_{D,r}\left(\frac{Mh^r}{\epsilon}\right).
\end{equation}
Each residual state-preparation call evaluates $f$ at one midpoint and at most $r^D$ interpolation nodes.
The total coherent function-evaluation count is therefore bounded by $(1+r^D)N_{\mathrm{res}}$.
Adding the classical evaluations used to construct the coarse approximation gives
\begin{equation}
 N(h)=O_{D,r}\left(
 h^{-D}+(1+r^D)\frac{Mh^r}{\epsilon}
 \right).
 \label{eq:mainTradeoff}
\end{equation}
The classical cost increases as the coarse mesh becomes finer, while the quantum cost decreases because the residual becomes smaller.
For fixed $D$ and $r$, balancing these contributions determines the optimal mesh
\begin{equation}
 h\asymp
 \left(\frac{\epsilon}{M}\right)^{1/(D+r)}.
\end{equation}
The resulting total number of function evaluations is
\begin{equation}
 N(h)
 =O_{D,r}\left[
 \left(\frac{M}{\epsilon}\right)^{D/(D+r)}
 \right].
\end{equation}
This reproduces Eq.~\eqref{eq:mainrate} for fixed $D$ and $r$.
The coherent interpolation overhead must be retained explicitly when comparing problems with different integration dimensions.

I now apply this construction to the integrals obtained from nonlinear evolution.

\begin{theorem}[Quantum integration of a fixed-order coefficient]
\label{thm:mainCircuit}
Let a fixed perturbative coefficient be expressed as a finite sum of integrals over regions labeled by $\sigma$. 
In each region, combine the terms required by the momentum cancellations and transform the integration domain to $[0,1]^{D_\sigma}$. 
Let the resulting integrand $f_\sigma$ satisfy
\begin{equation}
 \|f_\sigma\|_{W_\infty^r}
 \le M_\sigma,
\end{equation}
with fixed $D_\sigma$ and $r \ge 2$. 
Assume that a reversible circuit evaluates $f_\sigma$ to prescribed absolute precision with gate cost $C_{{\rm eval},\sigma}(b)$ at $b$-bit precision. 
Then the coefficient can be estimated to additive error $\epsilon$ with fixed success probability using classical interpolation and quantum amplitude estimation.

For a fixed finite number of regions and positive error allocations $\epsilon_\sigma$ satisfying
$\sum_\sigma\epsilon_\sigma\le\epsilon$, the combined number of classical evaluations and coherent elementary evaluations of the sector integrands obeys
\begin{equation}
 N_Q
 =O\left[
 \sum_\sigma
 \max\left\{
 1,
 \left(\frac{M_\sigma}{\epsilon_\sigma}\right)^{
 D_\sigma/(D_\sigma+r)}
 \right\}
 \right].
 \label{eq:mainTheoremQueries}
\end{equation}
The quantum circuit evaluates each transformed integrand and its local interpolation directly. 
It requires no quantum random-access memory.
\end{theorem}

The function-evaluation count and the gate count measure different resources. 
I now make their relation explicit.

Let $C_{\rm eval}(b)$ be the reversible gate cost of one integrand evaluation. 
One application of the residual state-preparation circuit evaluates $f(x)$ and at most $\nu_{D,r}$ interpolation values. 
It also computes the interpolation weights, performs the subtraction, normalizes the result by $B_h$, and implements the controlled rotation. 
Denote this complete circuit by $\mathcal A$. Its gate cost obeys
\begin{equation}
 C_{\mathcal A}
 \le
 (1+\nu_{D,r})C_{\rm eval}(b)
 +\operatorname{poly}
 \left(D,r,b,q,\log(1+B_{\rm abs})\right),
 \label{eq:mainGatePerCall}
\end{equation}
where $B_{\rm abs}$ bounds the magnitudes of the intermediate quantities in the chosen evaluation formula. 
The circuit uses $qD$ qubits for the integration coordinates, together with the registers required for arithmetic and the auxiliary rotation.

The bound $M$ controls derivatives of the complete integrand. 
The quantity $B_{\rm abs}$ controls the precision required while evaluating its constituent expressions. 
These bounds serve different purposes. 
Near a cancellation, individual terms may be much larger than their sum. 
I evaluate the combined expression with sufficient absolute precision to resolve the residual after subtraction. 
Finite-precision reversible arithmetic produces an
approximation to the residual. 
Its evaluation error introduces a fixed bias in the integral, and repeated
calls do not multiply this bias. 
Errors in
approximate quantum gates, however, can accumulate
across coherent calls. 
For the stable evaluation
formulas considered here, the required arithmetic
and gate-synthesis precision grows logarithmically
with inverse accuracy, the intermediate arithmetic
bounds, and the number of circuit calls.
Appendix~\ref{app:circuit} establishes these bounds.

For sector $\sigma$, the quantum gate count consequently has the form
\begin{equation}
 G_{{\rm quantum},\sigma}
 =O\left[
 N_{{\rm res},\sigma}
 \left(
 (1+\nu_{D_\sigma,r})
 C_{{\rm eval},\sigma}(b_\sigma)
 +P_\sigma
 \right)
 \right],
\end{equation}
where $P_\sigma$ is the reversible-arithmetic overhead and $N_{{\rm res},\sigma}$ is the number of amplitude-estimation calls. 
The classical stage requires
\begin{equation}
 O_{D_\sigma,r}(h_\sigma^{-D_\sigma})
\end{equation}
ordinary function evaluations. 
The construction of the perturbative integrands, their algebraic cancellations, and the derivation of their derivative bounds are additional classical operations. 
I retain these costs separately in the complete resource analysis.

Appendix~\ref{app:circuit} gives the detailed reversible implementation, precision bounds, and resource accounting.
The next section applies the resulting integration algorithm to the gravitational interaction kernels of GGRW.

\section{GGRW benchmark and random-wave comparison}
\label{sec:mainbench}

\subsection{GGRW Euler--Poisson hierarchy}

I consider pressureless, self-gravitating matter in an Einstein--de Sitter universe. 
Let $a$ denote the cosmological scale factor, $\delta(\mathbf x,\tau)$ the density contrast, and $\mathbf v(\mathbf x,\tau)$ the peculiar velocity. Here $\tau$ is conformal time and $\mathcal H=a^{-1}\mathrm da/\mathrm d\tau$ is the conformal Hubble parameter. 
The continuity, Euler, and Poisson equations are
\begin{align}
 \partial_\tau\delta
 +\nabla\cdot[(1+\delta)\mathbf v]&=0,\\
 \partial_\tau\mathbf v
 +\mathcal H\mathbf v
 +(\mathbf v\cdot\nabla)\mathbf v
 &=-\nabla\phi,\\
 \nabla^2\phi&=\frac32\mathcal H^2\delta.
\end{align}
I retain the irrotational growing solution. 
Its velocity field is determined by the divergence $\theta=\nabla\cdot\mathbf v$.

Introduce logarithmic scale-factor time $\eta=\log a$ and the Fourier doublet
\begin{equation}
 \Psi_a(\mathbf k,\eta)
 =\left(\delta(\mathbf k,\eta),
 -\frac{\theta(\mathbf k,\eta)}{\mathcal H}\right),
 \qquad a=1,2.
\end{equation}
The field index $a$ labels density and velocity divergence. 
The evolution equations become
\begin{equation}
 \partial_\eta\Psi_a(\mathbf k)
 +\sum_{b=1}^{2}\Omega_{ab}\Psi_b(\mathbf k)
 =
 \sum_{b,c=1}^{2}
 \int_{\mathbb R^3}\frac{\mathrm d^3q}{(2\pi)^3}
 \gamma_{abc}(\mathbf k,\mathbf q,\mathbf k-\mathbf q)
 \Psi_b(\mathbf q)\Psi_c(\mathbf k-\mathbf q),
 \qquad
 \Omega=
 \begin{pmatrix}
 0&-1\\
 -3/2&1/2
 \end{pmatrix}.
 \label{eq:mainEdSdoublet}
\end{equation}
The matrix $\Omega$ describes linear gravitational evolution. 
The vertices $\gamma_{abc}$ describe the quadratic mode coupling. Their nonzero components are determined by
\begin{equation}
 \alpha(\mathbf p,\mathbf q)
 =\frac{(\mathbf p+\mathbf q)\cdot\mathbf p}{p^2},
 \qquad
 \beta(\mathbf p,\mathbf q)
 =\frac{|\mathbf p+\mathbf q|^2
 (\mathbf p\cdot\mathbf q)}{2p^2q^2},
\end{equation}
through
\begin{align}
 \gamma_{121}(\mathbf k,\mathbf p,\mathbf q)
 &=\frac12\alpha(\mathbf p,\mathbf q),\\
 \gamma_{112}(\mathbf k,\mathbf p,\mathbf q)
 &=\frac12\alpha(\mathbf q,\mathbf p),\\
 \gamma_{222}(\mathbf k,\mathbf p,\mathbf q)
 &=\beta(\mathbf p,\mathbf q),
 \qquad \mathbf k=\mathbf p+\mathbf q.
\end{align}
Equation~\eqref{eq:mainEdSdoublet} is therefore the quadratic system of Section~\ref{sec:maingraph}, with two field components and three-dimensional momenta.

The eigenvalues of $-\Omega$ are $1$ and $-3/2$. 
The growing linear solution is proportional to $e^\eta=a$. 
Consequently, the Einstein--de Sitter growth factor is
\begin{equation}
 D_+(a)=a.
\end{equation}
The linear matrix and interaction vertices are independent of $\eta$. 
On the regular growing branch, successive nonlinear corrections consequently separate into powers of $D_+$ and time-independent momentum kernels.

I write the density perturbation as
\begin{equation}
 \delta(\mathbf k,a)
 =\sum_{r=1}^{\infty}
 D_+^r(a)\delta^{(r)}(\mathbf k).
 \label{eq:mainGGRWseries}
\end{equation}
The coefficient $\delta^{(r)}$ is of degree $r$ in the primordial density field $\delta_0$. 
Its Fourier representation is
\begin{align}
 \delta^{(r)}(\mathbf k)
 &=\int
 \prod_{j=1}^{r}
 \frac{\mathrm d^3q_j}{(2\pi)^3}
 (2\pi)^3
 \delta^{(3)}
 \left(\mathbf k-\sum_{j=1}^{r}\mathbf q_j\right)
 \nonumber\\
 &\quad\times
 F_r^{(s)}(\mathbf q_1,\ldots,\mathbf q_r)
 \prod_{j=1}^{r}\delta_0(\mathbf q_j).
\end{align}
Here $F_r^{(s)}$ is the GGRW density kernel symmetrized over its $r$ incoming momenta. 
Substituting the lower-order solutions into Eq.~\eqref{eq:mainEdSdoublet} determines $F_r^{(s)}$ recursively. 
The time integrations of Section~\ref{sec:maingraph} reduce to algebraic coefficients because every growing solution carries a definite power of $a$.

The primordial density field is Gaussian, with
\begin{equation}
 \left\langle
 \delta_0(\mathbf k)\delta_0(\mathbf k')
 \right\rangle
 =(2\pi)^3\delta^{(3)}(\mathbf k+\mathbf k')P_0(k).
\end{equation}
The function $P_0(k)$ is the linear matter power
spectrum at a reference epoch, with subsequent
EdS growth factored out. 
For the physical benchmark,
I use the linear total CDM--baryon spectrum within
the single-pressureless-fluid approximation.
The CDM-only spectrum of GGRW remains a comparison.

For the analysis below, I assume
$P_0(k)=k^{n_s}A_{\mathrm{IR}}(k)$ near $k=0$,
where $A_{\mathrm{IR}}\in C^2$, and
$P_0\in C^2$ at nonzero finite momentum.
At sufficiently large $k$, I require
\begin{equation}
 \left|\frac{\mathrm d^jP_0(k)}{\mathrm dk^j}\right|
 \le
 C_j k^{n_s-4-j}
 [1+\log(k/k_*)]^2,
 \qquad j=0,1,2,
\end{equation}
where $k\ge k_*>0$ and $-1<n_s<3$.
These conditions specify the differentiated infrared and ultraviolet behavior required by the integration algorithm. 
They must be verified for the chosen linear matter spectrum.

I now apply Wick's theorem to products of the perturbative solutions. Each covariance contraction joins two initial fields and supplies one factor of $P_0$. 
The momentum delta functions leave integrals over independent internal momenta.

The relation to the general expansion of Section~\ref{sec:maingraph} is exact. 
A quadratic interaction vertex increases the number of initial fields by one. 
An $n$-point observable with $K$ interaction vertices therefore contains $n+K$ initial fields. 
Wick's theorem pairs them into
\begin{equation}
 I=\frac{n+K}{2}
\end{equation}
covariance lines. 
For a connected contribution with $L$ statistical loops, graph counting gives
\begin{equation}
 I=n-1+L.
 \label{eq:mainCovLines}
\end{equation}
Consequently,
\begin{equation}
 K=n-2+2L.
\end{equation}
Every initial field carries one power of $D_+$. The complete contribution therefore carries
\begin{equation}
 D_+^{2(n-1+L)}.
 \label{eq:mainDpower}
\end{equation}
Thus the number of external fields and statistical loops fixes both the nonlinear perturbative order and the cosmological growth factor. 
The remaining coefficient is a deterministic momentum integral.

I now examine the one-loop correction to the matter power spectrum. 
Its perturbative expansion is
\begin{equation}
 P(k,a)
 =D_+^2(a)P_0(k)
 +D_+^4(a)\left[P_{22}(k)+P_{13}(k)\right]
 +O(D_+^6).
\end{equation}
The one-loop contribution has two nonlinear interaction vertices and two primordial covariance lines. 
Its two terms are
\begin{align}
 P_{22}(k)
 &=2\int_{\mathbb R^3}\frac{\mathrm d^3q}{(2\pi)^3}
 \left|F_2^{(s)}(\mathbf q,\mathbf k-\mathbf q)\right|^2
 P_0(q)P_0(|\mathbf k-\mathbf q|),
 \label{eq:mainP22}\\
 P_{13}(k)
 &=6P_0(k)\int_{\mathbb R^3}
 \frac{\mathrm d^3q}{(2\pi)^3}
 F_3^{(s)}(\mathbf k,\mathbf q,-\mathbf q)P_0(q).
 \label{eq:mainP13}
\end{align}
The first term correlates two second-order density fields. 
The second correlates a first-order field with a third-order field. 
Their numerical coefficients count the corresponding Gaussian pairings.

The symmetrized GGRW kernels have an important large-momentum property. 
For fixed remaining momenta, a pair of large opposite momenta gives
\begin{equation}
 F_r^{(s)}
 (\mathbf k_1,\ldots,\mathbf k_{r-2},
 \mathbf p,-\mathbf p)
 =O(p^{-2}),
 \qquad p\longrightarrow\infty.
 \label{eq:mainGGRWsoft}
\end{equation}
GGRW established this decoupling through explicit calculations for $r=3,4,5,6$. 
The suppression emerges after symmetrization. 
It expresses the weak influence of a short-wavelength opposite-momentum pair on a fixed long-wavelength density perturbation.

The second-order kernel is
\begin{equation}
 F_2^{(s)}(\mathbf p,\mathbf q)
 =\frac57
 +\frac12
 \frac{\mathbf p\cdot\mathbf q}{pq}
 \left(\frac pq+\frac qp\right)
 +\frac27
 \frac{(\mathbf p\cdot\mathbf q)^2}{p^2q^2}.
\end{equation}

For fixed nonzero $\mathbf{k}$, write
$\mathbf{q}=\rho\mathbf{n}$, with
$\rho=|\mathbf{q}|$ and $|\mathbf{n}|=1$.
Near $\rho=0$,
\begin{equation}
 F_2^{(s)}
 (\rho\mathbf{n},\mathbf{k}-\rho\mathbf{n})
 =
 \frac{\mathbf{k}\cdot\mathbf{n}}{2\rho}
 +O(1).
\end{equation}
Using $P_0(\rho)=\rho^{n_s}A_{\mathrm{IR}}(\rho)$
and including the radial measure, the integrand
takes the form
\begin{equation}
 \rho^{n_s}H(\rho,\mathbf{n})\,
 \mathrm{d}\rho\,\mathrm{d}\Omega_2,
\end{equation}
where $H$ has bounded derivatives through
order two in the radial and regular angular
coordinates. 
The substitution $\rho=y^s$,
with $s(n_s+1)-1>2$, gives two bounded
derivatives at $y=0$. 
The same argument applies
near $\mathbf{k}-\mathbf{q}=\mathbf{0}$.

At large $\rho$, the two incoming momenta
nearly cancel. 
The explicit symmetrized kernel
gives
\begin{equation}
 F_2^{(s)}
 (\mathbf{q},\mathbf{k}-\mathbf{q})
 =
 \frac{k^2}{14\rho^2}
 (3-10\mu^2)
 +O(\rho^{-3}),
 \qquad
 \mu=\frac{\mathbf{k}\cdot\mathbf{n}}{k}.
\end{equation}
The ultraviolet spectrum then gives the
radial integrand, including its measure,
the bound
\begin{equation}
 O\left(
 \rho^{2n_s-10}[1+\log\rho]^4
 \right).
\end{equation}
Under $x=1/\rho$, including the Jacobian,
the endpoint has the bound
\begin{equation}
 O\left(
 x^{8-2n_s}[1+|\log x|]^4
 \right).
\end{equation}
The differentiated spectrum and kernel bounds
give corresponding estimates for the first
two derivatives. 
Since $n_s<3$, these
derivatives remain bounded at $x=0$.
Finite regular angular charts provide
uniform angular bounds.

The soft and hard regions therefore yield
the required two bounded derivatives.
Appendix~\ref{app:ggrw} gives the complete
regional analysis.

The $P_{13}$ integral provides a second, more explicit test. 
Angular integration reduces it to a single radial integral \cite{Makino1992},
\begin{equation}
 P_{13}(k)
 =\frac{k^3P_0(k)}{252(4\pi^2)}
 \int_0^\infty
 \mathrm dr\,P_0(kr)\mathcal K_{13}(r),
 \label{eq:mainP13radial}
\end{equation}
where $r=q/k$ and
\begin{align}
 \mathcal K_{13}(r)
 =&\,\frac{12}{r^2}-158+100r^2-42r^4
 \nonumber\\
 &+\frac{3}{r^3}(r^2-1)^3(7r^2+2)
 \log\left|\frac{1+r}{1-r}\right|.
 \label{eq:mainK13}
\end{align}
The rational and logarithmic terms in this expression must be combined before their endpoint behavior is evaluated.

At small $r$, their leading powers cancel. 
Direct expansion of the complete function gives
\begin{equation}
 \mathcal K_{13}(r)
 =-168+\frac{928}{5}r^2+O(r^4),
 \qquad r\longrightarrow0.
 \label{eq:mainK13zero}
\end{equation}
The apparent $r^{-2}$ divergence has disappeared. Since $P_0(kr)=O(r^{n_s})$ with $n_s>-1$,
the radial integrand is integrable at the origin.

The logarithm in Eq.~\eqref{eq:mainK13} also appears singular at $r=1$. Set $r=1+h$. 
The complete expansion is
\begin{equation}
 \mathcal K_{13}(1+h)
 =-88+8h-116h^2
 +216h^3\left[\log 2-1-\log|h|\right]
 +O\left(h^4|\log|h||\right).
 \label{eq:mainK13one}
\end{equation}
The logarithm begins at cubic order. 
Its first two derivatives remain finite at $h=0$. 
The full radial kernel is therefore twice continuously differentiable across this point. 
The apparent logarithmic singularity belongs to an individual term, while the complete interaction kernel is regular to the order required for the integration algorithm.

At large $r$, the polynomial terms again cancel:
\begin{equation}
 \mathcal K_{13}(r)
 =-\frac{488}{5}
 +\frac{96}{5r^2}+O(r^{-4}),
 \qquad r\longrightarrow\infty.
 \label{eq:mainK13inf}
\end{equation}

The ultraviolet spectrum gives
$P_0(kr)=O(r^{n_s-4}[1+\log r]^2)$,
so the radial integral converges for $n_s<3$.

To establish bounded derivatives after
compactification, set $x=1/r$. Including
the Jacobian, the transformed integrand is
\begin{equation}
 f_{\mathrm{UV}}(x)
 =
 x^{-2}P_0(k/x)\mathcal K_{13}(1/x).
\end{equation}
The differentiated spectrum bounds and
the large-$r$ expansion of $\mathcal K_{13}$
give
\begin{equation}
 \left|
 \frac{\mathrm d^jf_{\mathrm{UV}}}
 {\mathrm dx^j}
 \right|
 \le
 C_jx^{2-n_s-j}[1+|\log x|]^2,
 \qquad j=0,1,2.
\end{equation}
I choose a positive integer $s$ satisfying
$s(3-n_s)-1>2$ and set $x=y^s$.
Including its Jacobian gives two bounded
derivatives at $y=0$.

At the soft endpoint I use $r=y^s$ with
$s(n_s+1)-1>2$. 
The complete radial kernel
is already twice continuously differentiable
at $r=1$, as shown by
Eq.~\eqref{eq:mainK13one}.
Appendix~\ref{app:ggrw} gives the corresponding
regional bounds.

I have now obtained the input required by the quantum estimator. 
The one-loop coefficient is a finite sum of integrals. 
Their domains are mapped to unit cubes. 
Their transformed integrands have two bounded derivatives:
\begin{equation}
 \|f_\sigma\|_{W_\infty^2}\le M_\sigma.
\end{equation}
Each integrand is an explicit function of the primordial spectrum and the GGRW interaction kernels. 
Its value can be calculated reversibly at the requested momentum coordinates.

I apply Theorem~\ref{thm:mainCircuit} to these integrals. 
Keeping all three components of an internal loop momentum gives the conservative dimension bound $D\le3$. 
With $r=2$, Eq.~\eqref{eq:mainTheoremQueries} yields
\begin{equation}
 N_Q^{\rm 1loop}
 =O\left[
 \left(\frac{M_{\rm 1loop}}{\epsilon}\right)^{3/5}
 \right],
 \label{eq:mainGGRWrate}
\end{equation}
for $M_{\rm 1loop}/\epsilon$ in the asymptotic precision regime. 
Here $M_{\rm 1loop}$ collects the derivative bounds and fixed coefficients of the finite integration regions. 
The count includes construction of the classical interpolation and quantum evaluation of its residual. 
The gate count additionally includes reversible evaluation of the spectrum, kernels, interpolation, and controlled rotations, as developed in Appendix~\ref{app:circuit}.

For an isotropic initial spectrum, rotational symmetry
reduces $P_{22}$ to two momentum coordinates, while
$P_{13}$ already has a one-dimensional radial
representation. 
Under the established $W_\infty^2$
bounds, their respective quantum integration exponents
are $1/2$ and $1/3$. 
The $3/5$ exponent above is a
conservative bound for the unreduced three-dimensional
representation. 
FAST-PT and FFTLog exploit further
convolution and spectral structure in the same
cosmological integrals~\cite{FASTPT,FFTLogLoops}.
The Sobolev quantum bound therefore establishes
applicability of the algorithm, but does not by
itself establish a computational advantage over
these specialized classical methods.

The same construction applies to higher-point GGRW statistics. 
Let
\begin{equation}
 \delta_R(\mathbf x,a)
 =\int_{\mathbb R^3}
 \frac{\mathrm d^3k}{(2\pi)^3}
 \exp\left(-\frac{k^2R^2}{4}\right)
 \mathrm e^{\mathrm i\mathbf k\cdot\mathbf x}
 \delta(\mathbf k,a)
 \label{eq:mainGaussianBall}
\end{equation}
be the density contrast smoothed over a Gaussian ball of radius $R$. 
The connected moment
$\langle\delta_R^n\rangle_c$ is obtained by attaching one Gaussian window to each external density field and summing the connected Wick contractions. 
At statistical loop order $L$, its growing-mode contribution has the form
\begin{equation}
 \left\langle\delta_R^n(a)\right\rangle_c^{(L)}
 =D_+^{2(n-1+L)}(a)\,C_{n,L}(R),
\end{equation}
where $C_{n,L}(R)$ is a finite sum of deterministic momentum integrals.

The benchmark is the regular growing solution before shell crossing. 
The Euler--Poisson equations supply the perturbative kernels on this branch. 
Their fixed-order statistical coefficients are the observables calculated here. 
Appendix~\ref{app:ggrw} gives the detailed kernel calculations, the role of cosmic expansion, and the behavior of density and velocity fields near classical singularities.

\subsection{Random-wave comparison}

I next examine cubic nonlinear Schr\"odinger evolution
with Gaussian random initial conditions.
The nonlinear interactions introduce oscillatory
phases whose resonance structure differs from the
momentum dependence of the GGRW gravitational kernels.
Both systems involve cancellations among perturbative
contributions, although their dominant mechanisms
differ. 
I consider the equation
\begin{equation}
 \mathrm i\partial_t\psi+\Delta\psi
 =\alpha|\psi|^2\psi,
 \label{eq:mainNLS}
\end{equation}
where $\alpha$ is the nonlinear coupling.
I take independent centered complex Gaussian initial
Fourier amplitudes on a periodic spatial domain,
as specified in Appendix~\ref{app:wavekinetic}.
The coefficient $\psi_{\mathbf k}(t)$ denotes
the mode with wave-vector $\mathbf k$.

The linear evolution contributes the phase
$\exp(-\mathrm i|\mathbf k|^2t)$. 
I remove it by defining the interaction-picture amplitude
\begin{equation}
 a_{\mathbf k}(t)
 =\exp(\mathrm i|\mathbf k|^2t)\psi_{\mathbf k}(t).
\end{equation}
The nonlinear equation becomes
\begin{equation}
 \partial_t a_{\mathbf k}
 =-\mathrm i\alpha
 \sum_{\mathbf k_1-\mathbf k_2+\mathbf k_3=\mathbf k}
 \exp(\mathrm it\Omega)
 a_{\mathbf k_1}\overline{a}_{\mathbf k_2}a_{\mathbf k_3},
 \label{eq:mainInteractionNLS}
\end{equation}
where the Fourier normalization is absorbed into the coupling and
\begin{equation}
 \Omega
 =|\mathbf k|^2-|\mathbf k_1|^2
 +|\mathbf k_2|^2-|\mathbf k_3|^2.
 \label{eq:mainOmega}
\end{equation}
The quantity $\Omega$ is the frequency mismatch between the outgoing wave and the three incoming waves. 
Momentum conservation fixes the corresponding relation among their wave-vectors.

I integrate the interaction-picture equation in time
and substitute lower-order amplitudes recursively.
Each cubic interaction contributes three incoming
fields and one interaction-time integral.
The statistical observable is the wave-action spectrum
$n_T(\mathbf k)=\mathbb E|a_{\mathbf k}(T)|^2$.
At fixed perturbative order, Wick's theorem contracts
the initial Gaussian amplitudes into covariance
factors, leaving deterministic momentum sums and
ordered time integrals. 
Their behavior in the weak-coupling, large-box, and long-time limits
underlies the derivation of wave kinetic theory.

The frequency mismatch introduces a new momentum structure. 
One interaction-time integration gives
\begin{equation}
 \mathcal R_T(\Omega)
 =\int_0^T\mathrm e^{\mathrm is\Omega}\,\mathrm ds
 =\frac{\mathrm e^{\mathrm iT\Omega}-1}
 {\mathrm i\Omega},
 \qquad
 \mathcal R_T(0)=T.
 \label{eq:mainFiniteTimeFactor}
\end{equation}
The apparent denominator singularity at $\Omega=0$ cancels against the numerator. 
The integral representation gives
\begin{equation}
 |\mathcal R_T(\Omega)|\le T,
 \qquad
 \left|
 \frac{\mathrm d^j\mathcal R_T}{\mathrm d\Omega^j}
 \right|
 \le\frac{T^{j+1}}{j+1}.
\end{equation}
At fixed $T$, the resonance factor and all its
derivatives with respect to $\Omega$ are bounded.
I use its Taylor expansion near $\Omega=0$ for
stable numerical evaluation. 
These bounds do not
by themselves control derivatives with respect
to the independent integration momenta, since
$\Omega$ depends quadratically on those momenta.
The required Sobolev estimates must include the
complete Gaussian-contracted integrand and the
initial wave-action spectrum. 
Moreover, the
derivative bounds grow as $T^{j+1}$ and are
not uniform on kinetic time scales.

At higher perturbative orders, additional cancellations arise between distinct diagrams. 
Individual paired diagrams can have large absolute values even when their signed sum is small. 
Deng and Hani identify families of such diagrams and organize their cancellation in the analysis of wave kinetic evolution \cite{DengHani2023,DengHaniMemoir}. 
Their higher-moment analysis extends the construction to the wave kinetic hierarchy and propagation of chaos \cite{DengHani2026}.

The two theories do not differ simply by whether cancellations occur between diagrams. 
In GGRW, symmetrization suppresses the coupling of large
nearly opposite momenta to a long-wavelength density perturbation. 
The equal-time power spectrum also exhibits leading infrared
cancellations between $P_{22}$ and $P_{13}$.
The cubic NLS interaction has no analogous
inverse-square hard-pair suppression.
Its kinetic-limit analysis instead requires
cancellations among families of paired diagrams
with distinct oscillatory phases, time integrals,
and combinatorial weights.

At fixed Fourier cutoff, Wick contraction gives
finite momentum sums and interaction-time integrals.
Appendix~\ref{app:wavekinetic} derives these
expressions and an elementary second-order
cancellation from particle-number conservation.
It does not establish the higher-order
cancellations required on kinetic time scales.
Applying the continuum quantum integration
algorithm of Section~\ref{sec:mainquantum}
requires additional convergence and momentum
derivative bounds for the completed expressions,
together with their reversible evaluation costs.
These bounds have not been established here
for NLS. 
The explicit quantum integration
estimate of Eq.~\eqref{eq:mainGGRWrate}
therefore remains specific to the one-loop
GGRW calculation.

\section{Outlook}
\label{sec:mainoutlook}

The first extension is to higher orders in gravitational perturbation theory. At one loop, I determined the soft and hard momentum behavior directly from the GGRW kernels $F_2^{(s)}$ and $F_3^{(s)}$. 
At higher loops, several internal momenta may become large simultaneously. 
Individual momenta may also remain large while their partial sums approach zero. 
These overlapping limits probe the complete structure of the symmetrized kernels. 
GGRW established the suppression associated with one large opposite-momentum pair through sixth order. 
A general treatment requires derivative bounds
for the complete higher-loop integrands, including
cancellations between diagrams where necessary.
For connected contributions through primordial
degree eight, Proposition~\ref{prop:ggrwdim}
gives the dimension bound $D\le12$, but does
not establish the required Sobolev regularity
in overlapping momentum limits. 
Establishing
these bounds, together with diagram-construction
and reversible-evaluation costs, would permit
a quantum resource analysis at higher
perturbative orders.

The next extension concerns short-distance effects
beyond the pressureless single-stream description. 
The pressureless Euler--Poisson description follows a single-stream fluid. Gravitational evolution eventually produces shell crossing, multi-streaming, and velocity dispersion. 
Short-distance dynamics then feeds back into the evolution of long-wavelength density fluctuations. 
A complete statistical calculation must account for this feedback. 
The effective field theory of large-scale structure
describes this feedback through effective stresses,
counterterms, and stochastic contributions
\cite{Abolhasani2016}. 
Deterministic effective
interactions modify the perturbative kernels,
while stochastic stresses require additional
correlation functions beyond those specified
by the primordial Gaussian covariance.
The effective coefficients must also be
matched to short-distance physics or supplied
as input. 
I aim to incorporate these contributions
into the fixed-order statistical calculation,
including the costs of their statistical
and effective-theory inputs.

This extension brings renormalization into the computational problem. Introduce a separation scale $\Lambda$ between resolved long-wavelength modes and the short-distance dynamics represented by effective interactions. 
Loop integrals and effective coefficients depend
separately on $\Lambda$. 
After matching the effective coefficients, their combined contribution to a physical observable must be independent of
$\Lambda$ up to terms beyond the retained perturbative accuracy.
I will examine the cancellation of cutoff dependence, the momentum structure of the required counterterms, and the influence of finite smoothing windows. 

Mass and momentum conservation constrain the
allowed long-wavelength terms and suppress
the response to certain short-scale
configurations. Cutoff independence of the
integrated observable does not by itself
bound the derivatives or intermediate
arithmetic magnitudes of its constituent
expressions. I will examine whether the
combined loop and counterterm contributions
admit controlled Sobolev and reversible-evaluation
bounds as $\Lambda$ varies within the
effective theory's domain. This connects
ultraviolet matching to the numerical
complexity of renormalized observables.

A separate problem is the extension from individual perturbative coefficients to complete nonlinear statistics. 
At fixed order, the number of interaction diagrams is finite. 
As the order increases, the number of nonlinear trees and Gaussian pairings grows rapidly. 
Perturbative truncation introduces an additional error beyond numerical integration. 
I therefore seek bounds on the remainder of the expansion for specified observables and time intervals. 
The three-loop matter power spectrum exhibits
asymptotic behavior at late times, even on scales
where linear perturbations remain small
\cite{BlasGarnyKonstandin2014}.
The behavior of high-order coefficients will
determine the usefulness of resummation and
other reorganizations of the series.
Recursive evaluation of diagram families, their symmetry relations, and their cancellations may reduce the cost of this calculation. 
The next objective is an error-controlled approximation in which perturbative truncation, diagram evaluation, ultraviolet matching, and numerical integration are treated within one complexity estimate.

Primordial non-Gaussianity introduces higher
connected correlations in the initial density field. 
At fixed perturbative order, these correlations replace Gaussian pairings by the corresponding moment-cumulant partitions. 
The resulting expressions remain deterministic integrals. 
Their convergence and derivative bounds depend on the momentum structure of the initial cumulant kernels. 
This extension would permit calculation of
fixed-order contributions to observables
sensitive to primordial non-Gaussianity,
provided the required initial cumulant
spectra and their momentum regularity
are specified.
The same framework also accommodates more general cosmological expansion histories, for which the linear propagator and interaction kernels carry explicit time dependence.

These developments lead to the central computational question. 
The present algorithm establishes a quantum upper bound for fixed-order integrals with verified derivative bounds and efficient reversible evaluation. 
A complete complexity analysis must include
the construction of interaction kernels,
the number of diagrams, the cost of
preserving their cancellations, the
$r^{D_\sigma}$ coherent interpolation
overhead, and the arithmetic precision
required to resolve small differences
between large contributions.
The resulting algorithm must be compared with classical methods that exploit the same analytic structure, including specialized quadrature, spectral integration, and convolution techniques. 
A genuine quantum advantage for a physical class of observables requires an asymptotic separation under a common input model. Establishing such a separation is a principal objective of the next stage.


\section*{Acknowledgment}

I thank the participants in the Fields Institute's 2026 program
``Quantum Algorithm for Differential Equations'' (organized by
Ala Shayeghi, David Fernandez, and Nathan Wiebe) for stimulating
discussions. I am particularly grateful to Hari Krovi, Sofia Simon,
and Yuan Su for useful exchanges. I acknowledge that this research was undertaken in part at,
and financially supported by, the Institute for Pure \&
Applied Mathematics (IPAM, USA), the Simons Institute for the
Theory of Computing (SIfTC, USA), and the Fields Institute
for Research in Mathematical Sciences (FIRMS, Canada).
This work was also supported by the National Research
Foundation of Korea (NRF), Grant No. RS-2021-NR060112.

\section*{AI Statement}

I used ChatGPT 5.6 to generate visualization of Figure 1.

\appendix

\section{Deriving the integrals and bounding their derivatives}
\label{app:graphdetails}

I derive the deterministic integral representation used in
Sections~\ref{sec:maingraph} and \ref{sec:mainquantum}.
At fixed perturbative order, repeated substitution of the nonlinear
evolution equation expresses the evolved fields as polynomials in
their initial amplitudes. 
Gaussian averaging contracts these
amplitudes into covariance functions and leaves momentum and time
integrals. 
I combine the terms required by symmetry and conservation
laws before establishing convergence and derivative bounds for the
resulting integrands.

\subsection{Perturbative expansion and Gaussian averaging}

Consider $m$ fields $u_a(\mathbf{x},t)$ in $d$ spatial dimensions,
evolving on $\mathbb{R}^d$ or a periodic domain $\mathbb{T}^d$.
I use continuum Fourier notation below. 
On a periodic domain,
the momentum integrals become Fourier sums with the corresponding
volume normalization. 
The evolution equation is
\begin{align}
 \partial_t\widehat u_a(\mathbf{k},t)
 &=
 \sum_{b=1}^{m}
 L_{ab}(\mathbf{k},t)\widehat u_b(\mathbf{k},t)
 \nonumber\\
 &\quad+
 \sum_{q=2}^{p}g_q
 \sum_{b_1,\ldots,b_q=1}^{m}
 \int
 \left[
 \prod_{j=1}^{q-1}
 \frac{\mathrm{d}^d k_j}{(2\pi)^d}
 \right]
 V^{(q)}_{a;b_1\cdots b_q}
 (\mathbf{k}_1,\ldots,\mathbf{k}_q;t)
 \prod_{j=1}^{q}
 \widehat u_{b_j}(\mathbf{k}_j,t),
 \label{eq:generalPDE}
\end{align}
where
\begin{equation}
 \mathbf{k}_q
 =
 \mathbf{k}-\sum_{j=1}^{q-1}\mathbf{k}_j.
\end{equation}
The matrix $L_{ab}$ governs linear propagation and component
mixing. 
The interaction kernel $V^{(q)}$ couples $q$ incoming
fields to one outgoing field, $g_q$ is its coupling constant,
and $p$ is the maximal polynomial degree. 
Spatial derivatives
become momentum factors, while constraints can introduce inverse
momentum powers and projection operators. 
I retain these factors in the interaction kernels.

The linear propagator satisfies
\begin{equation}
 \partial_tS(t,s;\mathbf{k})
 =
 L(\mathbf{k},t)S(t,s;\mathbf{k}),
 \qquad
 S(s,s;\mathbf{k})=I.
 \label{eq:propagator}
\end{equation}
Its matrix element $S_{ab}(t,s;\mathbf{k})$ propagates component
$b$ at time $s$ into component $a$ at time $t$.
I prescribe random initial data,
\begin{equation}
 u_a(\mathbf{x},0)=\xi_a(\mathbf{x}),
\end{equation}
with a centered, translation-invariant Gaussian law $\mu_0$.
The Fourier covariance is
\begin{equation}
 \mathbb{E}_{\mu_0}
 \left[
 \widehat\xi_a(\mathbf{k})
 \widehat\xi_b(\mathbf{k}')
 \right]
 =
 (2\pi)^d
 \delta^{(d)}(\mathbf{k}+\mathbf{k}')
 C_{ab}(\mathbf{k}).
 \label{eq:covariance}
\end{equation}
For real fields, the covariance obeys
$C_{ab}(\mathbf{k})=C_{ba}(-\mathbf{k})$ and the
corresponding positivity conditions. 
For complex fields,
I include each field and its conjugate among the
components entering the covariance matrix.
Wick's theorem then determines all higher initial
moments from $C_{ab}$.

I express the observable as a product of $n$
linear measurements of the evolved fields,
\begin{equation}
 \mathcal{O}[u(T)]
 =
 \prod_{j=1}^{n}
 \left[
 \sum_{a=1}^{m}
 \int
 \frac{\mathrm{d}^d k}{(2\pi)^d}
 w_{j,a}(\mathbf{k})
 \widehat u_a(\mathbf{k},T)
 \right].
 \label{eq:observable}
\end{equation}
The weights $w_{j,a}$ select field components and momentum
windows. 
Their choices determine smoothed moments, Fourier
correlations, and projected observables. 
Connected correlations
follow from combinations of the corresponding moments.

I multiply the nonlinear part of Eq.~\eqref{eq:generalPDE}
by a formal parameter $z$ while retaining the physical
couplings $g_q$. 
I then expand
\begin{equation}
 \widehat u(\mathbf{k},t;z)
 =
 \sum_{r=0}^{\infty}
 z^r\widehat u^{[r]}(\mathbf{k},t).
 \label{eq:series}
\end{equation}
The coefficient $\widehat u^{[r]}$ contains exactly $r$
nonlinear interaction vertices. 
The zeroth-order field is
\begin{equation}
 \widehat u_a^{[0]}(\mathbf{k},t)
 =
 \sum_{b=1}^{m}
 S_{ab}(t,0;\mathbf{k})
 \widehat\xi_b(\mathbf{k}).
 \label{eq:u0}
\end{equation}
For a quadratic interaction, iterating Duhamel's formula gives
\begin{align}
 \widehat u_a^{[r]}(\mathbf{k},t)
 &=
 g_2\int_0^t\mathrm{d}s
 \sum_{a'=1}^{m}
 S_{aa'}(t,s;\mathbf{k})
 \sum_{\substack{r_1,r_2\ge0\\r_1+r_2=r-1}}
 \sum_{b,c=1}^{m}
 \nonumber\\
 &\quad\times
 \int\frac{\mathrm{d}^d q}{(2\pi)^d}
 V^{(2)}_{a';bc}
 (\mathbf{q},\mathbf{k}-\mathbf{q};s)
 \nonumber\\
 &\quad\times
 \widehat u_b^{[r_1]}(\mathbf{q},s)
 \widehat u_c^{[r_2]}(\mathbf{k}-\mathbf{q},s),
 \qquad r\ge1.
 \label{eq:quadraticrec}
\end{align}
The time $s$ locates the last interaction before observation
at $t$. 
The incoming fields contain $r_1$ and $r_2$
earlier vertices, whose orders sum to $r-1$.
For a vertex of degree $q$, the corresponding condition is
\begin{equation}
 r_1+\cdots+r_q=r-1.
\end{equation}
Repeated substitution thus produces rooted interaction
trees with internal vertex degrees between two and $p$.

The order-$K$ coefficient of the requested statistic is
\begin{equation}
 Q_K(T)
 =
 [z^K]\,
 \mathbb{E}_{\mu_0}
 \left[\mathcal{O}[u(T;z)]\right].
 \label{eq:QK}
\end{equation}
Here $[z^K]$ extracts the coefficient of $z^K$.
The integer $K$ counts the total interaction vertices
distributed among the $n$ measured fields, with the
physical couplings included in $Q_K$.
Each contribution contains $n$ rooted trees.
An interaction vertex contributes its kernel and time
integral, an internal line contributes a propagator,
and each leaf carries an initial Fourier amplitude.
For quadratic evolution, a tree with $r$ vertices has
$r+1$ leaves. An order-$K$ contribution to an $n$-point
observable therefore contains $K+n$ initial amplitudes.
For interactions of degree at most $p$, the number of
leaves satisfies
\begin{equation}
 N_{\mathrm{leaf}}
 \le n+K(p-1).
\end{equation}

I average these amplitudes using Wick's theorem. 
For $2s$ centered Gaussian Fourier amplitudes,
\begin{equation}
 \mathbb{E}_{\mu_0}
 \left[
 \prod_{j=1}^{2s}
 \widehat\xi_{a_j}(\mathbf{k}_j)
 \right]
 =
 \sum_{\mathcal P}
 \prod_{(i,j)\in\mathcal P}
 \mathbb{E}_{\mu_0}
 \left[
 \widehat\xi_{a_i}(\mathbf{k}_i)
 \widehat\xi_{a_j}(\mathbf{k}_j)
 \right],
\end{equation}
where $\mathcal P$ runs over all pairings. 
Odd centered Gaussian moments vanish. 
Every pairing introduces a
covariance factor and a momentum-conserving delta function.
The interaction vertices impose additional momentum
constraints. 
After eliminating the dependent momenta,
each fully contracted diagram $G$ contributes
\begin{equation}
 I_G
 =
 \int_{\mathcal D_G}
 A_G(\mathbf{q},\mathbf{t})\,
 \mathrm{d}^{D_{q,G}}q\,
 \mathrm{d}^{D_{t,G}}t.
 \label{eq:graphintegral}
\end{equation}
The variables $\mathbf{q}$ collect the independent
momentum coordinates and $\mathbf{t}$ the remaining
interaction times. 
Their dimensions are $D_{q,G}$
and $D_{t,G}$.

The diagram amplitude combines the covariance,
vertex, propagator, and observable factors as
\begin{equation}
 A_G
 =
 \operatorname{Contr}
 \left[
 \left(\prod_{e\in E_C(G)}C_e\right)
 \left(\prod_{v\in V(G)}g_{q_v}V_v\right)
 \left(\prod_{\ell\in E_S(G)}S_\ell\right)
 \left(\prod_{j=1}^{n}w_j\right)
 \right].
 \label{eq:graphamplitude}
\end{equation}
The operation $\operatorname{Contr}$ sums internal
component indices. 
The sets $E_C(G)$, $V(G)$, and
$E_S(G)$ contain covariance lines, interaction
vertices, and propagator lines. 
The complete coefficient
also includes the combinatorial weights and signs.

Interaction times retain their ordering along each
tree branch. 
For a branch with $s$ successive vertices,
\begin{equation}
 0<t_s<\cdots<t_1<T.
\end{equation}
Translation-invariant Fourier correlations contain
an overall momentum delta function. 
I remove this
distributional factor when defining reduced correlations.
For smoothed observables, the external momenta are instead
integrated against the prescribed windows.

\begin{proposition}[Reduction to integrals at fixed order]
\label{prop:graphcompress}
Fix the spatial dimension $d$, field number $m$,
maximal interaction degree $p$, observable degree $n$,
and perturbative order $K$. 
Introduce finite momentum
regulators and a finite observation time $T$. 
Assume
that the regularized initial-value problem admits
the perturbative construction above.

Then $Q_K(T)$ is a finite linear combination of
deterministic momentum and time integrals of the form
\eqref{eq:graphintegral}. 
On a finite periodic domain
with a Fourier cutoff, these expressions contain finite
momentum sums and time integrals.

The number of independent integration coordinates is
bounded in terms of $d$, $p$, $n$, and $K$,
independently of the number of spatial grid points
or Fourier modes. 
The integral values and their
evaluation costs can depend on the regulators and
physical input.
\end{proposition}

\begin{proof}
An order-$K$ contribution contains $K$ interaction
vertices distributed among $n$ observable roots.
Since every vertex has at most $p$ incoming branches,
the number of leaves is at most $n+K(p-1)$.
There are finitely many corresponding tree tuples
and Gaussian pairings.

Wick contraction introduces covariance factors and
momentum constraints. 
Momentum conservation at the
vertices supplies further linear constraints.
Before eliminating them, the number of momentum
coordinates is at most $d[n+K(p-1)]$, while the
number of interaction times is $K$. 
Hence
\begin{equation}
 D_G
 \le d[n+K(p-1)]+K.
\end{equation}
Eliminating dependent momenta can only reduce this
dimension. 
Increasing the Fourier cutoff enlarges
the summation range or integration domain without
changing the number of coordinates.
\end{proof}

The graph count enters the preprocessing cost.
For quadratic dynamics, the number of ordered
binary trees with $r$ vertices is the Catalan number
\begin{equation}
 C_r
 =
 \frac{1}{r+1}\binom{2r}{r},
 \qquad
 C_r\sim\frac{4^r}{\sqrt{\pi}\,r^{3/2}}.
\end{equation}
Distributing $K$ vertices among $n$ roots gives
$\binom{K+n-1}{n-1}$ assignments of vertex counts.
Since $C_r\le4^r$, the number of tree tuples obeys
\begin{equation}
 N_{\mathrm{tree}}(K,n)
 \le
 4^K\binom{K+n-1}{n-1}.
\end{equation}
For quadratic evolution with even $K+n$,
Wick's theorem generates at most $(K+n-1)!!$
pairings. 
The number of raw graph topologies
therefore satisfies
\begin{equation}
 N_{\mathrm{graph}}(K,n)
 \le
 4^K
 \binom{K+n-1}{n-1}
 (K+n-1)!!.
 \label{eq:precrude}
\end{equation}
For quadratic evolution with odd $K+n$, the Gaussian
expectation vanishes. 
For higher-degree interactions,
Wick's parity condition depends on the actual number
of initial fields rather than $K+n$. 
Component
summations and arithmetic operations add further
costs to this topology count.

I generate the trees, perform Gaussian contractions,
eliminate dependent momenta, and simplify the resulting
integrands classically. I denote this cost by
\begin{equation}
 C_{\mathrm{pre}}(K,n;\mathcal I,b),
\end{equation}
where $\mathcal I$ specifies the interaction kernels,
covariance data, and regulators, while $b$ denotes
the arithmetic precision.

Before estimating the momentum integrals, I identify
cancellations among diagram contributions.
When these cancellations are required for convergence,
controlled derivatives, or stable evaluation, I express
the affected terms on a common integration domain.
Separately controlled contributions may remain separate,
particularly when they admit lower-dimensional integrals.
The relevant cancellations can arise from permutation
symmetry, transverse projection, parity, or complete
time integrations of oscillatory interactions.
For a family $B$ of diagrams combined in this manner,
including the required changes of variables and Jacobians,
I form
\begin{equation}
 A_B(\mathbf{q},\mathbf{t})
 =
 \sum_{G\in B}
 c_GA_G(\mathbf{q},\mathbf{t}),
 \label{eq:bundle}
\end{equation}
where $c_G$ contains their combinatorial weights
and signs. Each family includes the terms needed
for the cancellation identities used in its momentum
bounds. Individual terms can diverge or possess
large asymptotic contributions even when $A_B$
remains finite. Taking absolute values before
combining these terms can destroy this suppression.
I preserve the cancellations in numerical evaluation
through algebraic simplification or local expansions
where direct subtraction would lose precision.
The construction and simplification of these
diagram groups are included in $C_{\mathrm{pre}}$.

\subsection{Changes of variables and derivative bounds}

I now establish the regularity required for quantum
integration. 
The convergence and differentiability
of the grouped amplitudes depend on their behavior
near soft momenta, large momenta, vanishing partial
momentum sums, and resonances. 
I divide each domain
into finitely many regions adapted to these configurations
and introduce maps
\begin{equation}
 \Phi_\sigma:
 (0,1)^{D_\sigma}
 \longrightarrow
 \mathcal D_{B,\sigma}.
 \label{eq:sectormap}
\end{equation}
Where regions overlap, I use smooth weights
$\chi_\sigma$ forming a partition of unity.
The transformed integrand is
\begin{equation}
 f_\sigma(x)
 =
 \left[\chi_\sigma A_B\right]
 \bigl(\Phi_\sigma(x)\bigr)
 \left|\det D\Phi_\sigma(x)\right|.
 \label{eq:sectorfun}
\end{equation}
The sum of the sector integrals equals the original
grouped integral.

Ordered time integrations admit an elementary
transformation. 
For $0<t_s<\cdots<t_1<T$, set
\begin{equation}
 t_1=Ty_1,\qquad
 t_2=t_1y_2,\qquad
 \ldots,\qquad
 t_s=t_{s-1}y_s.
 \label{eq:simplexmap}
\end{equation}
The variables $y_j$ range independently over $(0,1)$,
and the Jacobian is
\begin{equation}
 \left|
 \frac{\partial(t_1,\ldots,t_s)}
 {\partial(y_1,\ldots,y_s)}
 \right|
 =
 T^s\prod_{j=1}^{s-1}y_j^{s-j}.
\end{equation}
The time-ordering constraints become polynomial weights
on a cube.

For momentum integrations, I use radial variables,
angular charts, compactification, and local changes
of coordinates to separate endpoint powers and logarithms
from the remaining regular factors.

\begin{definition}[Integrable endpoint representation]
\label{def:resolvable}
A grouped integral has a resolved endpoint
representation of order $r$ if its domain admits
a finite collection of coordinate regions of
the form \eqref{eq:sectormap} and, in each region,
the transformed integrand has the form
\begin{align}
 f_\sigma(x)
 &=
 \sum_{\nu=1}^{J_\sigma}
 \left[
 \prod_{j=1}^{D_\sigma}
 x_j^{a_{\sigma\nu j}}
 (\log x_j)^{m_{\sigma\nu j}}
 \right]
 \nonumber\\
 &\qquad\times
 g_{\sigma\nu}(x).
 \label{eq:polyhom}
\end{align}
Every exponent satisfies $a_{\sigma\nu j}>-1$,
every $m_{\sigma\nu j}$ is a nonnegative integer,
and each regular factor belongs to
\begin{equation}
 g_{\sigma\nu}
 \in C^r([0,1]^{D_\sigma})
\end{equation}
with bounded derivatives through total order $r$.

The coordinate maps, endpoint exponents, regular
factors, and their evaluation formulas are supplied
as part of the representation.
\end{definition}

The condition $a_{\sigma\nu j}>-1$ makes each
power-logarithm factor integrable at $x_j=0$.
Since the regular factors are bounded, every term
in Eq.~\eqref{eq:polyhom} is absolutely integrable.
Other boundary singularities must be brought to
the same form by the local coordinates.

The representation is an analytical property of the
completed physical integrand. 
It must be derived
from the interaction kernels, propagators, covariance,
and observable weights. 
In particular, an asymptotic
bound on the value of an integrand does not imply
the derivative bounds needed below. 
Sector decomposition
can extract endpoint powers from suitable rational
and algebraic integrals \cite{BognerWeinzierl}.
Transcendental factors and cancellation identities
require corresponding analysis.

The endpoint representation controls regularity.
Finite-precision evaluation additionally requires
a formula that preserves the cancellations.

\begin{definition}[Stable evaluation of a cancelling sum]
\label{def:stablenormal}
A transformed integrand admits stable evaluation
if its complete expression can be written as
\begin{equation}
 f_\sigma(x)
 =
 \sum_{a=1}^{J_\sigma}
 c_a\prod_{b=1}^{F_a}h_{ab}(x),
 \label{eq:stableform}
\end{equation}
where the elementary factors and intermediate
arithmetic operations admit certified absolute-error
evaluation.

Every cancellation required to remove an apparent
pole or a leading asymptotic contribution is represented
algebraically or by a local expansion with a controlled
remainder. 
The intermediate arithmetic magnitudes
are bounded for the specified evaluation procedure.
\end{definition}

I denote an upper bound on these intermediate magnitudes
by $B_{{\rm abs},\sigma}$. 
It determines the arithmetic
precision needed to evaluate the complete sum, whereas
the derivative norm determines interpolation accuracy.
A small final value can require high precision if it
results from cancellation between large intermediate
terms.

I next show how an integrable power-logarithm endpoint
can be transformed into a function with bounded
derivatives.

\begin{lemma}[Bounded derivatives after a power substitution]
\label{lem:smoothing}
Let
\begin{equation}
 h(x)
 =
 x^a(\log x)^m g(x),
 \qquad a>-1,
\end{equation}
where $m$ is a nonnegative integer and
$g\in C^r([0,1])$. 
Choose a positive integer
$s$ such that
\begin{equation}
 s(a+1)-1>r.
 \label{eq:scondition}
\end{equation}
Under $x=y^s$, including the Jacobian,
the transformed integrand is
\begin{equation}
 \widetilde h(y)
 =
 s^{m+1}
 y^{s(a+1)-1}
 (\log y)^m g(y^s).
 \label{eq:smoothedh}
\end{equation}
It extends to a function in $C^r([0,1])$.
\end{lemma}

\begin{proof}
Set $b=s(a+1)-1$. 
Differentiating
$y^b(\log y)^m$ $\ell$ times gives
a finite sum of terms
\begin{equation}
 y^{b-\ell}(\log y)^{m'},
 \qquad 0\le m'\le m.
\end{equation}
For $\ell\le r$, the condition $b>r$
implies $b-\ell>0$. 
Every such term
therefore vanishes as $y\to0$.

The composition $g(y^s)$ belongs to
$C^r([0,1])$. 
Leibniz' rule then gives
continuous extensions of all derivatives
of $\widetilde h$ through order $r$.
\end{proof}

The substitution also gives a quantitative
derivative bound.

\begin{lemma}[Derivative bound after substitution]
\label{lem:smoothingnorm}
Under the assumptions of Lemma~\ref{lem:smoothing}, set
\begin{equation}
 b=s(a+1)-1,
 \qquad
 \delta=b-r>0.
\end{equation}
There is a constant $C_{r,m}$ depending only
on $r$ and $m$ such that
\begin{align}
 \|\widetilde h\|_{C^r([0,1])}
 &\le
 C_{r,m}s^{m+r+1}(1+b)^r
 \nonumber\\
 &\quad\times
 (1+\delta^{-m})
 \|g\|_{C^r([0,1])}.
 \label{eq:smoothingnormbound}
\end{align}
For $m=0$, the factor $1+\delta^{-m}$
is absorbed into $C_{r,0}$.
\end{lemma}

\begin{proof}
For $\eta>0$ and an integer $m'\ge1$,
\begin{equation}
 \sup_{0<y\le1}
 y^\eta|\log y|^{m'}
 =
 \left(\frac{m'}{e\eta}\right)^{m'}.
\end{equation}
For $m'=0$, the supremum is one.
After at most $r$ derivatives of
$y^b(\log y)^m$, the remaining power
of $y$ is at least $b-r=\delta$.
The preceding identity bounds the
logarithmic factors by a constant
depending on $m$ times
$1+\delta^{-m}$.

Differentiation of $y^b$ contributes
products of at most $r$ factors,
each bounded by $1+b$. The chain
rule also gives
\begin{equation}
 \left\|
 \frac{\mathrm{d}^{\ell}}{\mathrm{d}y^\ell}
 g(y^s)
 \right\|_\infty
 \le
 C_r s^\ell
 \|g\|_{C^\ell([0,1])},
 \qquad 0\le\ell\le r.
\end{equation}
Leibniz' rule, together with the
prefactor $s^{m+1}$, yields
Eq.~\eqref{eq:smoothingnormbound}.
\end{proof}

I apply the substitution coordinatewise to
Eq.~\eqref{eq:polyhom}. 
For every sector $\sigma$
and coordinate $j$, choose a positive integer
$s_{\sigma j}$ satisfying
\begin{equation}
 s_{\sigma j}(a_{\sigma\nu j}+1)-1>r
 \qquad
 \text{for every }\nu,
\end{equation}
and set
\begin{equation}
 x_j=y_j^{s_{\sigma j}}.
\end{equation}
Since the number of endpoint terms is finite,
one exponent $s_{\sigma j}$ can satisfy all of
them. 
The Jacobian is
\begin{equation}
 \prod_{j=1}^{D_\sigma}
 s_{\sigma j}
 y_j^{s_{\sigma j}-1}.
\end{equation}
The regular factors become
\begin{equation}
 g_{\sigma\nu}
 \left(
 y_1^{s_{\sigma1}},
 \ldots,
 y_{D_\sigma}^{s_{\sigma D_\sigma}}
 \right).
\end{equation}
The multivariable chain rule bounds their
derivatives through total order $r$.
Combining these bounds with the one-dimensional
endpoint estimates gives the following result.

\begin{corollary}[Sobolev bound for the transformed integrals]
\label{cor:sobolev}
Suppose a grouped integral has a finite resolved
endpoint representation of order $r$ in the sense
of Definition~\ref{def:resolvable}. 
Apply
coordinatewise power substitutions satisfying
the preceding inequalities for every endpoint term.

Then the fully transformed integrand belongs to
\begin{equation}
 W_\infty^r([0,1]^{D_\sigma})
\end{equation}
and admits a finite bound
\begin{equation}
 \|f_\sigma\|_{W_\infty^r}
 \le M_\sigma.
\end{equation}
Here $f_\sigma$ denotes the integrand after all
substitutions have been incorporated into the
coordinate map. 
The same function belongs to
$W_p^r$ for every finite $p\ge1$.
\end{corollary}

The constant $M_\sigma$ includes the derivatives
of the regular factors, endpoint powers, logarithms,
power substitutions, and Jacobians. 
Increasing a
smoothing exponent can improve endpoint regularity
while increasing this constant. 
I retain its actual
value in the integration cost.

The construction of an endpoint representation
requires analysis of the physical integrand.
Once the representation and stable evaluation formula
are supplied, their derivative and arithmetic bounds
can be verified numerically.

\begin{proposition}[Verification of a resolved integral]
\label{prop:certcompiler}
Fix perturbative order $K$, observable degree $n$,
and derivative order $r$. 
Consider an integration
region with the endpoint representation of
Definition~\ref{def:resolvable} and the stable
evaluation formula of Definition~\ref{def:stablenormal}.

Assume the regular factors and their derivatives
through order $r$ admit effective validated interval
enclosures on the closed cube. 
Assume the evaluation
formula has certified denominator bounds, branch
domains, and local representations at its removable
singularities.

Then validated interval calculations, together with
Lemma~\ref{lem:smoothingnorm}, produce finite bounds
\begin{equation}
 M_\sigma
 \ge
 \|f_\sigma\|_{W_\infty^r}
\end{equation}
and $B_{{\rm abs},\sigma}$ on intermediate
arithmetic magnitudes.

I denote the verification cost by
$C_{\rm cert}(K,n,r;\mathcal I,b)$,
where $b$ is the working precision.
\end{proposition}

\begin{proof}
Differentiate the supplied regular representation
through order $r$. 
Lemma~\ref{lem:smoothingnorm}
bounds the explicit endpoint factors, while the
assumed interval enclosures bound the regular
factors and their derivatives.

The certified denominator and branch conditions
keep the arithmetic operations within their
domains. 
At removable singularities, use the
supplied regular expansions with controlled
remainders. 
Combine the resulting bounds by
interval arithmetic with outward rounding.
A finite subdivision of the compact regular
domain, when needed, gives enclosures for every
derivative and intermediate quantity. 
Their upper bounds yield $M_\sigma$ and
$B_{{\rm abs},\sigma}$.
\end{proof}

The proposition verifies a supplied representation.
Its hypotheses require the cancellation identities,
coordinate maps, regular factors, and derivative
enclosures to have been established for the selected
integrand. 
They do not assert an automatic construction
for arbitrary nonlinear PDEs.

For quantum evaluation, I represent each real
transformed integrand by a reversible circuit
\begin{equation}
 U_{f_\sigma}:
 |x\rangle|0\rangle
 \longmapsto
 |x\rangle
 |\widetilde f_\sigma(x)\rangle,
 \label{eq:foracle}
\end{equation}
where $\widetilde f_\sigma(x)$ approximates
$f_\sigma(x)$ to a prescribed absolute error.
Complex integrands are evaluated through their
real and imaginary components.

The circuit computes the coordinate transformations
and Jacobians, evaluates the propagators, covariance
factors, interaction kernels, and observable windows,
and assembles the completed diagram sums. 
Reversible arithmetic produces the output and uncomputes its
temporary registers. 
I denote the gate cost of one evaluation at precision $b$ by
\begin{equation}
 C_{{\rm eval},\sigma}(b).
\end{equation}

The Sobolev constant $M_\sigma$ controls the
interpolation error, while
$B_{{\rm abs},\sigma}$ controls the arithmetic
range needed for accurate evaluation of the
completed integrand. 
I therefore retain
$C_{\mathrm{pre}}(K,n;\mathcal I,b)$,
$C_{\mathrm{cert}}(K,n,r;\mathcal I,b)$,
and $C_{{\rm eval},\sigma}(b)$ as distinct
resources. 
Appendix~\ref{app:circuit} derives
the quantum integration cost from these data.


\section{Quantum circuit and its cost}
\label{app:circuit}

I construct the quantum integration circuit for the deterministic
integrals derived in Appendix~\ref{app:graphdetails}. 
At fixed
perturbative order, the interaction diagrams and Gaussian
contractions give finitely many integrals. 
I assume that the
required cancellations have been performed and that the
transformed integrands have certified derivative bounds.
These bounds determine the integration rate, while the
explicit integrand formulas determine its gate and
arithmetic costs.

\subsection{Classical interpolation and quantum estimation of its residual}

Consider
\begin{equation}
 I_D(f)=\int_{[0,1]^D}f(x)\,\mathrm{d}^D x,
\end{equation}
where $D$ is the integration dimension.
I take $f$ to be real-valued.
Complex integrals are evaluated through
their real and imaginary parts.

For $f\in W_p^r([0,1]^D)$ with $r/D>1/p$,
point evaluation is continuous.
A suitable classical
quadrature rule $J_\ell$ at resolution $2^{-\ell}$
satisfies
\begin{equation}
 |I_D(f)-J_\ell f|
 \le
 C_{D,r,p}2^{-r\ell}\|f\|_{W_p^r}.
 \label{eq:detSob}
\end{equation}
Quantum integration improves the estimation of the
successive quadrature corrections by quantum summation.
The construction and its query bounds were developed by
Novak and Heinrich
\cite{Novak2001,Heinrich2002,Heinrich2003}.
For $2<p<\infty$ and $r/D>1/p$, the optimal worst-case quantum
query error is \cite{Heinrich2003}
\begin{equation}
 e_n^{\mathrm q}
 \left(I_D,B(W_p^r)\right)
 =
 \Theta\left(n^{-r/D-1}\right).
 \label{eq:HeinrichExact}
\end{equation}
Here $B(W_p^r)$ denotes the unit Sobolev ball,
and $e_n^{\mathrm q}$ is the smallest worst-case
error achievable with $n$ quantum function queries
and fixed success probability.
The upper and lower
bounds have the same exponent for this function
class.

\begin{proposition}[Quantum integration with bounded Sobolev norm]
\label{prop:qsector}
Let $f\in W_p^r([0,1]^D)$, where $2<p<\infty$
and $r/D>1/p$.
If
\begin{equation}
 \|f\|_{W_p^r}\le M,
\end{equation}
then $I_D(f)$ can be estimated to additive error
$\epsilon$, with fixed success probability, using
\begin{equation}
 N_{\mathrm q}
 =
 O_{D,r,p}\left[
 \max\left\{
 1,
 \left(\frac{M}{\epsilon}\right)^{D/(D+r)}
 \right\}
 \right]
 \label{eq:qsectorcost}
\end{equation}
quantum function queries.
\end{proposition}

\begin{proof}
For $M>0$, apply the upper bound in
Eq.~\eqref{eq:HeinrichExact} to $f/M$, with
target error $\epsilon/M$.
Solving
$n^{-1-r/D}=O(\epsilon/M)$ gives the stated
query count.
If $M\le\epsilon$, the zero
estimate meets the requested absolute accuracy.
\end{proof}

The proposition treats function evaluation as a query.
For the PDE integrals, that query must be implemented
from their interaction kernels, covariance factors,
propagators, and coordinate maps.
I give an explicit
construction for the stronger regularity class
\begin{equation}
 f:[0,1]^D\longrightarrow\mathbb R,
 \qquad
 \|f\|_{W_\infty^r}\le M,
 \qquad r\ge2.
 \label{eq:winftyassumption}
\end{equation}
Throughout the precision analysis, $D$ and $r$ are fixed.
The case $M=0$ is trivial, so I assume $M>0$ below.

Divide the cube into cells of side length
$h=2^{-m}$.
On each cell, construct the
tensor-product nodal interpolant of degree
$r-1$ in each coordinate, using consistent
nodes on shared faces.
The resulting interpolant
$\Pi_hf$ is continuous and satisfies
\begin{equation}
 \|f-\Pi_hf\|_\infty
 \le c_{D,r}^{(0)}Mh^r
 \label{eq:interpbound}
\end{equation}
and, within each cell,
\begin{equation}
 \|\nabla(f-\Pi_hf)\|_\infty
 \le c'_{D,r}Mh^{r-1}.
 \label{eq:residuallip}
\end{equation}
Since the interpolant is continuous, the second
estimate also gives a global Lipschitz bound
by subdividing line segments at cell boundaries.

Define
\begin{equation}
 R_h(x)=f(x)-\Pi_hf(x)
 \label{eq:residualdef}
\end{equation}
and choose
\begin{equation}
 B_h=2c_{D,r}^{(0)}Mh^r.
\end{equation}
The interpolation constant is taken positive.
Then
\begin{equation}
 |R_h(x)|\le\frac{B_h}{2}.
\end{equation}
The integral separates exactly.
\begin{equation}
 I_D(f)=I_h+I_D(R_h),
 \qquad
 I_h=\int_{[0,1]^D}\Pi_hf(x)\,\mathrm{d}^D x.
 \label{eq:coarseintegral}
\end{equation}

I calculate $I_h$ classically by integrating the
interpolation basis functions.
The number of
distinct nodal evaluations is
\begin{equation}
 N_h=O_{D,r}(h^{-D}).
 \label{eq:coarsequeries}
\end{equation}
These values may be stored in ordinary classical
memory.

The same interpolant gives the appropriate classical
randomized comparison. For independent uniform points
$U_1,\ldots,U_{N_s}\in[0,1]^D$, the estimator
\begin{equation}
 \widehat I_{\mathrm{C}}
 =I_h+\frac{1}{N_s}\sum_{j=1}^{N_s}R_h(U_j)
\end{equation}
is unbiased, with variance bounded by
\begin{equation}
 \operatorname{Var}(\widehat I_{\mathrm{C}})
 \le \frac{(c_{D,r}^{(0)}Mh^r)^2}{N_s}.
\end{equation}
The combined classical evaluation count at fixed success
probability therefore obeys
\begin{equation}
 N_{\mathrm{C,rand}}(h)
 =O_{D,r}\left[
 h^{-D}+\max\left\{1,
 \left(\frac{Mh^r}{\epsilon}\right)^2
 \right\}\right].
\end{equation}
Balancing the two terms gives
\begin{equation}
 N_{\mathrm{C,rand}}
 =O_{D,r}\left[
 \left(\frac{M}{\epsilon}\right)^{2D/(D+2r)}
 \right]
 \qquad (M/\epsilon\gg1).
\end{equation}
This is the optimal randomized exponent for the
bounded-derivative input class \cite{Novak2001}.

The quantum circuit reconstructs the
local interpolant independently.
It locates the
cell containing $x$, evaluates $f$ at its
$\nu_{D,r}=r^D$ nodes, and combines the nodal
values with the interpolation weights.
Thus a
coherent residual evaluation uses at most
$1+\nu_{D,r}$ evaluations of $f$ and requires
no quantum random-access memory.

I discretize the residual integral on a dyadic
midpoint grid. With $q$ bits per coordinate, let
\begin{equation}
 \mathcal X_q
 =
 \left\{
 \left.
 \frac{j+1/2}{2^q}
 \ \right|\
 j=0,\ldots,2^q-1
 \right\}^{D}.
 \label{eq:dyadicgrid}
\end{equation}
The grid contains $2^{qD}$ points. A register of
$qD$ qubits represents their integer labels.
Hadamard gates prepare
\begin{equation}
 |\mathrm{unif}_q\rangle
 =
 2^{-qD/2}
 \sum_{x\in\mathcal X_q}|x\rangle.
 \label{eq:uniformstate}
\end{equation}
Reversible arithmetic converts each label into
its midpoint coordinates.

Normalize the residual by
\begin{equation}
 z_h(x)=\frac{R_h(x)}{B_h},
 \qquad
 |z_h(x)|\le\frac12.
 \label{eq:normresidual}
\end{equation}
After computing $z_h(x)$, a controlled rotation
acts on an auxiliary qubit.
\begin{equation}
 |z\rangle|0\rangle_a
 \longmapsto
 |z\rangle
 \left[
 \sqrt{\frac{1-z}{2}}|0\rangle_a+
 \sqrt{\frac{1+z}{2}}|1\rangle_a
 \right].
 \label{eq:signedrotation}
\end{equation}
The probability of obtaining $|1\rangle_a$
is $(1+z)/2$, between $1/4$ and $3/4$.
I then uncompute the arithmetic registers,
leaving the midpoint-label register entangled
with the auxiliary qubit.

The good-state probability is
\begin{equation}
 a_h
 =
 \frac12+
 \frac{1}{2|\mathcal X_q|}
 \sum_{x\in\mathcal X_q}z_h(x).
 \label{eq:goodprob}
\end{equation}
It determines the residual midpoint mean.
\begin{equation}
 \frac{1}{|\mathcal X_q|}
 \sum_{x\in\mathcal X_q}R_h(x)
 =
 B_h(2a_h-1).
\end{equation}

\begin{figure}[htbp]
\centering
\begin{quantikz}[row sep=0.35cm,column sep=0.28cm]
\lstick{$|0\rangle_J$}
& \gate{H^{\otimes qD}}
& \gate[wires=2]{U_x}
& \qw
& \qw
& \qw
& \gate[wires=2]{U_x^\dagger}
& \qw \\
\lstick{$|0\rangle_X$}
& \qw
&
& \gate[wires=2]{U_{R_h}}
& \qw
& \gate[wires=2]{U_{R_h}^\dagger}
&
& \qw \\
\lstick{$|0\rangle_Z$}
& \qw
& \qw
&
& \gate[wires=2]{U_{\mathrm{rot}}}
&
& \qw
& \qw \\
\lstick{$|0\rangle_a$}
& \qw
& \qw
& \qw
&
& \qw
& \qw
& \qw
\end{quantikz}
\caption{State preparation for the residual integral.
The register $J$ contains the midpoint labels.
$U_x$ computes the coordinates, $U_{R_h}$ computes
the normalized residual, and $U_{\mathrm{rot}}$
implements Eq.~\eqref{eq:signedrotation}.
The inverse arithmetic operations restore the
work registers to zero.}
\label{fig:residualcircuit}
\end{figure}

Let $\mathcal A_{h,q}$ be the complete
state-preparation unitary.
Define
\begin{align}
 S_0
 &=
 I-2|0\cdots0\rangle\langle0\cdots0|,
 \nonumber\\
 S_1
 &=
 I-2\left(I\otimes|1\rangle_a\langle1|\right).
 \label{eq:reflections}
\end{align}
The Grover iterate is
\begin{equation}
 Q_h
 =
 -\mathcal A_{h,q}S_0
 \mathcal A_{h,q}^{\dagger}S_1.
 \label{eq:groveriterate}
\end{equation}
Amplitude estimation determines $a_h$ from
controlled applications of $Q_h$ \cite{Brassard2002}.
Powers through $2^{t-1}$ require
\begin{equation}
 \sum_{j=0}^{t-1}2^j=O(2^t)
\end{equation}
Grover iterations. Iterative amplitude estimation
avoids the inverse quantum Fourier transform, with an
additional double-logarithmic factor in its proven
query bound \cite{Grinko2021}.

I first bound the midpoint discretization error.
The Lipschitz estimate
\eqref{eq:residuallip} gives
\begin{equation}
 \left|
 I_D(R_h)
 -
 \frac{1}{|\mathcal X_q|}
 \sum_{x\in\mathcal X_q}R_h(x)
 \right|
\quad \le \quad
 c_Dc'_{D,r}Mh^{r-1}2^{-q}.
 \end{equation}
To make this contribution at most $\epsilon/8$,
it suffices to choose
\begin{equation}
 2^{-q}
 \le
 \frac{\epsilon}
 {8c_Dc'_{D,r}Mh^{r-1}}.
 \label{eq:qbits}
\end{equation}
For the mesh chosen below,
\begin{equation}
 q
 =
 O_{D,r}\left[
 1+\log\left(1+\frac{M}{\epsilon}\right)
 \right].
\end{equation}

If amplitude estimation returns $\widetilde a_h$,
the induced residual integration error is
\begin{equation}
 2B_h|\widetilde a_h-a_h|.
\end{equation}
I allocate a probability error
\begin{equation}
 \delta_a
 =
 \Theta\left(\frac{\epsilon}{B_h}\right)
 \label{eq:aeaccuracy}
\end{equation}
when $B_h$ exceeds the residual error tolerance.
Amplitude estimation then requires
$O(B_h/\epsilon)$ state-preparation calls.
When $B_h$ is already below that tolerance,
I omit the quantum residual stage.
Thus
\begin{equation}
 N_{\mathrm{res}}
 =
 O\left[
 \max\left\{
 1,\frac{B_h}{\epsilon}
 \right\}
 \right].
 \label{eq:resqueries}
\end{equation}
The corresponding coherent integrand-evaluation
count satisfies
\begin{equation}
 N_{f,\mathrm{coh}}(h)
 \le (1+r^D)N_{\mathrm{res}}(h).
\end{equation}

Combining classical interpolation with residual
estimation gives
\begin{equation}
 N_{\mathrm{tot}}(h)
 =
 O_{D,r}\left[
 h^{-D}+(1+r^D)
 \max\left\{
 1,\frac{Mh^r}{\epsilon}
 \right\}
 \right].
 \label{eq:tradeoff}
\end{equation}
For $M/\epsilon\gg1$, balancing the two terms yields
\begin{equation}
 h_*
 =
 \Theta_{D,r}
 \left[
 \left(\frac{\epsilon}{M}\right)^{1/(D+r)}
 \right].
 \label{eq:optimalh}
\end{equation}
The nearest dyadic mesh changes only the constant.
The resulting function-evaluation count is
\begin{equation}
 N_{\mathrm{tot}}(h_*)
 =
 O_{D,r}\left[
 \left(\frac{M}{\epsilon}\right)^{D/(D+r)}
 \right].
 \label{eq:constructiverate}
\end{equation}
This construction attains the quantum Sobolev
integration exponent with an explicit residual
evaluation circuit.

The interpolation decomposition is exact.
The numerical error consists of classical
evaluation error, midpoint discretization,
residual evaluation error, amplitude-estimation
error, and gate-implementation error.
The last
two must be distinguished from the bias introduced
by finite-precision arithmetic.

A reversible arithmetic circuit computes a
finite-precision function $\widetilde f(x)$.
When its Boolean operations are implemented
exactly, the resulting circuit is an exact
unitary for that approximate function.
Repeated amplitude-estimation calls do not
accumulate new arithmetic bias.
That bias
is the difference between the exact and
finite-precision integrands.

Suppose the computed residual satisfies
\begin{equation}
 \sup_x
 |\widetilde R_h(x)-R_h(x)|
 \le\delta_R.
\end{equation}
Its midpoint mean differs from the exact
midpoint mean by at most $\delta_R$.
The choice
\begin{equation}
 \delta_R
 \le
 \min\left\{
 \frac{\epsilon}{16},
 \frac{B_h}{8}
 \right\}
\end{equation}
controls the integration bias and keeps the
normalized approximate residual inside a
fixed interval contained in $(-1,1)$.
Amplitude estimation then estimates the
probability defined by $\widetilde R_h$.
The arithmetic bias enters the final error
budget once.

Errors in approximate quantum gates behave
differently because the same imperfect
operation is applied repeatedly.

\begin{lemma}[Accumulated coherent circuit error]
\label{lem:coherenterror}
Let $T_{\mathrm{AE}}$ be the total number of
calls to $\mathcal A_{h,q}$ and
$\mathcal A_{h,q}^{\dagger}$ during amplitude
estimation.
Suppose each implemented call
differs from its specified unitary by
operator norm at most $\eta_{\mathrm{circ}}$.

The total operator-norm error is bounded by
\begin{equation}
 O(T_{\mathrm{AE}}\eta_{\mathrm{circ}}).
\end{equation}
A sufficient choice for an accumulated error
of order $T_{\mathrm{AE}}^{-1}$ is
\begin{equation}
 \eta_{\mathrm{circ}}
 \le cT_{\mathrm{AE}}^{-2},
 \label{eq:percallerror}
\end{equation}
where $c$ is a sufficiently small constant.
\end{lemma}

\begin{proof}
Replace the specified unitary calls by their
implementations one at a time.
The difference
between consecutive circuits contains one
unitary error conjugated by products of
unitaries.
Its operator norm is at most
$\eta_{\mathrm{circ}}$.
The triangle inequality
bounds the complete error by
$T_{\mathrm{AE}}\eta_{\mathrm{circ}}$.
Substituting Eq.~\eqref{eq:percallerror}
gives the stated result.
\end{proof}

For amplitude estimation with
$T_{\mathrm{AE}}=O(\delta_a^{-1})$,
the lemma gives a sufficient gate-implementation
accuracy of order $\delta_a^2$ per call.
This precision is logarithmic in
$1/\delta_a$ for standard gate synthesis.
The reversible evaluation formula separately
requires uniform absolute error
$O(\epsilon)$, with the allocation adjusted
for interpolation and normalization.
The physical integrand may require more
bits when its evaluation involves large
intermediate quantities.

\begin{theorem}[Query and gate cost for one smooth integral]
\label{thm:circuitsector}
Let $f:[0,1]^D\to\mathbb R$ satisfy
\begin{equation}
 \|f\|_{W_\infty^r}\le M,
 \qquad r\ge2,
\end{equation}
with fixed $D$ and $r$.
Assume a reversible
circuit evaluates $f$ to prescribed absolute
precision with gate cost $C_{\mathrm{eval}}(b)$
at $b$-bit precision.

Then $I_D(f)$ can be estimated to additive
error $\epsilon$, with fixed success probability,
using
\begin{equation}
 N_{\mathrm{tot}}
 =
 O_{D,r}\left[
 \max\left\{
 1,
 \left(\frac{M}{\epsilon}\right)^{D/(D+r)}
 \right\}
 \right]
 \label{eq:circuitquery}
\end{equation}
classical and quantum function evaluations.

Suppose the evaluation formula has certified
bounds on its intermediate quantities and
admits polynomial-cost reversible arithmetic.
Let $B_{\mathrm{abs}}\ge1$ bound these
intermediate magnitudes.
Then logarithmic
arithmetic and gate-synthesis precision in
the inverse accuracy, evaluation bounds,
and formula size suffices.

Writing $N_{\mathrm q}$ for the number of
quantum residual state-preparation calls,
the gate count satisfies
\begin{align}
 G_{\mathrm{sector}}
 &=
 O_{D,r}\left[
 N_{\mathrm q}
 \left(
 (1+\nu_{D,r})C_{\mathrm{eval}}(b)
 +P_{\mathrm{arith}}
 \right)
 \right],
 \label{eq:circuitgate}\\
 P_{\mathrm{arith}}
 &=
 \operatorname{poly}\left(
 D,r,b,q,
 \log(1+N_{\mathrm q}),
 \log(1+B_{\mathrm{abs}})
 \right).
 \notag
\end{align}
The classical coarse-stage cost is counted
separately.
The circuit requires no quantum
random-access memory.
\end{theorem}

\begin{proof}
Equations~\eqref{eq:interpbound} and
\eqref{eq:coarsequeries} give the interpolation
error and classical evaluation count.
The
residual normalization bounds its amplitude
by $B_h/2$, while Eq.~\eqref{eq:qbits}
controls midpoint discretization.

The rotation \eqref{eq:signedrotation}
converts the midpoint mean into $a_h$.
Amplitude estimation requires
$O(\max\{1,B_h/\epsilon\})$ state-preparation
calls.
Balancing this count with the
classical interpolation cost gives
Eqs.~\eqref{eq:optimalh} and
\eqref{eq:constructiverate}.

Each state-preparation call evaluates $f$
at one midpoint and at most $\nu_{D,r}$
interpolation nodes.
Reversible arithmetic
computes their interpolation weights,
the residual, and the controlled rotation.
The remaining arithmetic and reflections
contribute $P_{\mathrm{arith}}$.

Uniform absolute error bounds control
the evaluation bias, while
Lemma~\ref{lem:coherenterror} controls
repeated gate errors.
These requirements
give the stated gate estimate under the
assumed arithmetic model.
\end{proof}

\subsection{Reversible evaluation and total computational cost}
\label{sec:graphcircuit}

For an integration region $\sigma$, let
$\Phi_\sigma$ denote the full coordinate map
from the unit cube to the physical momentum
and time variables, including the endpoint
power substitutions of
Appendix~\ref{app:graphdetails}.
That appendix also constructs the completed
interaction amplitude, including the diagram
cancellations and partition weights.

The circuit implements
\begin{equation}
 U_{f_\sigma}:
 |x\rangle|0\rangle_Y|0\rangle_W
 \longmapsto
 |x\rangle
 |\widetilde f_\sigma(x)\rangle_Y
 |0\rangle_W,
 \label{eq:cleanforacle}
\end{equation}
where $Y$ contains the finite-precision
integrand value and $W$ is temporary
workspace.

I calculate the coordinate transformation
and Jacobian reversibly, evaluate the
covariance factors, propagators, interaction
vertices, and observable windows, and
assemble the completed diagram sum.
For a cancellation group $B_\sigma$,
the transformed integrand is
\begin{align}
 f_\sigma(x)
 &=
 \left|\det D\Phi_\sigma(x)\right|
 \chi_\sigma(\Phi_\sigma(x))
 \nonumber\\
 &\quad\times
 \sum_{G\in B_\sigma}
 c_GA_G(\Phi_\sigma(x)).
 \label{eq:oracleproduct}
\end{align}
Here $c_G$ contains the signs and
combinatorial factors, and
$\chi_\sigma$ is the region weight.
The amplitude $A_G$ is the contracted
product of the physical factors
defined in Eq.~\eqref{eq:graphamplitude}.
The result is copied into the output
register before the temporary arithmetic
is reversed.

The evaluation uses the stable combined
formula of Definition~\ref{def:stablenormal}.
Apparent poles and large cancelling
contributions are handled algebraically
or through local expansions with
controlled remainders. 
This representation
determines the numerical precision
required by the circuit.

Suppose the formula contains $J$ terms,
each with at most $F$ elementary factors.
Include coefficients among the factors
and assume their magnitudes are bounded
by $B\ge1$. 
If each factor is evaluated
to absolute error at most
$\delta_{\mathrm{prim}}\le1$, the
product and triangle inequalities give
\begin{equation}
 \delta_f
 \le
 C JF(1+B)^{F-1}
 \delta_{\mathrm{prim}},
\end{equation}
where $C$ incorporates the fixed
arithmetic convention. 
A sufficient
primitive accuracy is therefore
\begin{equation}
 \delta_{\mathrm{prim}}
 \le
 \frac{c\,\delta_f}
 {JF(1+B)^{F-1}}.
 \label{eq:absoluteprimitive}
\end{equation}
The required bit precision grows with
\begin{equation}
 \log(1/\delta_f)
 +\log(1+J)
 +\log(1+F)
 +F\log(1+B),
\end{equation}
together with the precision required
by the elementary functions and maps.

This estimate uses absolute error.
Zeros of the completed integrand impose
no relative-error requirement. 
intermediate values can nevertheless
increase $B$ and the arithmetic cost.
The derivative norm $M_\sigma$ and the
intermediate-value bound
$B_{{\rm abs},\sigma}$ therefore enter
different parts of the resource estimate.

I denote the cost of one reversible
sector evaluation by
$C_{{\rm eval},\sigma}(b)$.
For an explicit representation containing
$J_\sigma$ terms of at most $F_\sigma$
factors each, direct evaluation gives
\begin{align}
 C_{{\rm eval},\sigma}(b)
 =
 O\bigl[
 &J_\sigma F_\sigma
 C_{{\rm factor},\sigma}(b)
 \nonumber\\
 &+
 C_{{\rm map},\sigma}(b)
 +C_{{\rm sum},\sigma}(b)
 \bigr].
 \label{eq:evalpoly}
\end{align}
The terms count elementary-factor
evaluation, coordinate transformation,
and the remaining arithmetic of the
combined sum. 
A nontrivial numerical
propagator is included in the relevant
factor cost.

Algebraic factorization, symmetry
reduction, and reuse of intermediate
expressions can reduce this cost.
Their construction belongs to classical
preprocessing. 
The dependence on formula
size remains explicit, even though the
number of diagram terms is finite at
fixed perturbative order.

Suppose the coefficient $Q_K(T)$ is
the sum of $S$ transformed regions,
with
\begin{equation}
 f_\sigma:
 [0,1]^{D_\sigma}\longrightarrow\mathbb R,
 \qquad
 \|f_\sigma\|_{W_\infty^r}\le M_\sigma.
\end{equation}
I allocate tolerances
$\epsilon_\sigma>0$ satisfying
\begin{equation}
 \sum_{\sigma=1}^{S}
 \epsilon_\sigma\le\epsilon.
\end{equation}
Each allocation covers classical
interpolation arithmetic, midpoint
discretization, integrand evaluation
bias, amplitude estimation, and gate
implementation.

For the optimized mesh in each region,
the classical and quantum evaluation
counts satisfy
\begin{align}
 N_{{\rm coarse},\sigma}
 &=
 O_{D_\sigma,r}\left[
 \max\left\{
 1,
 \left(
 \frac{M_\sigma}{\epsilon_\sigma}
 \right)^{D_\sigma/(D_\sigma+r)}
 \right\}
 \right],
 \label{eq:ledgercoarse}\\
 N_{{\rm q},\sigma}
 &=
 O_{D_\sigma,r}\left[
 \max\left\{
 1,
 \left(
 \frac{M_\sigma}{\epsilon_\sigma}
 \right)^{D_\sigma/(D_\sigma+r)}
 \right\}
 \right].
 \label{eq:ledgerqueries}
\end{align}
The first counts classical evaluations of
$f_\sigma$, while the second counts quantum
residual state-preparation calls.
Each quantum call requires at most
$1+r^{D_\sigma}$ coherent evaluations
of $f_\sigma$, including the local
interpolation nodes. 
This factor enters
the gate cost below and is absorbed into
$O_{D_\sigma,r}$ only when $D_\sigma$
and $r$ are fixed.

The quantum gate cost is
\begin{equation}
 G_{{\rm q},\sigma}
 =
 O\left[
 N_{{\rm q},\sigma}
 \left(
 (1+\nu_{D_\sigma,r})
 C_{{\rm eval},\sigma}(b_\sigma)
 +P_\sigma
 \right)
 \right],
 \label{eq:ledgergates}
\end{equation}
where $P_\sigma$ includes interpolation,
coordinate arithmetic, normalization,
controlled rotations, and
amplitude-estimation operations not
already charged to $C_{{\rm eval},\sigma}$.

The quantum workspace obeys
\begin{align}
 Q_{{\rm q},\sigma}
 =
 O\bigl[
 &D_\sigma q_\sigma
 +W_{{\rm eval},\sigma}(b_\sigma)
 \nonumber\\
 &+b_\sigma
 +\log(1+N_{{\rm q},\sigma})
 \bigr].
 \label{eq:ledgerqubits}
\end{align}
The terms account for integration
coordinates, integrand-evaluation
workspace, arithmetic registers,
and amplitude-estimation controls.

\begin{theorem}[Conditional resource bounds for a fixed perturbative coefficient]
\label{thm:main}
Fix perturbative order $K$, observable
degree $n$, final time $T$, and
derivative order $r\ge2$.
Assume the following conditions hold.

\begin{enumerate}
\item
$Q_K(T)$ has the deterministic integral
representation of
Proposition~\ref{prop:graphcompress}.

\item
The required diagram cancellations have
been performed, and the integrals admit
a finite decomposition into regions.

\item
Each region has the endpoint
representation of
Definition~\ref{def:resolvable}
with explicit coordinate transformations.

\item
After endpoint smoothing,
$\|f_\sigma\|_{W_\infty^r}\le M_\sigma$,
and the completed integrand admits
stable evaluation in the sense of
Definition~\ref{def:stablenormal}.

\item
The reversible evaluation circuit has
certified gate cost
$C_{{\rm eval},\sigma}(b)$ and workspace
$W_{{\rm eval},\sigma}(b)$ at the
required absolute precision.
\end{enumerate}

Then a hybrid classical--quantum algorithm
estimates $Q_K(T)$ to additive error
$\epsilon$, with fixed success probability,
without quantum random-access memory.

For fixed region count, dimensions, and
derivative order, the combined function
evaluation count is
\begin{equation}
 N_{\rm total}
 =
 O\left[
 \sum_{\sigma=1}^{S}
 \max\left\{
 1,
 \left(
 \frac{M_\sigma}{\epsilon_\sigma}
 \right)^{D_\sigma/(D_\sigma+r)}
 \right\}
 \right],
 \qquad
 \sum_{\sigma=1}^{S}\epsilon_\sigma\le\epsilon.
\end{equation}
The gate and qubit costs are given by
Eqs.~\eqref{eq:ledgergates} and
\eqref{eq:ledgerqubits}. 
Classical graph
construction, cancellation analysis,
coordinate transformations, derivative
certification, and coarse integration
remain separate computational costs.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:circuitsector}
to every transformed region. 
The bound
$M_\sigma$ determines its interpolation
mesh and residual amplitude. 
The coarse
integral is calculated classically;
amplitude estimation evaluates the
residual midpoint mean.

Equation~\eqref{eq:qbits} controls the
midpoint error. 
The uniform absolute
accuracy of the evaluation circuit
controls the integrand bias, and
Lemma~\ref{lem:coherenterror} bounds
accumulated gate errors. The remaining
integration error is allocated to
amplitude estimation.

Summing the regional estimates gives
the stated error bound by the triangle
inequality. 
Standard repetition and
median selection establish fixed success
probability for their combined result,
with logarithmic overhead in the number
of regions when necessary.

The function-evaluation bounds follow
from Eqs.~\eqref{eq:ledgercoarse} and
\eqref{eq:ledgerqueries}. 
The reversible
evaluation circuit and amplitude-estimation
operations give the gate and workspace
bounds. 
All analytical preprocessing
and certification costs are charged
separately.
\end{proof}

The classical work is
\begin{equation}
 C_{\mathrm{classical}}
 =
 C_{\mathrm{pre}}(K,n;\mathcal I,b)
 +C_{\mathrm{cert}}(K,n,r;\mathcal I,b)
 +W_{\mathrm{coarse}},
\end{equation}
where
\begin{equation}
 W_{\mathrm{coarse}}
 =
 \sum_{\sigma=1}^{S}
 N_{{\rm coarse},\sigma}
 C_{{\rm eval},\sigma}^{\rm cl}(b_\sigma).
 \label{eq:ledgerclassical}
\end{equation}
The superscript ${\rm cl}$ denotes
classical evaluation of the same
integrand formula. 
The complete
resource accounting is
\begin{equation}
 \mathcal R
 =
 \left(
 C_{\mathrm{pre}},
 C_{\mathrm{cert}},
 W_{\mathrm{coarse}},
 N_{\mathrm q},
 G_{\mathrm q},
 Q_{\mathrm q}
 \right).
 \label{eq:resourcevector}
\end{equation}
This retains the input-dependent
preprocessing and arithmetic costs
alongside the quantum query count.

\begin{algorithm}[htbp]
\caption{Quantum integration of a fixed perturbative coefficient}
\label{alg:graphfirst}
\begin{algorithmic}[1]
\Statex \textbf{Input.} Evolution data $(S,V,C)$,
observable weights, order $K$, tolerance $\epsilon$,
derivative order $r$
\State Expand the nonlinear solution through order $K$
\State Perform Gaussian contractions and eliminate dependent momenta
\State Assemble diagram sums with the required cancellations
\State Decompose the integrals and map each region to a unit cube
\State Establish derivative and intermediate-value bounds
\State Allocate numerical tolerances among the regions
\For{each region $\sigma$}
 \State Construct and integrate the coarse interpolant classically
 \State Build the reversible residual-evaluation circuit
 \State Estimate the residual integral by amplitude estimation
 \State Add the coarse and residual contributions
\EndFor
\State Sum the regional estimates and return $\widehat Q_K(T)$
\end{algorithmic}
\end{algorithm}

The smooth-integrand construction uses
certified Sobolev bounds.
For an integrable function lacking such
bounds, I may instead choose a normalized
proposal density $\pi$ that is positive
wherever $f$ is nonzero and write
\begin{equation}
 I(f)
 =
 \mathbb E_{X\sim\pi}
 \left[
 \frac{f(X)}{\pi(X)}
 \right].
 \label{eq:importance}
\end{equation}
Suppose a coherent sampler prepares $\pi$
and a reversible circuit evaluates $f/\pi$.
If
the variance $\operatorname{Var}_{X\sim\pi}[f(X)/\pi(X)]
\le V$, quantum mean estimation uses
$\widetilde O(\max\{1,\sqrt V/\epsilon\})$
queries under the corresponding access
assumptions~\cite{Montanaro2015,Hamoudi2021}.
The complete cost must also include
coherent state preparation and
weight evaluation.

The principal algorithm uses the
smooth-integrand representation.
Its query rate is optimal for the
ambient Sobolev information class.
For integrands generated by a
specific nonlinear PDE, additional
symmetries and analytic structure
can improve classical integration.
The corresponding computational
comparison must use the same input
and accuracy requirements and include
all resources in Eq.~\eqref{eq:resourcevector}.

\section{Calibration with Burgers and Navier--Stokes}
\label{app:calibration}

I examine two fluid equations in which the perturbative
kernels and their Gaussian contractions can be calculated
explicitly. 
Viscous Burgers evolution provides a scalar
quadratic interaction with a removable denominator in
its time-integrated kernel. 
Incompressible Navier--Stokes
evolution adds tensor vertices and transverse momentum
projectors. 
These examples verify the perturbative Gaussian
reduction of Appendix~\ref{app:graphdetails}
and identify the momentum limits in which the
derivative bounds required by the quantum algorithm
must be established.


For comparison, consider a perturbative calculation
with $N$ retained Fourier modes and the expansion~\cite{GottliebOrszag1977,Trefethen2000, Boyd2001,Canuto2006}
\begin{equation}
 u(\mathbf{x},t;g)
 =
 \sum_{r\ge0}g^r u^{[r]}(\mathbf{x},t).
\end{equation}
At order $r$, the quadratic interaction sums over
the $r$ ordered pairs satisfying $r_1+r_2=r-1$.
For Burgers and incompressible Navier--Stokes,
the nonlinear vertices can be evaluated using
a fixed number of Fourier multipliers and
pointwise products in position space.
At each time step, Fourier transforms of the
perturbative coefficients through order $K$
require $O(KN\log N)$ operations, while
their quadratic products require $O(K^2N)$
operations. A direct implementation over
$N_t$ time steps therefore costs
\begin{equation}
 C_{\mathrm{rec}}
 =
 O\left[N_t(KN\log N+K^2N)\right]
 \label{eq:reccost}
\end{equation}
per realization, for fixed field-component number and a fixed-stage time integrator. 
This estimate excludes initial-data generation, time-discretization error control, and arithmetic precision.
Storage of the perturbative coefficients at one time requires $O(KN)$ Fourier values.

A trajectory-based ensemble calculation repeats this evolution for independently sampled initial fields and averages the resulting observables.
Quantum mean estimation can reduce its sampling cost when coherent initial-state preparation and reversible evolution are available, with their implementation costs included. 
This trajectory
method is one classical comparison, rather than
a lower bound on the cost of evaluating fixed-order
statistics. 
Classical algorithms can also perform Gaussian averaging analytically and evaluate the resulting integrals directly. 
The calculations below establish this reduction for Burgers and Navier--Stokes without solving the evolution for individual random realizations.

\subsection{Viscous Burgers equation}

Consider one-dimensional viscous Burgers evolution
\begin{equation}
 \partial_tu+g u\partial_xu
 =
 \nu\partial_x^2u,
 \qquad \nu>0.
 \label{eq:burgers}
\end{equation}
I retain boldface momentum notation, with
$\mathbf{k},\mathbf{q}\in\mathbb R^1$, and define
$\kappa(\mathbf{k})=\mathbf{k}\cdot\mathbf e_x$.
Since $u\partial_xu=\partial_x(u^2)/2$, Fourier
transformation gives
\begin{equation}
 \partial_tu_{\mathbf{k}}
 =
 -\nu|\mathbf{k}|^2u_{\mathbf{k}}
 -\frac{\mathrm{i}g\kappa(\mathbf{k})}{2}
 \int_{\mathbb R}
 \frac{\mathrm{d}^1\mathbf{q}}{2\pi}
 u_{\mathbf{q}}u_{\mathbf{k}-\mathbf{q}}.
 \label{eq:burgFourier}
\end{equation}

The initial field is centered, real, Gaussian, and
translation invariant, with covariance
\begin{equation}
 \mathbb E[
 \xi_{\mathbf{q}}\xi_{\mathbf{q}'}]
 =
 2\pi\delta^{(1)}(\mathbf{q}+\mathbf{q}')
 C(\mathbf{q}),
 \qquad
 C(-\mathbf{q})=C(\mathbf{q}).
 \label{eq:burgcov}
\end{equation}
Expanding $u=u^{[0]}+g u^{[1]}+\cdots$, I obtain
the linear solution
\begin{equation}
 u_{\mathbf{k}}^{[0]}(t)
 =
 \exp(-\nu|\mathbf{k}|^2t)\xi_{\mathbf{k}}
\end{equation}
and its first nonlinear correction,
\begin{equation}
 u_{\mathbf{k}}^{[1]}(t)
 =
 \int_{\mathbb R}
 \frac{\mathrm{d}^1\mathbf{q}}{2\pi}
 F_2^{\mathrm B}(\mathbf{k},\mathbf{q};t)
 \xi_{\mathbf{q}}\xi_{\mathbf{k}-\mathbf{q}}.
 \label{eq:burgu1}
\end{equation}
Iterating Duhamel's formula gives the quadratic kernel
\begin{align}
 F_2^{\mathrm B}(\mathbf{k},\mathbf{q};t)
 &=
 -\frac{\mathrm{i}\kappa(\mathbf{k})}{2}
 \int_0^t\mathrm{d}s\,
 \exp[-\nu|\mathbf{k}|^2(t-s)]
 \nonumber\\
 &\quad\times
 \exp\left[
 -\nu\bigl(
 |\mathbf{q}|^2+
 |\mathbf{k}-\mathbf{q}|^2
 \bigr)s
 \right].
 \label{eq:burgF2}
\end{align}

Define
\begin{equation}
 \Delta(\mathbf{k},\mathbf{q})
 =
 |\mathbf{k}|^2-|\mathbf{q}|^2
 -|\mathbf{k}-\mathbf{q}|^2
 =
 2\mathbf{q}\cdot(\mathbf{k}-\mathbf{q}).
\end{equation}
The time integral gives
\begin{align}
 F_2^{\mathrm B}(\mathbf{k},\mathbf{q};t)
 &=
 -\frac{\mathrm{i}\kappa(\mathbf{k})}{2}
 \exp(-\nu|\mathbf{k}|^2t)
 \nonumber\\
 &\quad\times
 \frac{
 \exp[\nu\Delta(\mathbf{k},\mathbf{q})t]-1
 }{
 \nu\Delta(\mathbf{k},\mathbf{q})
 }.
\end{align}
Although the denominator vanishes at $\Delta=0$,
the numerator vanishes there as well. 
Their complete
quotient has the Taylor expansion
\begin{equation}
 \frac{\exp(\nu\Delta t)-1}{\nu\Delta}
 =
 t+\frac{\nu\Delta t^2}{2}
 +\frac{\nu^2\Delta^2t^3}{6}
 +O(\Delta^3).
\end{equation}
Consequently,
\begin{equation}
 F_2^{\mathrm B}(\mathbf{k},\mathbf{q};t)
 \longrightarrow
 -\frac{\mathrm{i}\kappa(\mathbf{k})t}{2}
 \exp(-\nu|\mathbf{k}|^2t)
 \label{eq:burgremovable}
\end{equation}
as $\Delta\to0$. I evaluate the complete exponential
quotient away from $\Delta=0$ and use its Taylor
expansion near that point to avoid subtracting
nearly equal exponentials.

I next calculate the contribution of two first-order
fields to the equal-time power spectrum, defined by
\begin{equation}
 \mathbb E[
 u_{\mathbf{k}}(t)u_{\mathbf{k}'}(t)]
 =
 2\pi\delta^{(1)}(\mathbf{k}+\mathbf{k}')
 P(\mathbf{k},t).
\end{equation}
The contribution from $g^2\mathbb E[u^{[1]}u^{[1]}]$ is
\begin{equation}
 P_{22}^{\mathrm B}(\mathbf{k},t)
 =
 2g^2
 \int_{\mathbb R}
 \frac{\mathrm{d}^1\mathbf{q}}{2\pi}
 \left|
 F_2^{\mathrm B}(\mathbf{k},\mathbf{q};t)
 \right|^2
 C(\mathbf{q})C(\mathbf{k}-\mathbf{q}).
 \label{eq:burgP22}
\end{equation}
The factor of two follows from the Gaussian
contractions. Substituting Eq.~\eqref{eq:burgu1}
before averaging gives
\begin{align}
 &\mathbb E[
 u_{\mathbf{k}}^{[1]}(t)
 u_{\mathbf{k}'}^{[1]}(t)]
 \nonumber\\
 &=
 \int_{\mathbb R^2}
 \frac{
 \mathrm{d}^1\mathbf{q}\,
 \mathrm{d}^1\mathbf{q}'
 }{(2\pi)^2}
 F_2^{\mathrm B}(\mathbf{k},\mathbf{q};t)
 F_2^{\mathrm B}(\mathbf{k}',\mathbf{q}';t)
 \nonumber\\
 &\quad\times
 \mathbb E[
 \xi_{\mathbf{q}}
 \xi_{\mathbf{k}-\mathbf{q}}
 \xi_{\mathbf{q}'}
 \xi_{\mathbf{k}'-\mathbf{q}'}].
 \label{eq:burg4pt}
\end{align}
Wick's theorem produces three pairings. 
The pairing within each quadratic vertex is supported at zero
external momentum. 
Its contribution vanishes because the Burgers vertex contains $\kappa(\mathbf{k})$.
The remaining two pairings connect the vertices.
They are equal because
\begin{equation}
 F_2^{\mathrm B}(\mathbf{k},\mathbf{q};t)
 =
 F_2^{\mathrm B}
 (\mathbf{k},\mathbf{k}-\mathbf{q};t).
\end{equation}
The kernel also satisfies
\begin{equation}
 F_2^{\mathrm B}
 (-\mathbf{k},-\mathbf{q};t)
 =
 \overline{
 F_2^{\mathrm B}(\mathbf{k},\mathbf{q};t)
 }.
\end{equation}
The two cross-vertex contractions therefore give
\begin{align}
 &\mathbb E[
 u_{\mathbf{k}}^{[1]}(t)
 u_{\mathbf{k}'}^{[1]}(t)]
 \nonumber\\
 &=
 2\pi\delta^{(1)}
 (\mathbf{k}+\mathbf{k}')
 \,2\int_{\mathbb R}
 \frac{\mathrm{d}^1\mathbf{q}}{2\pi}
 \left|
 F_2^{\mathrm B}(\mathbf{k},\mathbf{q};t)
 \right|^2
 C(\mathbf{q})C(\mathbf{k}-\mathbf{q}).
\end{align}
Multiplication by $g^2$ yields
Eq.~\eqref{eq:burgP22}. Four initial Gaussian
fields have been contracted into one momentum
integral. The complete order-$g^2$ power-spectrum
correction also contains the $13$ contribution
from the contraction of $u^{[0]}$ with $u^{[2]}$.
The calculation above isolates the $22$ term.

The time-integrated kernel has a useful
large-momentum behavior. 
For fixed nonzero
$\mathbf{k}$ and fixed $t>0$,
\begin{equation}
 \Delta(\mathbf{k},\mathbf{q})
 =
 -2|\mathbf{q}|^2+O(|\mathbf{q}|)
\end{equation}
as $|\mathbf{q}|\to\infty$. Hence
\begin{equation}
 \frac{\exp(\nu\Delta t)-1}{\nu\Delta}
 =
 \frac{1}{2\nu|\mathbf{q}|^2}
 \left[1+O(|\mathbf{q}|^{-1})\right],
\end{equation}
and
\begin{align}
 F_2^{\mathrm B}(\mathbf{k},\mathbf{q};t)
 &=
 -\frac{\mathrm{i}\kappa(\mathbf{k})}
 {4\nu|\mathbf{q}|^2}
 \exp(-\nu|\mathbf{k}|^2t)
 \nonumber\\
 &\quad\times
 \left[1+O(|\mathbf{q}|^{-1})\right].
\end{align}
The decay is algebraic, despite the viscous
exponentials in the original time integral.
Interactions arbitrarily close to the initial
time contribute to the high-momentum tail.

The ultraviolet $22$ integrand consequently obeys
\begin{align}
 &\left|F_2^{\mathrm B}(\mathbf{k},\mathbf{q};t)\right|^2
 C(\mathbf{q})C(\mathbf{k}-\mathbf{q})
 \nonumber\\
 &\qquad=
 O\left(
 |\mathbf{q}|^{-4}
 C(\mathbf{q})C(\mathbf{k}-\mathbf{q})
 \right)
\end{align}
in magnitude, provided the covariance is
nonnegative. 
A bounded covariance gives ultraviolet
integrability in one dimension.

For derivative estimates, I divide the momentum
axis into a bounded interval and two asymptotic
regions. 
The complete exponential quotient is
smooth on the bounded interval when the covariance
is sufficiently differentiable. 
In each asymptotic
region I use an inverse-momentum coordinate,
including its Jacobian. 
The kernel contributes
an explicit endpoint power, while the transformed
covariance factors determine the remaining
regularity. 
Their differentiated asymptotics
must satisfy the endpoint hypotheses of
Appendix~\ref{app:graphdetails}. 
Boundedness of
$C$ alone proves convergence here, but does
not establish the required Sobolev derivative
bound.

\subsection{Incompressible Navier--Stokes equation}
\label{sec:navier}

Consider an incompressible velocity field
$u_i(\mathbf{x},t)$ in $d\ge2$ dimensions,
with $\partial_i u_i=0$. 
Eliminating pressure through the Leray projector gives
\begin{equation}
 \partial_tu_i
 +g\,\mathcal P_{ij}
 \partial_\ell(u_j u_\ell)
 =
 \nu\nabla^2u_i.
 \label{eq:NS}
\end{equation}
Repeated spatial indices are summed. For nonzero
momentum, the Fourier projector is
\begin{equation}
 P_{ij}(\mathbf{k})
 =
 \delta_{ij}
 -
 \frac{
 (\mathbf{k})_i(\mathbf{k})_j
 }{|\mathbf{k}|^2}.
 \label{eq:Leray}
\end{equation}
It satisfies
\begin{equation}
 P_{ij}(\mathbf{k})(\mathbf{k})_j=0,
 \qquad
 P_{ij}(\mathbf{k})P_{j\ell}(\mathbf{k})
 =
 P_{i\ell}(\mathbf{k}).
\end{equation}
I take the spatial mean velocity to vanish, so
the zero Fourier mode is absent.

The quadratic interaction is symmetric under
interchange of its incoming velocity fields.
Its Fourier vertex is
\begin{equation}
 M_{i;j\ell}(\mathbf{k})
 =
 -\frac{\mathrm{i}}{2}
 \left[
 (\mathbf{k})_\ell P_{ij}(\mathbf{k})
 +
 (\mathbf{k})_jP_{i\ell}(\mathbf{k})
 \right].
 \label{eq:NSvertex}
\end{equation}
The Fourier evolution equation becomes
\begin{align}
 \partial_tu_i(\mathbf{k},t)
 &=
 -\nu|\mathbf{k}|^2u_i(\mathbf{k},t)
 \nonumber\\
 &\quad+
 g\int_{\mathbb R^d}
 \frac{\mathrm{d}^d\mathbf{q}}{(2\pi)^d}
 M_{i;j\ell}(\mathbf{k})
 u_j(\mathbf{q},t)
 u_\ell(\mathbf{k}-\mathbf{q},t).
 \label{eq:NSFourier}
\end{align}
For fixed nonzero $\mathbf{k}$, this vertex
depends only on the outgoing momentum.
The operator norm of $P(\mathbf{k})$ is one,
and the vertex is bounded by a constant
times $|\mathbf{k}|$. 
Its Cartesian
momentum derivatives are nevertheless
singular at $\mathbf{k}=\mathbf{0}$.

I prescribe homogeneous, isotropic Gaussian
initial velocity fluctuations with transverse
covariance
\begin{align}
 &\mathbb E[
 \xi_i(\mathbf{k})\xi_j(\mathbf{k}')]
 \nonumber\\
 &\quad=
 (2\pi)^d
 \delta^{(d)}(\mathbf{k}+\mathbf{k}')
 P_{ij}(\mathbf{k})C(|\mathbf{k}|).
 \label{eq:NScov}
\end{align}
The scalar function $C$ is nonnegative and
specifies the initial spectrum. 
The projector
enforces incompressibility of the Gaussian field.

The linear solution is
\begin{equation}
 u_i^{[0]}(\mathbf{k},t)
 =
 \exp(-\nu|\mathbf{k}|^2t)
 \xi_i(\mathbf{k}).
\end{equation}
Substituting it into Eq.~\eqref{eq:NSFourier}
gives the first nonlinear coefficient,
\begin{align}
 u_i^{[1]}(\mathbf{k},t)
 &=
 \int_{\mathbb R^d}
 \frac{\mathrm{d}^d\mathbf{q}}{(2\pi)^d}
 M_{i;j\ell}(\mathbf{k})
 H_\nu(\mathbf{k},\mathbf{q};t)
 \nonumber\\
 &\quad\times
 \xi_j(\mathbf{q})
 \xi_\ell(\mathbf{k}-\mathbf{q}),
\end{align}
where
\begin{align}
 H_\nu(\mathbf{k},\mathbf{q};t)
 &=
 \exp(-\nu|\mathbf{k}|^2t)
 \frac{
 \exp[\nu\Delta(\mathbf{k},\mathbf{q})t]-1
 }{
 \nu\Delta(\mathbf{k},\mathbf{q})
 },
\\
 \Delta(\mathbf{k},\mathbf{q})
 &=
 |\mathbf{k}|^2-|\mathbf{q}|^2
 -|\mathbf{k}-\mathbf{q}|^2.
\end{align}
The scalar time integral is identical to
the one obtained for Burgers evolution.
In particular,
\begin{equation}
 H_\nu(\mathbf{k},\mathbf{q};t)
 \longrightarrow
 t\exp(-\nu|\mathbf{k}|^2t)
\end{equation}
as $\Delta\to0$. 
Its Taylor expansion
provides the regular evaluation formula
near this removable singularity.

Define the velocity covariance tensor by
\begin{align}
 &\mathbb E[
 u_i(\mathbf{k},t)u_m(\mathbf{k}',t)]
 \nonumber\\
 &\quad=
 (2\pi)^d
 \delta^{(d)}(\mathbf{k}+\mathbf{k}')
 P_{im}^{u}(\mathbf{k},t).
\end{align}
The contribution from
$g^2\mathbb E[u^{[1]}u^{[1]}]$ contains
four initial Gaussian fields. Wick's theorem
gives two equivalent cross-vertex pairings.
For nonzero external momentum, their sum is
\begin{align}
 P_{22,im}^{\mathrm{NS}}(\mathbf{k},t)
 &=
 2g^2
 \int_{\mathbb R^d}
 \frac{\mathrm{d}^d\mathbf{q}}{(2\pi)^d}
 |H_\nu(\mathbf{k},\mathbf{q};t)|^2
 \nonumber\\
 &\quad\times
 M_{i;j\ell}(\mathbf{k})
 \overline{M_{m;j'\ell'}(\mathbf{k})}
 \nonumber\\
 &\quad\times
 P_{jj'}(\mathbf{q})
 P_{\ell\ell'}(\mathbf{k}-\mathbf{q})
 \nonumber\\
 &\quad\times
 C(|\mathbf{q}|)
 C(|\mathbf{k}-\mathbf{q}|).
\end{align}
The factor of two counts the two cross-vertex
pairings. 
Their equality follows from the
symmetry of $M_{i;j\ell}$ and interchange
of the two incoming momenta. 
The projectors
contract the velocity indices of the initial
covariances. 
As in Burgers evolution, the
complete order-$g^2$ power spectrum also
contains the contraction of $u^{[0]}$
with $u^{[2]}$.

The tensor integral exposes a regularity issue
absent from the scalar Burgers example.
The internal projectors $P_{ij}(\mathbf{q})$ and $P_{ij}(\mathbf{k}-\mathbf{q})$ are bounded, but their Cartesian derivatives
are singular where their momentum arguments
vanish. 
I therefore analyze the neighborhoods of $\mathbf{q}=\mathbf{0}$ and
$\mathbf{k}-\mathbf{q}=\mathbf{0}$ separately, with fixed nonzero external $\mathbf{k}$.

Near $\mathbf{q}=\mathbf{0}$, introduce
\begin{equation}
 \mathbf{q}=\rho\mathbf{n},
 \qquad
 \rho=|\mathbf{q}|,
 \qquad
 |\mathbf{n}|=1.
\end{equation}
Then
\begin{equation}
 P_{ij}(\mathbf{q})
 =
 \delta_{ij}-n_i n_j,
 \qquad
 \mathrm{d}^d\mathbf{q}
 =
 \rho^{d-1}\mathrm{d}\rho\,
 \mathrm{d}\Omega_{d-1}.
\end{equation}
The projector now depends smoothly on the
angular variables and is independent of
$\rho$. 
Finitely many regular angular charts
cover the sphere. 
The remaining factors
are smooth in $\rho$ near zero, apart from
the specified covariance spectrum.

For example, if
\begin{equation}
 C(\rho)
 =
 \rho^a(\log\rho)^m A(\rho),
 \qquad a>-d,
\end{equation}
where $A$ has bounded derivatives through
the required order, the radial measure
produces the endpoint factor
\begin{equation}
 \rho^{d-1+a}(\log\rho)^m.
\end{equation}
A substitution $\rho=y^s$ gives bounded
derivatives through order $r$ when
\begin{equation}
 s(d+a)-1>r.
\end{equation}
The same analysis applies near
$\mathbf{k}-\mathbf{q}=\mathbf{0}$ after
interchanging the two incoming momenta.
Thus the angular decomposition resolves
the projector's directional dependence,
while the covariance controls radial
regularity.

At large internal momentum, with
$\mathbf{k}\ne\mathbf{0}$ fixed and
$t>0$,
\begin{equation}
 H_\nu(\mathbf{k},\mathbf{q};t)
 =
 \frac{
 \exp(-\nu|\mathbf{k}|^2t)
 }{
 2\nu|\mathbf{q}|^2
 }
 \left[1+O(|\mathbf{q}|^{-1})\right].
\end{equation}
The vertex is independent of
$\mathbf{q}$, and the internal projectors
remain bounded. 
Therefore the squared
time kernel contributes four inverse
powers of internal momentum. 
In $d$
dimensions, the radial ultraviolet
integral is bounded by a constant
multiple of
\begin{equation}
 \int^\infty
 \mathrm{d}\rho\,
 \rho^{d-5}
 C(\rho)^2,
\end{equation}
provided the covariance at
$|\mathbf{k}-\mathbf{q}|$ obeys
the corresponding large-momentum
bound. 
A bounded covariance gives
ultraviolet convergence for $d<4$.

To obtain the Sobolev certificate, I
compactify the large-momentum region
and include the radial Jacobian.
The transformed covariance and its
derivatives must then satisfy the
regularity conditions of
Appendix~\ref{app:graphdetails}.
A bounded spectrum establishes the
preceding convergence estimate but
does not guarantee bounded derivatives
after compactification. 
The projector
factors require regular angular
coordinates, while the radial factors
and covariance determine the endpoint
powers and smoothing substitutions.

The Burgers calculation establishes
the exact time-integrated quadratic
kernel, its removable denominator,
and the two cross-vertex Wick
contractions. 
Navier--Stokes retains
the same scalar time structure but
adds transverse tensor contractions.
For both equations, Gaussian
averaging reduces the first nonlinear
power-spectrum contribution to one
internal momentum integral. 
The
subsequent integration bounds depend
on the regularity of the prescribed
initial covariance.

\section{GGRW technical details and Euler--Poisson singularities}
\label{app:ggrw}
\subsection{GGRW kernels and one-loop momentum integrals}

I apply the general perturbative construction to the
Euler--Poisson equations in an Einstein--de Sitter (EdS)
universe. 
The regular growing solution has time-independent
momentum kernels, so its statistical coefficients reduce
to momentum integrals. 
This permits a direct identification
of the graph expansion with the GGRW hierarchy and an
explicit analysis of its one-loop integrals.

For pressureless matter in comoving coordinates and
conformal time $\tau$, the equations are
\begin{align}
 \partial_\tau\delta
 +\nabla\cdot[(1+\delta)\mathbf v]&=0,
 \nonumber\\
 \partial_\tau\mathbf v
 +\mathcal H\mathbf v
 +(\mathbf v\cdot\nabla)\mathbf v&=-\nabla\phi,
 \nonumber\\
 \nabla^2\phi
 &=\frac32\mathcal H^2\Omega_m\delta.
 \label{eq:epcomoving}
\end{align}
Here $\delta$ is the density contrast,
$\mathbf v$ the peculiar velocity in conformal
coordinates, and $\mathcal H=a'/a$ the conformal
Hubble parameter. 
EdS has $\Omega_m=1$ and
vanishing cosmological constant, with
\begin{equation}
 a(t)\propto t^{2/3},
 \qquad
 D_+(a)=a,
 \qquad
 f\equiv\frac{\mathrm d\log D_+}{\mathrm d\log a}=1.
 \label{eq:edsbackground}
\end{equation}

Set $\eta=\log a$ and introduce the density--velocity
doublet
\begin{equation}
 \Psi_a(\mathbf k,\eta)
 =
 \left(
 \delta(\mathbf k,\eta),
 -\frac{\theta(\mathbf k,\eta)}{\mathcal H}
 \right)_a,
 \qquad
 \theta=\nabla\cdot\mathbf v.
 \label{eq:doubletdef}
\end{equation}
Its evolution has the quadratic form
\begin{align}
 \partial_\eta\Psi_a(\mathbf k,\eta)
 +\Omega_{ab}\Psi_b(\mathbf k,\eta)
 &=
 \int\frac{\mathrm d^3q}{(2\pi)^3}
 \gamma_{abc}
 (\mathbf k,\mathbf q,\mathbf k-\mathbf q)
 \nonumber\\
 &\qquad\times
 \Psi_b(\mathbf q,\eta)
 \Psi_c(\mathbf k-\mathbf q,\eta),
 \label{eq:eddoublet}
\end{align}
where
\begin{equation}
 \Omega=
 \begin{pmatrix}
 0&-1\\
 -3/2&1/2
 \end{pmatrix}.
 \label{eq:edomat}
\end{equation}
The eigenvalues of $-\Omega$ are $1$ and $-3/2$.
Thus the linear system has a growing mode proportional
to $a$ and a decaying mode proportional to $a^{-3/2}$.
Hubble drag acts on the velocity, but self-gravity
preserves the growing density mode.

The EdS matrix and quadratic vertices are independent
of $\eta$. 
Consequently, the regular growing solution
factorizes into powers of $D_+$ and time-independent
momentum kernels. 
In a general FLRW background,
the propagators and perturbative kernels become
time dependent. 
For a single pressureless fluid
in $\Lambda$CDM, the kernels can be expanded in
momentum functions whose time-dependent coefficients
satisfy coupled ordinary differential equations
\cite{FasielloFujitaVlah2022}.
These coefficients can be calculated before the
momentum integrations, without retaining the
interaction times as additional integration variables.

Introduce an auxiliary vertex counter $g$,
\begin{equation}
 \partial_\eta\Psi+\Omega\Psi
 =
 g\,\gamma[\Psi,\Psi],
 \label{eq:edg}
\end{equation}
and impose the regular growing boundary condition
as $\eta\to-\infty$. 
The perturbative solution is
\begin{equation}
 \Psi_a(\mathbf k,\eta;g)
 =
 \sum_{r\ge1}
 g^{r-1}D_+^r(\eta)\Psi_a^{(r)}(\mathbf k).
 \label{eq:ggrwmapseries}
\end{equation}
The density component is
\begin{align}
 \delta^{(r)}(\mathbf k)
 &=
 \int
 \left[
 \prod_{j=1}^{r}
 \frac{\mathrm d^3q_j}{(2\pi)^3}
 \right]
 (2\pi)^3
 \delta_D^{(3)}
 \left(\sum_{j=1}^{r}\mathbf q_j-\mathbf k\right)
 \nonumber\\
 &\quad\times
 F_r^{(s)}(\mathbf q_1,\ldots,\mathbf q_r)
 \prod_{j=1}^{r}\delta_0(\mathbf q_j).
 \label{eq:Fnrep}
\end{align}
The symmetrized kernels $F_r^{(s)}$ follow from the
EdS quadratic vertices
\begin{equation}
 \alpha(\mathbf p,\mathbf q)
 =
 \frac{(\mathbf p+\mathbf q)\cdot\mathbf p}{p^2},
 \qquad
 \beta(\mathbf p,\mathbf q)
 =
 \frac{|\mathbf p+\mathbf q|^2
       (\mathbf p\cdot\mathbf q)}
      {2p^2q^2},
 \label{eq:alphabeta}
\end{equation}
where $p=|\mathbf p|$ and $q=|\mathbf q|$.
Substituting Eq.~\eqref{eq:ggrwmapseries} into
Eq.~\eqref{eq:edg} reproduces the algebraic GGRW
recursion. 
Each term of degree $r$ in the initial
field contains $r-1$ quadratic vertices.

\begin{proposition}[GGRW identification]
\label{prop:ggrwid}
For the regular EdS growing solution, the coefficient
with $K$ quadratic vertices in the general iterative
expansion equals the GGRW contribution of total
primordial degree $n+K$ to an $n$-point statistic.

For a connected contribution with $L$ statistical
loops, the number $I$ of primordial covariance
lines satisfies
\begin{equation}
 K=n-2+2L,
 \qquad
 I=n-1+L,
 \qquad
 D_+\text{-power}=2I.
 \label{eq:ggrwcount}
\end{equation}
\end{proposition}

\begin{proof}
An $n$-point contribution with $K$ quadratic
vertices contains $n+K$ initial fields.
Wick pairing joins them into
$I=(n+K)/2$ covariance lines.

Collapse each rooted interaction tree to its
external root. 
The connected covariance graph
has $n$ vertices and $I$ edges, so its
cycle number is $L=I-n+1$. 
Eliminating $I$
gives $K=n-2+2L$ and $I=n-1+L$.
Each initial field contributes one factor
of $D_+$, giving the stated growth power.
\end{proof}

The factorization assumes the regular growing
boundary condition. 
Initializing the fluid at
a finite scale factor with approximate growing
data generally introduces decaying-mode transients.
Their kernels acquire additional time dependence.

The linear density field is
\begin{equation}
 \delta_L(\mathbf k,a)
 =
 D_+(a)\delta_0(\mathbf k).
 \label{eq:deltalin}
\end{equation}
The dimensionless linear power or the smoothed
variance determines the physical size of
perturbative corrections. 
Powers of $D_+$
describe their time dependence once the
initial normalization has been fixed.

The loops in this expansion arise from
Gaussian averaging of a classical random
field. 
For the power spectrum,
\begin{equation}
 P(k,a)
 =
 D_+^2P_{11}(k)
 +D_+^4[P_{22}(k)+P_{13}(k)]
 +D_+^6P_{\mathrm{2loop}}(k)+\cdots.
 \label{eq:ggrwpower}
\end{equation}
The one-loop coefficients are
\begin{align}
 P_{22}(k)
 &=
 2\int\frac{\mathrm d^3q}{(2\pi)^3}
 \left|
 F_2^{(s)}(\mathbf q,\mathbf k-\mathbf q)
 \right|^2
 P_0(q)P_0(|\mathbf k-\mathbf q|),
 \nonumber\\
 P_{13}(k)
 &=
 6P_0(k)
 \int\frac{\mathrm d^3q}{(2\pi)^3}
 F_3^{(s)}(\mathbf k,\mathbf q,-\mathbf q)
 P_0(q).
 \label{eq:p22p13}
\end{align}
For the bispectrum,
\begin{equation}
 B
 =
 D_+^4B_{\mathrm{tree}}
 +D_+^6B_{\mathrm{1loop}}
 +D_+^8B_{\mathrm{2loop}}+\cdots.
 \label{eq:ggrwbis}
\end{equation}
The same counting applies to higher connected
correlations, including cumulants of the
density averaged over a Gaussian ball,
\begin{equation}
 \kappa_{n,R}^{(L)}(a)
 =
 \left\langle\delta_R^n(a)\right\rangle_{c,L}.
 \label{eq:ggrwkappa}
\end{equation}
The numerical algorithm calculates the momentum
coefficient at fixed order. 
Its EdS time dependence
is restored by Eq.~\eqref{eq:ggrwcount}.

I now specify the statistical input. The initial
growing density amplitude is Gaussian, with
\begin{equation}
 \mathbb E[
 \delta_0(\mathbf k)\delta_0(\mathbf k')]
 =
 (2\pi)^3
 \delta_D^{(3)}(\mathbf k+\mathbf k')P_0(k).
 \label{eq:ggrwcov}
\end{equation}
Here $P_0(k)$ is the prescribed linear matter
power spectrum at a reference epoch normalized
by $D_+=1$. 
It is an input covariance, not
the nonlinear power spectrum being calculated.

The original GGRW benchmark uses a cold-dark-matter
model with a Harrison--Zel'dovich primordial
spectrum. For a modern linear matter benchmark,
one may instead use the total CDM--baryon
density spectrum. 
In the adiabatic, pressureless
single-fluid approximation, its transfer function
can be written
\begin{equation}
 T_m(k)
 =
 f_cT_c(k)+f_bT_b(k),
 \qquad
 f_c+f_b=1,
\end{equation}
where $f_c$ and $f_b$ are the CDM and baryon
fractions. 
Accordingly,
\begin{equation}
 P_0(k)=A_s k^{n_s}T_m(k)^2
\end{equation}
with dimensional reference factors absorbed into
$A_s$. 
This spectrum contains the baryonic transfer
features while retaining the same EdS evolution
kernels in the stated single-fluid approximation.
Scale-dependent growth from additional dynamical
components requires an extension of those kernels.

For the endpoint analysis I impose regularity
conditions directly on $P_0$. 
In the infrared,
take
\begin{equation}
 P_0(k)=k^{n_s}A_{\mathrm{IR}}(k),
 \qquad
 A_{\mathrm{IR}}\in C^2([0,k_{\mathrm{IR}}]),
\end{equation}
with $n_s>-1$. 
At finite nonzero momentum,
require $P_0\in C^2$. 
In the ultraviolet,
suppose that, for $j=0,1,2$,
\begin{equation}
 \left|
 \frac{\mathrm d^jP_0(k)}{\mathrm d k^j}
 \right|
 \le
 C_j k^{n_s-4-j}
 \left[
 1+\log(k/k_{\mathrm{UV}})
 \right]^2,
 \qquad k\ge k_{\mathrm{UV}},
 \label{eq:cdmtail}
\end{equation}
where $-1<n_s<3$ and
$k_{\mathrm{UV}}$ is chosen beyond the
transfer-function turnover. 
These bounds describe
the usual logarithmically corrected matter-spectrum
tail, subject to verification for the selected
transfer function. 
The historical case $n_s=1$
has
\begin{equation}
 P_0(k)=O(k^{-3}\log^2 k).
\end{equation}
The derivative conditions, rather than this
leading value alone, enter the Sobolev certificate.

A second ingredient is the hard-pair behavior
of the symmetrized gravitational kernels.
For one pair of large opposite momenta and
fixed remaining momenta, the explicitly
verified low-order kernels satisfy
\begin{equation}
 F_r^{(s)}
 (\mathbf k_1,\ldots,\mathbf k_{r-2},
 \mathbf p,-\mathbf p)
 =
 O(p^{-2}),
 \qquad p\to\infty.
 \label{eq:hardpair}
\end{equation}
The leading contributions of the unsymmetrized
terms cancel after their permutations are added.
GGRW use this decoupling together with the
initial spectrum to analyze ultraviolet
convergence. 
At higher orders, or when several
independent momentum combinations become hard,
the complete kernel requires a corresponding
derivation.

For Gaussian-ball observables, define
\begin{equation}
 \delta_R(\mathbf x,a)
 =
 \int\frac{\mathrm d^3k}{(2\pi)^3}
 \exp(-k^2R^2/4)
 \exp(\mathrm i\mathbf k\cdot\mathbf x)
 \delta(\mathbf k,a).
 \label{eq:gaussianball}
\end{equation}
Every external momentum is weighted by a
Gaussian factor. 
Internal loop momenta are
controlled by the interaction kernels and
the covariance spectrum. 
Their convergence
must be checked in all simultaneous soft
and hard regions.

\begin{proposition}[Degree-eight GGRW dimension bound]
\label{prop:ggrwdim}
For the regular EdS growing hierarchy with
Gaussian initial data, every connected
contribution of total primordial degree
at most eight can be represented using
at most four independent primordial
covariance momenta. 
A conservative
Gaussian-ball representation therefore has
\begin{equation}
 D\le12.
 \label{eq:ggrwD}
\end{equation}
Momentum conservation and rotational symmetry
can reduce this dimension.
\end{proposition}

\begin{proof}
A contribution of total primordial degree
at most eight contains at most four
Gaussian covariance contractions.
Assign one three-dimensional momentum
to each covariance line. 
The vertex
constraints express all other momenta
as linear combinations of these variables.
Thus twelve real momentum coordinates suffice.
\end{proof}

The dimension bound is independent of
the ultraviolet cutoff. 
Its derivative
constants need not be. 
If the complete
degree-eight integrands admit uniform
$W_\infty^2$ certificates after their
momentum transformations, the general
integration theorem gives the conservative
query exponent
\begin{equation}
 \frac{D}{D+2}\le\frac67.
\end{equation}
Establishing this estimate for all degree-eight
GGRW contributions requires the corresponding
multi-hard and partial-momentum bounds.

The connected contributions through degree eight
are organized as follows:
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Connected function & Loop order & Growth power
& Covariance lines & Highest kernel \\
\midrule
2-point & 0 & $a^2$ & 1 & $F_1$ \\
2-point & 1 & $a^4$ & 2 & $F_3$ \\
2-point & 2 & $a^6$ & 3 & $F_5$ \\
2-point & 3 & $a^8$ & 4 & $F_7$ \\
3-point & 0 & $a^4$ & 2 & $F_2$ \\
3-point & 1 & $a^6$ & 3 & $F_4$ \\
3-point & 2 & $a^8$ & 4 & $F_6$ \\
4-point & 0 & $a^6$ & 3 & $F_3$ \\
4-point & 1 & $a^8$ & 4 & $F_5$ \\
5-point & 0 & $a^8$ & 4 & $F_4$ \\
\bottomrule
\end{tabular}
\end{center}
The connected six-point function begins at
primordial degree ten.

I now establish the endpoint behavior of the
one-loop power-spectrum integrals.
For $n_s>-1$, both $P_{22}$ and $P_{13}$
are separately infrared convergent.
Their leading soft-momentum contributions nevertheless
cancel in the sum $P_{22}+P_{13}$, as required by the
equivalence principle~\cite{Bernardeau2002}.
This cancellation can be implemented at the integrand
level, as in the infrared-safe formulation of
Carrasco et al.~\cite{Carrasco2014IR}.
I retain the separate representations here to
exploit the lower-dimensional radial integral
for $P_{13}$.
The $P_{22}$ contribution is
\begin{equation}
 P_{22}(k)
 =
 2\int\frac{\mathrm d^3q}{(2\pi)^3}
 \left|
 F_2^{(s)}(\mathbf q,\mathbf k-\mathbf q)
 \right|^2
 P_0(q)P_0(|\mathbf k-\mathbf q|).
 \label{eq:P22cert}
\end{equation}
For the symmetrized EdS kernel,
\begin{equation}
 F_2^{(s)}(\mathbf p,\mathbf q)
 =
 \frac57
 +\frac12
 \frac{\mathbf p\cdot\mathbf q}{pq}
 \left(\frac pq+\frac qp\right)
 +\frac27
 \left(\frac{\mathbf p\cdot\mathbf q}{pq}\right)^2.
\end{equation}
This expression permits direct analysis of the
two soft regions and the hard-momentum limit.

Fix $\mathbf k\ne\mathbf0$. 
Near $\mathbf q=\mathbf0$, write
\begin{equation}
 \mathbf q=\rho\mathbf n,
 \qquad
 \rho=|\mathbf q|,
 \qquad
 |\mathbf n|=1.
\end{equation}
The kernel expands as
\begin{equation}
 F_2^{(s)}
 (\rho\mathbf n,\mathbf k-\rho\mathbf n)
 =
 \frac{\mathbf k\cdot\mathbf n}{2\rho}
 +O(1).
\end{equation}
The remainder and its required derivatives
are regular in $\rho$ and in smooth angular
coordinates for sufficiently small $\rho$.
Using the infrared spectrum
$P_0(\rho)=\rho^{n_s}A_{\mathrm{IR}}(\rho)$,
the full radial integrand, including the
measure $\rho^2\mathrm d\rho$, takes the form
\begin{equation}
 \rho^{n_s}
 H_{\mathrm{IR}}(\rho,\mathbf n)
 \,\mathrm d\rho\,\mathrm d\Omega_2,
\end{equation}

where
\begin{equation}
 H_{\mathrm{IR}}(\rho,\mathbf n)
 =
 \frac{2}{(2\pi)^3}
 A_{\mathrm{IR}}(\rho)
 P_0(|\mathbf k-\rho\mathbf n|)
 \left|
 \rho F_2^{(s)}
 (\rho\mathbf n,\mathbf k-\rho\mathbf n)
 \right|^2.
\end{equation}
For $\rho<k/2$, the argument of $P_0$
remains separated from zero, while
$\rho F_2^{(s)}$ is smooth in $\rho$
and the angular variables. 
The stated
$C^2$ assumptions on $A_{\mathrm{IR}}$
and $P_0$, together with the product
and chain rules, therefore give bounded
derivatives of $H_{\mathrm{IR}}$ through
order two on regular angular charts.

Choose an integer $s_{\mathrm{IR}}>0$
satisfying
\begin{equation}
 s_{\mathrm{IR}}(n_s+1)-1>2.
\end{equation}
The substitution
$\rho=y^{s_{\mathrm{IR}}}$,
including its Jacobian, gives
\begin{equation}
 s_{\mathrm{IR}}
 y^{s_{\mathrm{IR}}(n_s+1)-1}
 H_{\mathrm{IR}}
 (y^{s_{\mathrm{IR}}},\mathbf n)
 \,\mathrm dy\,\mathrm d\Omega_2.
\end{equation}
This function has bounded derivatives
through order two at $y=0$.
For the Harrison--Zel'dovich value
$n_s=1$, the choice $s_{\mathrm{IR}}=2$
produces the factor $2y^3$.

The second soft region,
$\mathbf k-\mathbf q\to\mathbf0$,
is identical after setting
$\mathbf p=\mathbf k-\mathbf q$.
A finite collection of regular angular
charts covers the corresponding spheres.
Together with a compact region separated
from both soft points, these charts
control the bounded-momentum domain.

The hard region admits a particularly
simple exact expression. 
Write
\begin{equation}
 \mathbf q=\rho\mathbf n,
 \qquad
 \mu=\frac{\mathbf k\cdot\mathbf n}{k},
 \qquad
 x=\frac{k}{\rho}.
\end{equation}
The second-order kernel becomes
\begin{equation}
 F_2^{(s)}
 (\mathbf q,\mathbf k-\mathbf q)
 =
 \frac{k^2}{14\rho^2}
 \frac{
 3-10\mu^2+7x\mu
 }{
 1-2x\mu+x^2
 }.
\end{equation}
For $\rho>2k$, the denominator is
uniformly separated from zero.
The kernel and its differentiated
asymptotic expansion are therefore
uniform in the angular variables,
with
\begin{equation}
 F_2^{(s)}
 (\mathbf q,\mathbf k-\mathbf q)
 =
 \frac{k^2}{14\rho^2}
 (3-10\mu^2)
 +O(\rho^{-3}).
\end{equation}

The differentiated ultraviolet bounds on
$P_0$ now determine the endpoint behavior.
The radial integrand, including its measure,
obeys
\begin{equation}
 \rho^2
 \left|F_2^{(s)}\right|^2
 P_0(\rho)
 P_0(|\mathbf k-\rho\mathbf n|)
 =
 O\left(
 \rho^{2n_s-10}
 [1+\log\rho]^4
 \right),
\end{equation}
with corresponding derivative bounds.
Under $z=1/\rho$, including
$\mathrm d\rho=z^{-2}\mathrm dz$,
the transformed integrand has order
\begin{equation}
 O\left(
 z^{8-2n_s}
 [1+|\log z|]^4
 \right).
\end{equation}
For $n_s<3$, the endpoint exponent
$8-2n_s$ is greater than two.
The differentiated kernel and spectrum
bounds therefore give a $C^2$ extension
at $z=0$, uniformly in regular angular
coordinates.

The soft neighborhoods, compact region,
and hard region provide a finite
$W_\infty^2$ representation of $P_{22}$
under the stated spectral assumptions.
The transformed derivative bound depends
on the actual functions
$A_{\mathrm{IR}}$ and $P_0$,
the external momentum $k$, and the
chosen coordinate charts. 
These
dependencies enter the constant
$M_{22}$ rather than the query exponent.

The second one-loop contribution is
\begin{equation}
 P_{13}(k)
 =
 6P_0(k)
 \int\frac{\mathrm d^3q}{(2\pi)^3}
 F_3^{(s)}(\mathbf k,\mathbf q,-\mathbf q)
 P_0(q).
 \label{eq:P13vector}
\end{equation}
Angular integration gives the standard
one-dimensional EdS representation
\cite{Makino1992},
\begin{equation}
 P_{13}(k)
 =
 \frac{k^3P_0(k)}{252(4\pi^2)}
 \int_0^\infty
 \mathrm dr\,P_0(kr)\mathcal K_{13}(r),
 \label{eq:P13radial}
\end{equation}
where
\begin{align}
 \mathcal K_{13}(r)
 &=
 \frac{12}{r^2}
 -158+100r^2-42r^4
 \nonumber\\
 &\quad+
 \frac{3}{r^3}
 (r^2-1)^3(7r^2+2)
 \log\left|
 \frac{1+r}{1-r}
 \right|.
 \label{eq:K13}
\end{align}
The apparent singularities of this expression
cancel in the complete kernel.

At $r=1$, write $r=1+h$. 
Direct expansion gives
\begin{align}
 \mathcal K_{13}(1+h)
 &=
 -88+8h-116h^2
 \nonumber\\
 &\quad+
 216h^3
 \left[
 \log2-1-\log|h|
 \right]
 +O(h^4|\log|h||).
 \label{eq:K13one}
\end{align}
The term $h^3\log|h|$ has two continuous
derivatives at $h=0$. 
Thus the complete
kernel belongs to $C^2$ across $r=1$.
Its polynomial prefactor must be combined
with the logarithm before differentiation
or numerical evaluation.

At large $r$,
\begin{equation}
 \mathcal K_{13}(r)
 =
 -\frac{488}{5}
 +\frac{96}{5r^2}
 -\frac{160}{21r^4}
 +O(r^{-6}).
 \label{eq:K13infty}
\end{equation}
Its differentiated asymptotic expansion
is bounded through second order.
The ultraviolet spectrum gives
\begin{equation}
 P_0(kr)
 =
 O\left(
 r^{n_s-4}[1+\log r]^2
 \right).
\end{equation}
Hence the radial integral converges for $n_s<3$.

To establish the derivative bound,
choose an integer $s_{\mathrm{UV}}$
satisfying
\begin{equation}
 s_{\mathrm{UV}}(3-n_s)-1>2
\end{equation}
and set $r=y^{-s_{\mathrm{UV}}}$.
Including the Jacobian, the ultraviolet
integrand becomes
\begin{align}
 f_{13}^{\mathrm{UV}}(y)
 &=
 s_{\mathrm{UV}}
 y^{-s_{\mathrm{UV}}-1}
 P_0(ky^{-s_{\mathrm{UV}}})
 \nonumber\\
 &\quad\times
 \mathcal K_{13}(y^{-s_{\mathrm{UV}}}).
 \label{eq:P13x}
\end{align}
The ultraviolet derivative bounds on
$P_0$ and the expansion
\eqref{eq:K13infty} imply
\begin{equation}
 \left|
 \frac{\mathrm d^j
 f_{13}^{\mathrm{UV}}}{\mathrm dy^j}
 \right|
 \le
 C_j
 y^{s_{\mathrm{UV}}(3-n_s)-1-j}
 [1+|\log y|]^2,
 \qquad j=0,1,2.
\end{equation}
All three expressions tend to zero as
$y\to0$. 
For $n_s=1$, the choice
$s_{\mathrm{UV}}=2$ gives the familiar
endpoint factor of order
$y^3(\log y)^2$.

The infrared radial expansion is
\begin{equation}
 \mathcal K_{13}(r)
 =
 -168+\frac{928}{5}r^2
 -\frac{4512}{35}r^4
 +O(r^6).
 \label{eq:K13zero}
\end{equation}
Since $P_0(kr)=r^{n_s}$ times a
regular factor, the substitution
$r=y^{s_{\mathrm{IR}}}$ used for
the $P_{22}$ soft region also gives
two bounded derivatives at $r=0$.
The compact intervals away from these
endpoints are $C^2$ by the regularity
assumed for $P_0$.

The complete one-loop calculation thus
admits a finite collection of transformed
integrands in $W_\infty^2$, with norms
bounded by a constant
$M_{\mathrm{1loop}}$ determined by the
specified spectrum and coordinate maps.
Applying Theorem~\ref{thm:main} with
$r=2$, and retaining at most three
momentum coordinates, gives
\begin{equation}
 N_{\mathrm{eval}}
 =
 O\left[
 \max\left\{
 1,
 \left(
 \frac{M_{\mathrm{1loop}}}{\epsilon}
 \right)^{3/5}
 \right\}
 \right].
 \label{eq:ggrwoneLoop}
\end{equation}
The gate cost includes reversible
evaluation of the spectrum, kernels,
and coordinate maps. 
This is the
quantum integration upper bound for
the specified representation.
Rotational reduction also gives a
two-dimensional representation of
$P_{22}$ and the one-dimensional
representation \eqref{eq:P13radial}.
FAST-PT and FFTLog-based methods exploit the
convolution structure of these loop integrals
\cite{FASTPT,FFTLogLoops}. Their computational
costs, together with the reversible integrand
evaluation and interpolation overhead, must
enter any end-to-end comparison for the
physical GGRW coefficients.

\subsection{Flat-space Euler--Poisson and caustic formation}

The GGRW expansion describes the regular
single-stream branch of pressureless
gravitational evolution. 
I now identify
the singularity that limits this branch,
first in flat space and then in an
expanding background.

Let $\rho(\mathbf x,t)\ge0$ be the
mass density, $\mathbf u(\mathbf x,t)$
the Eulerian velocity, and
$\Phi(\mathbf x,t)$ the Newtonian
potential. 
The isentropic Euler--Poisson
system is
\begin{align}
 \partial_t\rho
 +\nabla\cdot(\rho\mathbf u)&=0,
 \label{eq:flatEPcont}\\
 \partial_t\mathbf u
 +(\mathbf u\cdot\nabla)\mathbf u
 +\frac{1}{\rho}\nabla p(\rho)
 &=-\nabla\Phi,
 \label{eq:flatEPmom}\\
 \Delta\Phi
 &=c_dG(\rho-\rho_b).
 \label{eq:flatEPpois}
\end{align}
The coefficient $c_d$ fixes the
dimensional Newtonian normalization.
For an isolated system,
$\rho_b=0$ and the potential obeys
the appropriate condition at infinity.
On a periodic domain, the source
must have zero mean, so
$\rho_b=\langle\rho\rangle$.
The pressureless model has $p=0$.

The Cauchy data are
\begin{equation}
 \rho(\mathbf x,0)=\rho_0(\mathbf x),
 \qquad
 \mathbf u(\mathbf x,0)=\mathbf u_0(\mathbf x).
 \label{eq:flatEPdata}
\end{equation}
The potential is fixed by the
Poisson constraint and its boundary
conditions; it is not independent
initial data.

For an isentropic pressure law with
\begin{equation}
 c_s^2(\rho)=p'(\rho)>0,
\end{equation}
the Euler block is symmetrizable
hyperbolic away from vacuum.
The Poisson equation supplies a
nonlocal elliptic constraint.
Its force does not introduce an
additional propagating characteristic.
The local characteristic speeds are
$\mathbf u\cdot\mathbf n\pm c_s$
and the advected speeds.
When $p=0$, the acoustic speeds coalesce.
At positive density, the principal Euler
matrix is no longer diagonalizable,
and the pressureless system becomes
weakly hyperbolic.

The distinction affects local theory.
For smooth positive-density solutions
with a regular pressure law,
classical evolution continues while
the necessary Sobolev norms and
density conditions remain controlled.
Physical-vacuum boundaries require
additional weighted estimates
\cite{GuLei2014}. 
Pressureless
Euler--Poisson instead admits a
characteristic description until
the Lagrangian map loses invertibility.
Critical-threshold and blowup results
depend on the force sign, dimension,
and initial compression
\cite{EngelbergLiuTadmor2001,ChoiKimKooTadmor2024}.

The nonlocal force can be written
for an isolated system as
\begin{equation}
 \nabla\Phi(\mathbf x,t)
 =
 G\int_{\mathbb R^d}
 K_d(\mathbf x-\mathbf y)
 \rho(\mathbf y,t)\,\mathrm d^dy,
 \qquad
 K_d(\mathbf z)\propto
 \frac{\mathbf z}{|\mathbf z|^d}.
 \label{eq:flatEPforce}
\end{equation}
The velocity transports the density,
and the transported density changes
the gravitational force. The
convective derivative can steepen
velocity gradients while gravity
amplifies compression.

The force is irrotational. Taking
the curl of the momentum equation
eliminates $\nabla\Phi$.
For barotropic pressure, the
pressure force also produces no
baroclinic vorticity source.
An initially irrotational smooth
flow therefore remains irrotational
before singularity formation.

The pressureless dynamics is most
transparent in Lagrangian coordinates.
Let $\mathbf X(\mathbf q,t)$ be the
trajectory starting from label
$\mathbf q$:
\begin{equation}
 \frac{\mathrm d\mathbf X}{\mathrm dt}
 =
 \mathbf u(\mathbf X,t),
 \qquad
 \mathbf X(\mathbf q,0)=\mathbf q.
 \label{eq:flatLagrange}
\end{equation}
Define
\begin{equation}
 J(\mathbf q,t)
 =
 \det\nabla_{\mathbf q}
 \mathbf X(\mathbf q,t).
\end{equation}
Mass conservation gives
\begin{equation}
 \rho(\mathbf X(\mathbf q,t),t)
 J(\mathbf q,t)
 =
 \rho_0(\mathbf q),
 \label{eq:massjac}
\end{equation}
while each trajectory satisfies
\begin{equation}
 \frac{\mathrm d^2\mathbf X}{\mathrm dt^2}
 =
 -\nabla\Phi(\mathbf X,t).
 \label{eq:flatparticle}
\end{equation}

As long as $J>0$, the flow map is
locally invertible and the
Eulerian density is single-valued.
A caustic forms when $J$ reaches
zero in a region carrying nonzero
initial mass. 
Equation~\eqref{eq:massjac}
then gives an unbounded density.
Beyond the first crossing,
different Lagrangian labels can
occupy the same Eulerian position.
Their velocities need not agree,
so a single-stream pressureless
Eulerian description no longer
represents the multi-stream flow.

This caustic differs from a
compressible Euler shock.
A shock requires a weak solution
and an admissibility condition.
The pressureless caustic is a
loss of invertibility of the
particle-position map.
The GGRW hierarchy describes
the regular single-stream evolution.
Its fixed-order coefficients can
remain mathematically defined after
shell crossing, but they do not
provide a continuation of the
physical multi-stream dynamics.

For smooth isolated solutions,
the Euler--Poisson system conserves
mass and total energy.
Define the internal-energy density
$\Pi(\rho)$ by
\begin{equation}
 \rho\Pi'(\rho)-\Pi(\rho)=p(\rho).
\end{equation}
The energy is
\begin{equation}
 E_{\mathrm{flat}}
 =
 \int
 \left[
 \frac12\rho|\mathbf u|^2
 +\Pi(\rho)
 \right]\mathrm d^dx
 +
 \frac12\int\rho\Phi\,\mathrm d^dx.
 \label{eq:flatenergy}
\end{equation}
The gravitational term is negative
for attractive gravity under the
usual isolated-system convention.
Pressureless evolution has
$\Pi=0$ and no viscous damping.
The energy conservation law does
not prevent concentration of
density or velocity gradients.

The mathematical structures of
several Euler--Poisson models
are distinguished below.
\begin{center}
\footnotesize
\begin{tabularx}{\textwidth}
{@{}p{0.18\textwidth}p{0.27\textwidth}
p{0.24\textwidth}X@{}}
\toprule
Model & Principal PDE type &
Singular mechanism & Application \\
\midrule
Pressureless, attractive &
Degenerate hyperbolic--elliptic &
Caustics, density concentration,
multistreaming &
Collisionless dust before crossing \\
Isentropic, attractive &
Symmetrizable hyperbolic--elliptic
away from vacuum &
Shocks, collapse, vacuum degeneracy &
Self-gravitating gas \\
Pressureless, repulsive &
Degenerate hyperbolic--elliptic &
Critical-threshold gradient blowup
or global smoothness &
Cold plasma \\
Periodic neutralized &
Euler classification determined by
the pressure law, with mean-zero
Poisson source &
Depends on pressure and force sign &
Homogeneous-background perturbations \\
\bottomrule
\end{tabularx}
\end{center}
The cosmological equations follow
the neutralized-background structure
after the homogeneous FRW solution
has been separated. 
Expansion then
modifies the velocity equation and
the linear growth of density
perturbations.

\subsection{Einstein--de Sitter expansion and algebraic damping}

I derive the effect of expansion on
peculiar motion and density growth.
Hubble drag suppresses free peculiar
velocities, but self-gravity retains
a growing density mode. 
Expansion
therefore changes the rate of
gravitational focusing without
providing a spatial regulator for
pressureless matter.

Let physical and comoving positions
be related by $\mathbf r=a(t)\mathbf x$.
Decompose the physical velocity as
\begin{equation}
 \dot{\mathbf r}
 =
 H(t)\mathbf r+\mathbf v(\mathbf x,t),
 \qquad
 H=\frac{\dot a}{a},
 \label{eq:hubbledecomp}
\end{equation}
and write
\begin{equation}
 \rho(\mathbf r,t)
 =
 \bar\rho(t)[1+\delta(\mathbf x,t)].
\end{equation}
Subtracting the homogeneous FRW
solution gives
\begin{align}
 \dot\delta
 +\frac1a\nabla\cdot[(1+\delta)\mathbf v]
 &=0,
 \label{eq:comovcontapp}\\
 \dot{\mathbf v}
 +H\mathbf v
 +\frac1a(\mathbf v\cdot\nabla)\mathbf v
 &=-\frac1a\nabla\phi,
 \label{eq:comovmomapp}\\
 \nabla^2\phi
 &=4\pi Ga^2\bar\rho\,\delta.
 \label{eq:comovpoisapp}
\end{align}
Here $\nabla$ differentiates with
respect to comoving position.

For a freely moving particle,
\begin{equation}
 \dot{\mathbf v}+H\mathbf v=0
 \quad\Longrightarrow\quad
 \mathbf v\propto a^{-1}.
 \label{eq:redshiftv}
\end{equation}
Its peculiar kinetic energy falls
as $a^{-2}$. 
This damping is
spatially homogeneous. 
It contains
no factor of $k^2$ and therefore
does not suppress high spatial
frequencies more strongly than
low ones.

For EdS,
\begin{equation}
 a(t)\propto t^{2/3},
 \qquad
 H(t)=\frac{2}{3t},
 \qquad
 4\pi G\bar\rho=\frac32H^2.
 \label{eq:EdSfactsapp}
\end{equation}
Free peculiar velocities decay as
$t^{-2/3}$. 
Since $H\propto t^{-1}$,
the integrated damping produces
algebraic decay in cosmic time.

Linearizing
Eqs.~\eqref{eq:comovcontapp}--
\eqref{eq:comovpoisapp}
gives the density equation
\begin{equation}
 \ddot\delta
 +2H\dot\delta
 -4\pi G\bar\rho\,\delta=0.
 \label{eq:deltalinearEdS}
\end{equation}
Its independent EdS solutions are
\begin{equation}
 D_+(t)=a(t)\propto t^{2/3},
 \qquad
 D_-(t)=a^{-3/2}(t)\propto t^{-1}.
 \label{eq:EdSmodesapp}
\end{equation}
Self-gravity overcomes Hubble drag
on the growing branch. 
In
$\eta=\log a$, these solutions
become exponentials with constant
exponents $1$ and $-3/2$,
as obtained from Eq.~\eqref{eq:edomat}.

For comparison, the neutralized
homogeneous flat-space Jeans
linearization with constant
density $\rho_0$ obeys
\begin{equation}
 \ddot\delta
 -4\pi G\rho_0\,\delta=0,
 \label{eq:flatlinearinstability}
\end{equation}
and therefore has an unstable mode
\begin{equation}
 \delta_+(t)
 \propto
 \exp\left(\sqrt{4\pi G\rho_0}\,t\right).
 \label{eq:flatlinearinstabilitygrowth}
\end{equation}
EdS expansion replaces this
exponential growth law by
\begin{equation}
 \delta_+(t)\propto t^{2/3}.
 \label{eq:EdSalgebraicgrowth}
\end{equation}
The instability grows more slowly
in cosmic time, but it remains
an instability.

Expansion also leaves the
Lagrangian criterion for shell
crossing unchanged. 
Let
$\mathbf X(\mathbf q,t)$ be the
comoving particle-position map
and define
\begin{equation}
 J(\mathbf q,t)
 =
 \det\nabla_{\mathbf q}\mathbf X.
 \label{eq:EdSJacobian}
\end{equation}
If the labels coincide with
comoving positions at an initial
epoch when $J=1$, mass
conservation gives
\begin{equation}
 1+\delta(\mathbf X(\mathbf q,t),t)
 =
 \frac{1+\delta_i(\mathbf q)}{J(\mathbf q,t)}.
 \label{eq:EdSmassjacobian}
\end{equation}
Shell crossing occurs when the
Jacobian vanishes in a region
with nonzero mass.

Plane-parallel growing solutions
provide an exact pre-crossing
example. 
Using uniform Lagrangian
labels at $a=0$, write
\begin{equation}
 X(q,a)=q+a\,s(q).
 \label{eq:EdSplanarsolution}
\end{equation}
Then
\begin{equation}
 J(q,a)=1+a\,s'(q).
 \label{eq:EdSplanarjacobian}
\end{equation}
If $\min_qs'(q)<0$, the first
crossing occurs at
\begin{equation}
 a_{\mathrm{sc}}
 =
 -\frac{1}{\min_qs'(q)}.
 \label{eq:EdSshellcrossingscale}
\end{equation}
Thus a growing-mode solution
can reach a caustic at finite
scale factor despite Hubble drag.

At a generic first
one-dimensional crossing,
the minimum of $J$ touches zero:
\begin{equation}
 J(q_c,t_c)=0,
 \qquad
 \partial_qJ(q_c,t_c)=0,
 \qquad
 \partial_q^2J(q_c,t_c)\ne0.
 \label{eq:firstcausticgenericity}
\end{equation}
Consequently,
\begin{equation}
 J(q,t_c)\sim C(q-q_c)^2,
 \qquad
 X-X_c\sim C'(q-q_c)^3,
 \label{eq:firstcausticscaling}
\end{equation}
and mass conservation gives
\begin{equation}
 \rho(X,t_c)
 \sim
 |X-X_c|^{-2/3}.
 \label{eq:firstcausticdensity}
\end{equation}
A generic fold after crossing
has the exponent $-1/2$.
These powers follow from the
local geometry of the
Lagrangian map. 
Expansion changes
the time and coefficients of
the crossing, not its generic
singularity type.

The distinction between temporal
damping and spatial regularization
is important for the loop
calculation. 
Hubble drag slows
the growth of density
perturbations. 
The ultraviolet
convergence of the GGRW
integrals instead follows from
their momentum kernels and
the initial spectrum.
No $k^2$ smoothing follows
from the term $H\mathbf v$.

The Layzer--Irvine relation describes the
energy balance of self-gravitating matter
in an expanding background.
Let $T$ denote its peculiar kinetic energy
and $W$ its gravitational potential energy
relative to the homogeneous background,
assuming these quantities are finite or
suitably regulated. 
They satisfy~\cite{AvelinoBarreira2012}
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}(T+W)
 +H(2T+W)=0.
 \label{eq:LayzerIrvine}
\end{equation}
For attractive gravity,
$W<0$ in the usual bound-system
convention. 
Expansion reduces
free peculiar kinetic energy,
while gravitational attraction
can convert potential energy
into peculiar motion.
When $2T+W=0$, the explicit
Hubble exchange vanishes at
leading order.

I now formulate a corresponding
energy criterion for a general
PDE written on an expanding
background. 
Let
\begin{equation}
 U_{\mathrm{phys}}(\mathbf r,t)
 =
 a^{-\sigma}(t)V(\mathbf x,t),
 \qquad
 \mathbf r=a(t)\mathbf x.
 \label{eq:genericrescale}
\end{equation}
At fixed physical position,
\begin{align}
 \left.\partial_tU_{\mathrm{phys}}\right|_{\mathbf r}
 &=
 a^{-\sigma}
 \left[
 \left.\partial_tV\right|_{\mathbf x}
 -H\mathbf x\cdot\nabla_{\mathbf x}V
 -\sigma HV
 \right].
 \label{eq:genericderivative}
\end{align}
After the homogeneous expansion
flow has been absorbed into the
comoving variables, an evolution
equation may take the form
\begin{equation}
 \partial_tV
 =
 \mathcal L_a(t)V
 +\mathcal N_a(t,V)
 -H(t)\Sigma V.
 \label{eq:genericexpPDE}
\end{equation}
The operator $\Sigma$ depends on
the chosen field variables and
their scaling weights.
For peculiar fluid velocity,
the expansion term is $H\mathbf v$.
Conformally rescaled variables
can instead have no explicit
expansion damping.

Suppose the linearized equation
admits a time-independent,
positive symmetrizer $S$.
Write
\begin{equation}
 \|V\|_S^2=\langle V,SV\rangle
\end{equation}
and assume
\begin{align}
 \operatorname{Re}
 \langle V,S\mathcal L_aV\rangle
 &\le
 \lambda_a(t)\|V\|_S^2,
 \nonumber\\
 \operatorname{Re}
 \langle V,S\Sigma V\rangle
 &\ge
 \mu\|V\|_S^2.
 \label{eq:symmbounds}
\end{align}
Taking the energy inner product
of Eq.~\eqref{eq:genericexpPDE}
then gives
\begin{align}
 \frac12
 \frac{\mathrm d}{\mathrm dt}\|V\|_S^2
 &\le
 -[\mu H(t)-\lambda_a(t)]
 \|V\|_S^2
 \nonumber\\
 &\quad+
 \operatorname{Re}
 \langle V,S\mathcal N_a(t,V)\rangle.
 \label{eq:genericenergyineq}
\end{align}
If $S$ depends on time, the
identity acquires the additional
term
$\frac12\langle V,\dot SV\rangle$.
It must then be included in
the linear growth bound.

For a quadratic nonlinearity,
suppose the chosen norm also
satisfies
\begin{equation}
 \left|
 \langle V,S\mathcal N_a(t,V)\rangle
 \right|
 \le C\|V\|_S^3.
 \label{eq:nonlinboundexp}
\end{equation}
Define the expansion gap by
\begin{equation}
 \gamma(t)=\mu H(t)-\lambda_a(t)>0.
 \label{eq:expansiongap}
\end{equation}
The energy inequality gives decay on any
time interval where the nonlinear term
remains dominated by the linear gap.
For example, if
$C\|V(t)\|_S\le\gamma(t)/2$
throughout that interval, then
\begin{equation}
 \|V(t)\|_S
 \le
 \|V(t_0)\|_S
 \exp\left[
 -\frac12\int_{t_0}^{t}\gamma(s)\,
 \mathrm{d}s
 \right].
\end{equation}
For $\gamma(t)$ proportional to $t^{-1}$,
this gives algebraic decay while the
smallness condition is maintained.
A positive time-dependent gap alone
does not guarantee that the condition
persists for all time.

Cosmic expansion weakens gravitational instability without eliminating the growing density mode. 
In a static homogeneous background, the Jeans instability grows exponentially in time. 
In EdS, Hubble drag and the decreasing background density convert this instability
into algebraic growth, $D_+(t)\propto t^{2/3}$.
The resulting evolution has substantially weaker temporal growth, although it is not contractive.
This distinction is relevant to quantum algorithms whose complexity depends on the stability and growth of the linear propagator.

After spatial discretization,
the same competition may appear
in a quadratic system
\begin{equation}
 \dot X
 =
 -[\Lambda_0+H(t)\Lambda_H]X
 +B(t)X+Q(X,X).
 \label{eq:expandODE}
\end{equation}
If the symmetric part of $\Lambda_0+H\Lambda_H-B$
has a uniform positive lower bound, the linearized
dynamics is contractive in the corresponding norm.
Such conditions underlie quantum algorithms for
dissipative nonlinear evolution
\cite{Liu2021,Krovi2023}. 
The EdS growing mode does not satisfy strict contractivity, but its
algebraic growth in cosmic time is weaker than the exponential instability in a static self-gravitating background. 
This distinction motivates investigating whether cosmological expansion permits improved bounds for nonlinear quantum evolution beyond the existing dissipative
conditions. 
The present algorithm takes a separate route by calculating fixed-order statistical
coefficients without simulating the full field evolution.

\subsection{Euler--Poisson and forced Navier--Stokes singularities}
\label{app:EPNSsingularities}

I compare pressureless Euler--Poisson caustics
with the reported finite-time blowup of the
three-dimensional incompressible Navier--Stokes
equations under smooth external forcing
\cite{OpenAINavierStokes2026}.
A closely related construction by Alp\"oge
and Buckmaster establishes finite-time blowup
for the three-dimensional incompressible Euler
equations with smooth forcing
\cite{AlpogeBuckmaster2026}.
The latter concerns inviscid evolution,
while the former retains positive viscosity.
Neither result resolves the unforced
Navier--Stokes regularity problem
\cite{ClayNavierStokes}.
I focus on the Navier--Stokes construction
because its viscous dynamics provides
a useful contrast with gravitational
Euler--Poisson evolution.
Both exhibit concentration on shrinking
spatial scales, but their singular variables
and conservation constraints differ.
The comparison also shows why bounded
integrated statistics do not imply
pointwise regularity.

For pressureless Euler--Poisson,
the Lagrangian identity is
\begin{equation}
 \rho(\mathbf X(\mathbf q,t),t)
 J(\mathbf q,t)
 =
 \rho_0(\mathbf q),
 \qquad
 J=\det\nabla_{\mathbf q}\mathbf X.
 \label{eq:EPNSmassjac}
\end{equation}
A dust caustic occurs when
$J\to0$ in a region carrying
mass. 
The density diverges
as the particle-position map
loses invertibility.

The forced incompressible
Navier--Stokes equations are
\begin{align}
 \partial_t\mathbf u
 +(\mathbf u\cdot\nabla)\mathbf u
 -\nu\Delta\mathbf u
 +\nabla p
 &=\mathbf f,
 \label{eq:NSforcedapp}\\
 \nabla\cdot\mathbf u&=0.
 \nonumber
\end{align}
For a smooth Lagrangian flow,
incompressibility gives
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}
 \det\nabla_{\mathbf q}\mathbf X
 =
 (\nabla\cdot\mathbf u)(\mathbf X,t)
 \det\nabla_{\mathbf q}\mathbf X
 =0,
 \qquad
 \det\nabla_{\mathbf q}\mathbf X=1.
 \label{eq:NSjacone}
\end{equation}
A Navier--Stokes singularity
therefore cannot arise from
collapse of the incompressible
flow Jacobian.

The construction reported in
Ref.~\cite{OpenAINavierStokes2026}
starts from zero velocity and
uses a smooth compactly
supported external force.
The solution develops unbounded
velocity at finite time while
its kinetic energy remains
uniformly bounded.
Thus the two mechanisms differ
at the level of their
singular variables:
\begin{equation}
 \begin{array}{lll}
 \text{Euler--Poisson:}
 &J\to0,
 &\rho\to\infty,\\
 \text{incompressible Navier--Stokes:}
 &J=1,
 &\|\mathbf u\|_{L^\infty}\to\infty.
 \end{array}
 \label{eq:EPNSdistinction}
\end{equation}

At a generic first
one-dimensional Euler--Poisson
caustic, the local geometry
derived above gives
\begin{equation}
 J\sim(q-q_c)^2,
 \qquad
 \rho\sim|X-X_c|^{-2/3}.
 \label{eq:EPfirstcausticcompare}
\end{equation}
The density divergence reflects
compression of mass into a
singular Eulerian projection
of the Lagrangian sheet.

The forced Navier--Stokes
construction instead uses a
contracting axisymmetric vortex.
Set
\begin{equation}
 \tau=1-t.
\end{equation}
In the reported core scaling,
the radial and axial lengths
behave as
\begin{equation}
 \ell_r\asymp\tau^{1/2},
 \qquad
 \ell_z\asymp\tau^{1/2-h},
 \qquad
 0<h<10^{-2},
 \label{eq:NScorescales}
\end{equation}
while the velocity components
have characteristic sizes
\begin{equation}
 |u_\theta|,|u_z|
 \asymp\tau^{-1/2-h},
 \qquad
 |u_r|=O(\tau^{-1/2}).
 \label{eq:NSvelocityscales}
\end{equation}
The core volume scales as
$\tau^{3/2-h}$. 
Consequently,
its kinetic-energy scaling is
\begin{equation}
 E_{\mathrm{core}}
 \asymp
 \tau^{3/2-h}
 \tau^{-1-2h}
 =
 \tau^{1/2-3h}
 \longrightarrow0.
 \label{eq:NScoreenergy}
\end{equation}
The shrinking core therefore supports
divergent pointwise velocity while its
kinetic energy tends to zero.
This scaling concerns the core alone.
The uniform kinetic-energy bound for the
complete solution is a separate result
of the construction, stated below in
Eq.~\eqref{eq:NSL2Linf}.

The suppressing mechanisms
also differ. 
In EdS, Hubble
drag acts as $H\mathbf v$,
with no growing strength at
large spatial wavenumber.
Viscosity instead gives the
Fourier damping rate $\nu k^2$.
The latter suppresses short
wavelengths more strongly,
but the forced vortex
construction organizes a
nonlinear concentration
despite that smoothing.

The competing terms can be
displayed directly:
\begin{equation}
 \underbrace{2H\dot\delta}_{
 \text{expansion drag}}
 \quad\text{and}\quad
 \underbrace{4\pi G\bar\rho\,\delta}_{
 \text{gravitational focusing}}
 \label{eq:EPbalancecompare}
\end{equation}
in the linear EdS density
equation, and
\begin{equation}
 \underbrace{\nu\Delta\mathbf u}_{
 \text{viscous smoothing}}
 \quad\text{and}\quad
 \underbrace{
 (\mathbf u\cdot\nabla)\mathbf u
 }_{\text{nonlinear transport}}
 \label{eq:NSbalancecompare}
\end{equation}
in Navier--Stokes system.
The EdS growing mode is
driven by self-gravity.
In the forced Navier--Stokes
construction, transport and
diffusion participate in the
concentrating vortex balance.

Using the radial core width $\ell_r$ as
the characteristic length, I define
$\operatorname{Re}_\theta
=|u_\theta|\ell_r/\nu$ and
$\operatorname{Re}_r=|u_r|\ell_r/\nu$.
For fixed positive viscosity, the
reported core scalings give
\begin{equation}
 \operatorname{Re}_\theta
 \asymp\tau^{-h}
 \longrightarrow\infty,
 \qquad
 \operatorname{Re}_r=O(1).
 \label{eq:NSReynoldscompare}
\end{equation}
The radial Reynolds number remains
bounded, so radial transport does not
grow relative to radial diffusion
by a negative power of $\tau$.
The azimuthal Reynolds number diverges,
reflecting increasingly rapid rotation
at the radial core scale.

The construction satisfies
\begin{equation}
 \sup_{0\le t<1}
 \|\mathbf u(t)\|_{L^2}<\infty,
 \qquad
 \limsup_{t\uparrow1}
 \|\mathbf u(t)\|_{L^\infty}=\infty.
 \label{eq:NSL2Linf}
\end{equation}
A bounded global quadratic
quantity therefore coexists
with a pointwise singularity.

Pressureless Euler--Poisson
provides a complementary
example. 
Although the density
diverges at a caustic, its
convolution with a fixed
smooth window,
\begin{equation}
 \delta_R(\mathbf x,t)
 =
 \int W_R(\mathbf x-\mathbf y)
 \delta(\mathbf y,t)\,
 \mathrm d^dy,
 \label{eq:EPsmoothstatcompare}
\end{equation}
can remain finite when the
caustic is locally integrable.
Selected moments of this
smoothed field can likewise
remain finite. 
Their
existence must be established
for the specified ensemble
and time.

The forced Navier--Stokes
result is a constructed
instance: the external force
is selected together with
the solution and is smooth
and compactly supported.
It establishes a breakdown
mechanism in the forced
formulation. 
It does not
assert generic blowup for
arbitrary forcing or
unforced smooth initial data.
For the present comparison,
the relevant fact is the
coexistence of nonlinear
concentration and a bounded
global energy.

The two calculations both involve quadratic
products of short-wavelength fields, but their
long-wavelength effects differ.
In GGRW, permutation symmetrization cancels
the leading hard-pair contributions to a
long-wavelength density mode, leaving the
inverse-square response of
Eq.~\eqref{eq:hardpair}.
In the forced Navier--Stokes construction,
oscillatory velocity corrections have small
or vanishing angular mean but generate a
nonzero quadratic momentum stress.
This stress is arranged to cancel the
singular residual of the concentrating
background flow
\cite{OpenAINavierStokes2026}.
The first mechanism suppresses the density
response, while the second uses a nonzero
mean stress to support the constructed flow.

The relevant properties
are collected below.
\begin{center}
\begin{tabularx}{0.94\linewidth}{@{}lXX@{}}
\toprule
 & Pressureless Euler--Poisson
 & Forced incompressible Navier--Stokes \\
\midrule
Constraint
 & Compressible mass transport
 & $\nabla\cdot\mathbf u=0$ \\
Jacobian
 & $J\to0$ at shell crossing
 & $J=1$ while smooth \\
Singular quantity
 & Density and inverse Jacobian
 & Velocity and its gradients \\
Suppressing mechanism
 & Hubble drag in EdS
 & Viscosity \\
Short-scale damping
 & No $k^2$ damping from $H\mathbf v$
 & Parabolic $k^2$ damping \\
Integrated control
 & Selected smoothed statistics can remain finite
 & Kinetic energy remains bounded \\
Concentration
 & Gravitational focusing
 & Contracting vortex \\
Short-scale coupling
 & Hard-pair decoupling
 & Oscillatory mean stress \\
\bottomrule
\end{tabularx}
\end{center}

These examples place a restriction
on the interpretation of statistical
algorithms. 
A finite smoothed
observable need not imply a
regular underlying field.
The fixed-order theorem computes
coefficients defined by the
specified convergent integrals
on the chosen solution branch.
Continuation through a caustic
or a dynamical blowup requires
additional evolution data and
does not follow from the
existence of those coefficients.

\section{Random-wave Schr\"odinger equations and cancellation between diagrams}
\label{app:wavekinetic}

I apply the perturbative averaging method to nonlinear
dispersive waves with random initial conditions. 
The
cubic nonlinear Schr\"odinger equation provides a
useful example because its interaction kernels contain
oscillatory phases, and its statistical evolution
involves cancellations between distinct perturbative
diagrams~\cite{DengHani2019}.

Consider
\begin{equation}
 \mathrm{i}\partial_t\psi
 =
 -\Delta\psi+g|\psi|^2\psi
 \label{eq:nls}
\end{equation}
on a periodic box of side length $L$ in $d$ spatial
dimensions. 
I prescribe the initial Fourier amplitudes by
\begin{equation}
 \psi(\mathbf{x},0)
 =
 \sum_{\mathbf{k}}
 \xi_{\mathbf{k}}
 \exp(\mathrm{i}\mathbf{k}\cdot\mathbf{x}),
 \qquad
 \mathbf{k}\in\frac{2\pi}{L}\mathbb Z^d.
\end{equation}
The amplitudes are independent centered complex Gaussian
variables with
\begin{equation}
 \mathbb E[
 \xi_{\mathbf{k}}\overline{\xi}_{\mathbf{k}'}]
 =
 n_0(\mathbf{k})
 \delta_{\mathbf{k},\mathbf{k}'},
 \qquad
 \mathbb E[
 \xi_{\mathbf{k}}\xi_{\mathbf{k}'}]=0.
\end{equation}
Here $n_0(\mathbf{k})$ is the initial wave-action spectrum.
I impose a finite Fourier--Galerkin cutoff, projecting
the cubic interaction onto the retained modes, and absorb
the Fourier volume normalization into $g$. 
I calculate
ensemble averages from the perturbative expansion and
Gaussian contractions, without sampling initial fields
or evolving individual realizations.

The linear frequency is
$\omega_{\mathbf{k}}=|\mathbf{k}|^2$.
I remove the linear oscillation by defining
\begin{equation}
 a_{\mathbf{k}}(t)
 =
 \exp(\mathrm{i}|\mathbf{k}|^2t)
 \psi_{\mathbf{k}}(t).
\end{equation}
The interaction-picture equation becomes
\begin{align}
 \partial_ta_{\mathbf{k}}
 &=
 -\mathrm{i}g
 \sum_{\mathbf{k}_1-\mathbf{k}_2+\mathbf{k}_3=\mathbf{k}}
 \exp(\mathrm{i}t\Omega)
 \nonumber\\
 &\qquad\times
 a_{\mathbf{k}_1}
 \overline{a}_{\mathbf{k}_2}
 a_{\mathbf{k}_3},
\end{align}
where
\begin{equation}
 \Omega
 =
 |\mathbf{k}|^2-|\mathbf{k}_1|^2
 +|\mathbf{k}_2|^2-|\mathbf{k}_3|^2,
 \qquad
 \mathbf{k}=\mathbf{k}_1-\mathbf{k}_2+\mathbf{k}_3.
 \label{eq:Omega}
\end{equation}
Four-wave resonance occurs when momentum conservation
holds and $\Omega=0$.

Expand
\begin{equation}
 a_{\mathbf{k}}(t)
 =
 \sum_{r=0}^{\infty}
 g^r a_{\mathbf{k}}^{[r]}(t),
 \qquad
 a_{\mathbf{k}}^{[0]}=\xi_{\mathbf{k}}.
\end{equation}
At first order,
\begin{align}
 a_{\mathbf{k}}^{[1]}(T)
 &=
 -\mathrm{i}
 \sum_{\mathbf{k}_1-\mathbf{k}_2+\mathbf{k}_3=\mathbf{k}}
 \Phi_T(\Omega)
 \nonumber\\
 &\qquad\times
 \xi_{\mathbf{k}_1}
 \overline{\xi}_{\mathbf{k}_2}
 \xi_{\mathbf{k}_3},
\end{align}
with the time integral
\begin{equation}
 \Phi_T(\Omega)
 =
 \int_0^T\exp(\mathrm{i}s\Omega)\,\mathrm{d}s
 =
 T\exp(\mathrm{i}\Omega T/2)
 \operatorname{sinc}(\Omega T/2).
 \label{eq:sinc}
\end{equation}
I use
$\operatorname{sinc}(x)=\sin(x)/x$ with
$\operatorname{sinc}(0)=1$.

The exact time integral is analytic at resonance.
Its expansion is
\begin{equation}
 \Phi_T(\Omega)
 =
 T+\frac{\mathrm{i}\Omega T^2}{2}
 -\frac{\Omega^2T^3}{6}
 +O(|\Omega|^3T^4).
\end{equation}
The alternative expression
\begin{equation}
 \Phi_T(\Omega)
 =
 \frac{\exp(\mathrm{i}\Omega T)-1}
 {\mathrm{i}\Omega}
\end{equation}
has a removable denominator. 
Evaluating the complete
factor avoids a false resonance pole and the loss of
precision associated with subtracting nearly equal
exponentials.

Differentiation under the time integral gives
\begin{equation}
 \left|
 \frac{\mathrm{d}^j\Phi_T}
 {\mathrm{d}\Omega^j}
 \right|
 =
 \left|
 \int_0^T
 (\mathrm{i}s)^j
 \exp(\mathrm{i}s\Omega)\,\mathrm{d}s
 \right|
 \le
 \frac{T^{j+1}}{j+1}.
\end{equation}
The estimate establishes regularity with respect to
$\Omega$ at fixed $T$. 
It does not bound momentum
derivatives of $\Phi_T(\Omega)$, since the frequency
mismatch is quadratic in the interacting momenta
and its momentum derivatives can grow with the
Fourier cutoff. 
The derivative estimates required
by the quantum integration algorithm must therefore
be established for the complete contracted integrand.
Moreover, the bound grows as $T^{j+1}$ and is not
uniform on kinetic time scales.

I calculate the wave-action spectrum
\begin{equation}
 n_T(\mathbf{k})
 =
 \mathbb E|a_{\mathbf{k}}(T)|^2.
\end{equation}
At first order in $g$, it contains
\begin{equation}
 2g\,\operatorname{Re}
 \mathbb E[
 \overline{\xi}_{\mathbf{k}}
 a_{\mathbf{k}}^{[1]}(T)].
\end{equation}
Wick's theorem gives
\begin{align}
 &\mathbb E[
 \overline{\xi}_{\mathbf{k}}
 \xi_{\mathbf{k}_1}
 \overline{\xi}_{\mathbf{k}_2}
 \xi_{\mathbf{k}_3}]
 \nonumber\\
 &\quad=
 n_0(\mathbf{k})n_0(\mathbf{k}_2)
 \left[
 \delta_{\mathbf{k},\mathbf{k}_1}
 \delta_{\mathbf{k}_2,\mathbf{k}_3}
 +
 \delta_{\mathbf{k},\mathbf{k}_3}
 \delta_{\mathbf{k}_2,\mathbf{k}_1}
 \right].
\end{align}
Both pairings impose $\Omega=0$. 
Hence
\begin{equation}
 \mathbb E[
 \overline{\xi}_{\mathbf{k}}
 a_{\mathbf{k}}^{[1]}(T)]
 =
 -2\mathrm{i}Tn_0(\mathbf{k})
 \sum_{\mathbf{p}}n_0(\mathbf{p}).
\end{equation}
This expression is purely imaginary. 
The first-order
correction to the wave-action spectrum therefore
vanishes, although the first-order field itself
is nonzero.

At second order,
\begin{align}
 n_T(\mathbf{k})
 &=
 n_0(\mathbf{k})
 \nonumber\\
 &\quad+
 g^2\left[
 \mathbb E|a_{\mathbf{k}}^{[1]}(T)|^2
 +2\operatorname{Re}
 \mathbb E[
 \overline{\xi}_{\mathbf{k}}
 a_{\mathbf{k}}^{[2]}(T)]
 \right]
 +O(g^3).
\end{align}
The second-order field follows directly from the
interaction equation:
\begin{align}
 a_{\mathbf{k}}^{[2]}(T)
 &=
 -\mathrm{i}
 \sum_{\mathbf{k}_1-\mathbf{k}_2+\mathbf{k}_3=\mathbf{k}}
 \int_0^T\mathrm{d}s\,
 \exp(\mathrm{i}s\Omega)
 \nonumber\\
 &\quad\times
 \Big[
 a_{\mathbf{k}_1}^{[1]}(s)
 \overline{\xi}_{\mathbf{k}_2}
 \xi_{\mathbf{k}_3}
 +
 \xi_{\mathbf{k}_1}
 \overline{a_{\mathbf{k}_2}^{[1]}(s)}
 \xi_{\mathbf{k}_3}
 \nonumber\\
 &\qquad\qquad+
 \xi_{\mathbf{k}_1}
 \overline{\xi}_{\mathbf{k}_2}
 a_{\mathbf{k}_3}^{[1]}(s)
 \Big].
\end{align}
The term
$\mathbb E|a_{\mathbf{k}}^{[1]}|^2$
pairs two first-order interaction trees.
The term
$\mathbb E[\overline{\xi}_{\mathbf{k}}
a_{\mathbf{k}}^{[2]}]$
pairs a second-order tree with the initial field.
Each expectation contains six initial Gaussian
amplitudes and reduces to products of three
covariances.

These two contributions are linked by particle-number
conservation. 
For real $g$, the Fourier-truncated
Hamiltonian evolution conserves
\begin{equation}
 \mathcal N
 =
 \sum_{\mathbf{k}}|a_{\mathbf{k}}(T)|^2
 =
 \sum_{\mathbf{k}}|\xi_{\mathbf{k}}|^2.
\end{equation}
Expanding this identity through order $g^2$ gives
\begin{equation}
 \sum_{\mathbf{k}}
 \left[
 |a_{\mathbf{k}}^{[1]}(T)|^2
 +
 2\operatorname{Re}
 \left(
 \overline{\xi}_{\mathbf{k}}
 a_{\mathbf{k}}^{[2]}(T)
 \right)
 \right]
 =0.
\end{equation}
This identity holds for every initial realization.
Taking its Gaussian expectation yields
\begin{align}
 \sum_{\mathbf{k}}
 \Big[
 &\mathbb E|a_{\mathbf{k}}^{[1]}(T)|^2
 \nonumber\\
 &+
 2\operatorname{Re}
 \mathbb E[
 \overline{\xi}_{\mathbf{k}}
 a_{\mathbf{k}}^{[2]}(T)]
 \Big]
 =0.
\end{align}
The positive first term is canceled by contributions
from the second after summation over external momenta.
Individual modes can gain or lose wave action, but
their total is conserved. 
This exact identity provides
a check on the diagram weights and signs. 
It does not
by itself establish the stronger cancellations needed
to control high-order diagrams at long times.

The long-time behavior follows from the same finite-time
interaction factor. 
In a continuous frequency variable,
\begin{equation}
 \frac{|\Phi_T(\Omega)|^2}{T}
 =
 T\operatorname{sinc}^2(\Omega T/2)
 \ \longrightarrow\
 2\pi\delta(\Omega)
\end{equation}
in the distributional sense as $T\to\infty$.
The resonance profile narrows while its peak grows.
Thus regularity at each finite time does not provide
uniform derivative bounds as $T$ increases.

In the standard weak-coupling scaling, the kinetic
time is proportional to $g^{-2}$, together with an
appropriate large-box limit. 
Rigorous derivations
of wave kinetic theory organize the high-order paired
interaction diagrams into families whose leading
large contributions cancel. 
Their results also
describe higher Fourier moments and the wave kinetic
hierarchy under the corresponding scaling assumptions
\cite{DengHani2023,DengHaniMemoir,DengHani2026}.
These results concern a coupled long-time limit,
whereas the present theorem fixes the observation
time and perturbative order.

The GGRW hard-pair estimate follows from permutation
symmetrization of the gravitational density kernels,
which gives
\begin{equation}
 F_r^{(s)}
 (\mathbf{k}_1,\ldots,\mathbf{k}_{r-2},
 \mathbf{p},-\mathbf{p})
 =
 O(|\mathbf{p}|^{-2}),
 \qquad |\mathbf{p}|\to\infty
\end{equation}
at the explicitly established kernel orders.
Leading hard-momentum terms cancel within a
symmetrized density kernel. 
Gravitational perturbation theory also has cross-diagram infrared cancellations
between $P_{22}$ and $P_{13}$, so the two mechanisms are not exclusive. 
The cubic NLS vertex has no analogous inverse-square hard-pair suppression.
Its higher-order paired diagrams involve distinct time integrations, oscillatory phases, and combinatorial weights whose cancellations require the analysis of complete diagram families.
The second-order particle-number identity above demonstrates cancellation only after summing over external momenta. 
It does not establish the corresponding bounds for individual mode statistics
needed in the kinetic-limit analysis.

For numerical integration, I combine the relevant
diagram contributions with their exact weights before
estimating absolute values or derivatives. 
The completed
sum determines the integrand supplied to the quantum
circuit. 
Its evaluation cost includes constructing
the diagram family and computing the combined
time-oscillation factors.

At fixed Fourier cutoff, Gaussian averaging produces
finite momentum sums rather than the smooth integrals
considered in Appendix~\ref{app:circuit}. 
Quantum
summation can be applied to these sums under suitable
coherent evaluation and state-preparation assumptions.
For continuum integrals, the fixed-order Sobolev
integration theorem additionally requires convergence,
appropriate coordinate transformations, and bounded
momentum derivatives of the completed diagram sums.
These conditions must be established independently
of the regularity of the finite-time resonance factor.
The computational cost includes diagram construction
and reversible evaluation of the oscillatory terms.
Uniform estimates on kinetic time scales require
further analysis beyond the fixed-order theorem.

\section{Non-Gaussian initial data, errors, and computational costs}

I extend the fixed-order calculation to non-Gaussian initial
fields and examine the additional costs of perturbative
truncation, numerical accuracy, and graph construction.
I then compare the complete resource requirements with
those of other methods for computing nonlinear statistical
observables.

\subsection{Non-Gaussian initial data and error control}
\label{sec:nongauss}

For Gaussian initial data, Wick's theorem expresses
every higher moment in terms of the two-point covariance.
A non-Gaussian distribution instead has independent  higher connected correlations. 
I specify these correlations through the finite order required by the perturbative
calculation.

Let $\xi_a(\mathbf{x})$ be a centered,
translation-invariant random field. Define its connected
Fourier correlations by
\begin{align}
 &\left\langle
 \widehat\xi_{a_1}(\mathbf{k}_1)
 \cdots
 \widehat\xi_{a_s}(\mathbf{k}_s)
 \right\rangle_c
 \nonumber\\
 &\qquad=
 (2\pi)^d
 \delta^{(d)}
 \left(\sum_{j=1}^{s}\mathbf{k}_j\right)
 C^{(s)}_{a_1\cdots a_s}
 (\mathbf{k}_1,\ldots,\mathbf{k}_{s-1}).
 \label{eq:initcum}
\end{align}
Here $C^{(s)}$ is the connected $s$-point spectrum.
Translation invariance fixes the final momentum through
the delta function. 
For Gaussian data, $C^{(s)}=0$ for $s>2$.

Ordinary moments follow from the moment-cumulant
identity. 
For random variables $X_1$,$\ldots$,
$X_m$,
\begin{equation}
 \mathbb E\left[\prod_{j=1}^{m}X_j\right]
 =
 \sum_{\pi\in\Pi_m}
 \prod_{B\in\pi}
 \kappa(X_j:j\in B),
\end{equation}
where $\Pi_m$ denotes the partitions of
$\{1,\ldots,m\}$ and $\kappa(X_j:j\in B)$ is the
joint cumulant associated with block $B$.
For Gaussian data, only blocks containing two labels
survive, reproducing Wick's theorem. 
For non-Gaussian
data, each block supplies a connected initial spectrum
and its momentum-conserving delta function.
The interaction vertices impose further momentum
constraints. 
Assuming the required initial moments
exist, the fixed-order expansion at finite momentum
regulators therefore reduces to a finite sum of
deterministic momentum and time integrals.

The number of initial fields determines how many
connected spectra are needed. 
For an observable of degree
$n$, a polynomial evolution equation with maximal
interaction degree $p$, and a total of $K$ interaction
vertices, the number of initial leaves is bounded by
\begin{equation}
 m_{\max}=n+K(p-1).
\end{equation}
Thus the initial connected spectra through order
$m_{\max}$ suffice. 
Since the initial field is centered,
partitions containing singleton blocks vanish.

The higher connected spectra introduce additional
momentum dependence. 
Their infrared, ultraviolet,
and partial-momentum limits must be combined with
those of the interaction kernels. 
After the necessary
diagram sums and momentum transformations, the resulting
integrands are subject to the same Sobolev regularity
conditions as in Appendix~\ref{app:graphdetails}.
Their evaluation circuits include the required
$C^{(s)}$ factors.

The main theorem calculates fixed perturbative
coefficients. 
Computing the complete nonlinear
observable also requires control of the remainder.
Using the formal interaction parameter $z$, write
\begin{equation}
 Q(z)=\sum_{r=0}^{\infty}z^rQ_r,
\end{equation}
with the prescribed physical value $z=1$.
Suppose a separate analysis establishes
\begin{equation}
 \left|
 Q(1)-\sum_{r=0}^{K}Q_r
 \right|
 \le A\rho^{K+1},
 \qquad 0<\rho<1,
 \label{eq:remainder}
\end{equation}
where $A$ and $\rho$ are independent of $K$
on the stated parameter and time interval.
To reduce the remainder below $\epsilon/2$,
it suffices to choose
\begin{equation}
 K+1\ge
 \frac{\log(2A/\epsilon)}
 {\log(1/\rho)}.
\end{equation}
For fixed $A$ and $\rho$,
\begin{equation}
 K=O(\log\epsilon^{-1}).
 \label{eq:Klog}
\end{equation}

The remainder estimate is a property of the nonlinear
dynamics and the chosen observable. It must be proved
independently of the fixed-order integration theorem.
In particular, no bound of the form
Eq.~\eqref{eq:remainder} has been established here
for the GGRW perturbative series. The logarithmic
truncation order in Eq.~\eqref{eq:Klog} is therefore
conditional and does not constitute a complexity
bound for the complete cosmological observable.
Near a singularity or over a sufficiently long time,
the constants in Eq.~\eqref{eq:remainder} may deteriorate.
Increasing $K$ also increases the number of interaction
trees and initial cumulant partitions. Both effects enter
the cost of approximating the complete nonlinear statistic.

For one fixed coefficient, I separate numerical errors
according to their origin.
\begin{align}
 \epsilon_{\mathrm{num}}
 &\le
 \epsilon_{\mathrm{input}}
 +\epsilon_{\mathrm{pre}}
 +\epsilon_{\mathrm{coarse}}
 +\epsilon_{\mathrm{grid}}
 \nonumber\\
 &\quad+
 \epsilon_{\mathrm{eval}}
 +\epsilon_{\mathrm{AE}}
 +\epsilon_{\mathrm{gate}}.
 \label{eq:errorbudget}
\end{align}
The input error covers approximations to the prescribed
initial spectra, propagators, and interaction coefficients.
The preprocessing error covers approximations introduced
in constructing the integral representation, such as
truncated local expansions or numerical coordinate maps.
Exact algebraic contractions and changes of variables
introduce no such error.

The coarse error comes from finite-precision construction
and integration of the classical interpolant and any
classically integrated control term introduced below.
The grid error comes from midpoint discretization
of the residual integral.
The evaluation error measures the bias caused
by computing the residual integrand to finite precision.
Amplitude estimation and approximate quantum gates
contribute the final two terms. 
Appendix~\ref{app:circuit}
bounds these contributions separately. 
In particular,
reusing a reversible finite-precision function does not
accumulate its numerical bias with the number of quantum
queries.

When the target is the full nonlinear observable,
the perturbative remainder adds
\begin{equation}
 \epsilon_{\mathrm{pert}}
 =
 \left|
 Q(1)-\sum_{r=0}^{K}Q_r
 \right|.
 \label{eq:perterror}
\end{equation}
If $\epsilon_r$ bounds the numerical error in the
computed coefficient $Q_r$, then
\begin{equation}
 \epsilon_{\mathrm{total}}
 \le
 \epsilon_{\mathrm{pert}}
 +\sum_{r=0}^{K}\epsilon_r.
\end{equation}
I allocate the tolerances for the individual coefficients
according to this inequality.

Known analytic contributions can reduce the numerical
integration cost. 
Write
\begin{equation}
 f=f_{\mathrm{ctrl}}+f_{\mathrm{res}}.
 \label{eq:controlsplit}
\end{equation}
I integrate $f_{\mathrm{ctrl}}$ analytically or by a
classical method and apply the quantum integration
algorithm to $f_{\mathrm{res}}$. 
The known contribution
may come from an endpoint expansion, an exactly
integrable term, a low-rank approximation, or a
spectral representation.


If the control-function remainder satisfies
\begin{equation}
 \|f_{\mathrm{res}}\|_{W_\infty^r}
 \le M_{\mathrm{res}},
\end{equation}
the combined classical and coherent function-evaluation
count of Appendix~\ref{app:circuit} becomes
\begin{equation}
 N_{\mathrm{tot}}(f_{\mathrm{res}})
 =
 O_{D,r}\left[
 \max\left\{
 1,
 \left(
 \frac{M_{\mathrm{res}}}{\epsilon}
 \right)^{D/(D+r)}
 \right\}
 \right].
\end{equation}
The subtraction can improve the derivative norm
and remove difficult endpoint terms. Its construction
and classical integration costs remain part of
the total computation.


\subsection{Preprocessing and computational comparisons}

I first quantify the work needed to construct a
fixed-order coefficient.
For quadratic dynamics,
Appendix~\ref{app:graphdetails} bounds the number
of ordered interaction-tree tuples and Gaussian
pairings. For even $K+n$, their product satisfies
\begin{equation}
 N_{\mathrm{raw}}(K,n)
 \le
 \binom{K+n-1}{n-1}
 4^K(K+n-1)!!.
 \label{eq:precrude}
\end{equation}
For odd $K+n$, the Gaussian expectation vanishes.
The displayed count precedes component-index
summations, symmetry reduction, and identification
of equivalent diagrams. Let
$C_{\mathrm{term}}(K,$
$n;\mathcal I,b)$ bound the
arithmetic work allotted per contracted term
in a direct enumeration, including component
contractions, formula construction, and the
grouping and simplification needed to preserve
cancellations. 
For quadratic evolution, direct enumeration then gives
\begin{equation}
 C_{\mathrm{pre}}(K,n;\mathcal I,b)
 \le
 N_{\mathrm{graph}}(K,n)
 C_{\mathrm{term}}(K,n;\mathcal I,b),
\end{equation}
where $\mathcal I$ specifies the PDE coefficients,
initial distribution, and regulators, while $b$
denotes the arithmetic precision.

Equation~\eqref{eq:precrude} is deliberately
conservative. Symmetries, equivalent diagrams,
recursive evaluation, and cancellation identities
can reduce the number of expressions that must
be computed. Their implementation costs must
nevertheless be included in preprocessing.
For fixed $K$ and $n$, the combinatorial factor
is independent of $\epsilon$. Under the separate
geometric remainder hypothesis of
Eq.~\eqref{eq:remainder}, one may choose
$K=O(\log\epsilon^{-1})$. The factorial growth
of Wick pairings then contributes to the
accuracy-dependent preprocessing cost.
The quantum integration exponent alone
does not control this growth.

I also account for converting raw moments into
connected correlations. For a scalar random variable
$X$, the cumulant is
\begin{equation}
 \kappa_n(X)
 =
 \sum_{\pi\in\Pi_n}
 (|\pi|-1)!(-1)^{|\pi|-1}
 \prod_{B\in\pi}
 \mathbb E[X^{|B|}].
 \label{eq:cumulant}
\end{equation}
This formula combines complete moments.
At fixed perturbative order, I must also
distribute the interaction order among the
factors. For each block $B$ of a partition
$\pi$, let
\begin{equation}
 M_{B,j}
 =
 [z^j]\,
 \mathbb E\left[
 \prod_{i\in B}X_i(z)
 \right]
\end{equation}
denote the order-$j$ coefficient of the moment
associated with that block. The connected
$n$-point coefficient at order $K$ is
\begin{align}
 \kappa_n^{[K]}
 &=
 \sum_{\pi\in\Pi_n}
 (|\pi|-1)!(-1)^{|\pi|-1}
 \cdot \hskip-0.5cm\sum_{\substack{
 K_B\ge0\ (B\in\pi)\\
 \sum_{B\in\pi}K_B=K
 }}
 \prod_{B\in\pi}M_{B,K_B}.
 \label{eq:cumulantorder}
\end{align}
Here $X_i(z)$ denotes the $i$th measured field
or observable with the same formal interaction
parameter $z$. This convolution of perturbative
orders is necessary when constructing a connected
coefficient from separately computed moments.
For fixed $n$ and $K$, the partitions and order
assignments are finite. Numerical errors propagate
through the corresponding polynomial combination.
I choose moment tolerances using bounds on the
moments and on the coefficients of that polynomial.

The resulting computational target differs from
direct simulation of random-field realizations.
A trajectory method samples the initial distribution,
evolves the full discretized field, and averages
the requested observable. Its cost includes state
generation, time evolution, and statistical sampling.
The present method performs the statistical
contractions before numerical integration and
calculates the specified perturbative coefficients
without constructing individual evolved realizations.

Other quantum algorithms for nonlinear evolution employ
several representations. Carleman embeddings treat
polynomial nonlinearities through enlarged linear
systems~\cite{Liu2021,Krovi2023,Engel2021},
while Liouville, Koopman, and level-set methods
reformulate classical dynamics in linear equations
\cite{JinLiuYu2023,JinLiu2024}.
Nonlinear unitary dynamics has also been examined
through quantum and randomized classical algorithms
\cite{BrustleWiebe2025}. For uncertainty
quantification, Golse, Jin, and Liu encode uncertain
PDE inputs in enlarged deterministic systems
\cite{GolseJinLiu2025}.
Quantum algorithms for stochastic nonlinear
evolution also target statistical observables,
including low-order correlation functions
\cite{Bravyi2025,Wiebe2026,Bravyi2026}.
Their formulations incorporate noise and
dissipation in the dynamics, whereas the
present work treats deterministic nonlinear
evolution with Gaussian random initial data.
I evaluate fixed-order statistical coefficients
by applying Wick's theorem before numerical
integration. The computational costs then
depend on diagram construction, derivative
bounds, and reversible evaluation of the
resulting deterministic integrands.
A meaningful comparison requires the same
observables, input assumptions, time intervals,
and accuracy.
For linear matrix evolution, Simon, Berry, and
Somma~\cite{SimonBerrySomma2026} directly
compute selected matrix entries and establish
end-to-end quantum complexity bounds.
Their approach further illustrates the importance
of specifying the desired observable rather than
the full evolved state.

The quantum query exponent established in
Appendix~\ref{app:circuit} is optimal for the
ambient smooth-function integration class
\cite{Novak2001,Heinrich2003}.
The randomized classical integration bound
derived in Appendix B.1 provides the
corresponding general comparison.
Integrands generated by a particular PDE
occupy a more restricted family whose
symmetries and analytic structure may support
faster classical methods. In cosmology,
rotational reduction and specialized convolution
algorithms such as FAST-PT and FFTLog exploit
this additional structure \cite{FASTPT,FFTLogLoops}.
An end-to-end comparison must therefore include
these classical methods under the same physical
input and accuracy requirements (See \cite{Aaronson2022}
for careful comparison between oracle speedups and end-to-end algorithmic advantages).

The full cost is recorded through the
resource accounting of Eq.~\eqref{eq:resourcevector}.
In a common elementary-operation cost model,
it has the schematic decomposition
\begin{equation}
 C_{\mathrm{total}}
 =
 C_{\mathrm{pre}}
 +C_{\mathrm{cert}}
 +C_{\mathrm{coarse}}
 +C_{\mathrm{quantum}},
\end{equation}
where the terms represent construction of the
integrals, derivative certification, classical
coarse integration, and quantum residual estimation.
The quantum contribution includes reversible
integrand evaluation and amplitude estimation.
At fixed perturbative order, this gives a
finite-dimensional algorithm for specified
statistical coefficients. Extending it to the
complete nonlinear observable requires control
of the perturbative remainder and the growing
diagram count. Its comparison with classical
algorithms must include the same preprocessing
and numerical accuracy requirements.


\end{document}